\documentclass[11pt,letterpaper]{article}
\usepackage[left=0.97in,right=0.97in,top=0.99in,bottom=0.96in,headheight=15pt,headsep=17pt,footskip=25pt]{geometry}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr,microtype,enumitem,needspace}
\definecolor{ink}{HTML}{112E43}
\definecolor{blueink}{HTML}{144C71}
\definecolor{accent}{HTML}{00675C}
\definecolor{graytype}{HTML}{425968}
\definecolor{pale}{HTML}{EFF6F6}
\usepackage[unicode,colorlinks=true,linkcolor=blueink,urlcolor=blueink,citecolor=blueink]{hyperref}
\hypersetup{pdftitle={Helson zeta functions and prime correlations in degree four},
 pdfauthor={Anthony Andiles},pdfsubject={Mixed moments in the Selberg class},
 pdfkeywords={Selberg class, prime correlations, orthogonality, unimodular Euler products}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdfglyphtounicode
\newcommand{\largeoptext}[2]{%
 \pdfglyphtounicode{#1text}{#2}\pdfglyphtounicode{#1display}{#2}}
\largeoptext{summation}{2211}
\largeoptext{product}{220F}
\largeoptext{integral}{222B}
\largeoptext{union}{22C3}
\pdfglyphtounicode{mapsto}{21A6}
\pdfglyphtounicode{vextendsingle}{23D0}
\pdfglyphtounicode{hatwide}{02C6}
\pdfglyphtounicode{hatwider}{02C6}
\pdfglyphtounicode{tildewide}{02DC}
\pdfglyphtounicode{tildewider}{02DC}
\newcommand{\largepairtext}[3]{%
 \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
 \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}%
 \pdfglyphtounicode{#1tp}{#3}}
\largepairtext{parenleft}{0028}{239B}
\largepairtext{parenright}{0029}{239E}
\pdfglyphtounicode{parenleftex}{239C}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenrightex}{239F}
\pdfglyphtounicode{parenrightbt}{23A0}
\pdfglyphtounicode{bracelefttp}{23A7}
\pdfglyphtounicode{braceleftmid}{23A8}
\pdfglyphtounicode{braceleftbt}{23A9}
\pdfglyphtounicode{braceex}{23AA}
\fi
\setlist{leftmargin=1.85em,topsep=4pt,itemsep=3.5pt,parsep=0pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}

\newcommand{\one}{\mathbf 1}

\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\secs}[1]{\S\kern.06em\ref{#1}}
\allowdisplaybreaks[1]

\newcommand{\Id}{\operatorname{id}}
\newcommand{\iu}{\mathrm i}
\providecommand{\Q}{\mathbb Q}
\begin{document}
\pdfbookmark[0]{Helson zeta functions and prime correlations in degree four}{title}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Helson zeta functions and prime correlations\\[3pt]
in degree four\par}
\vspace{9pt}
{\large Anthony Andiles\par}
\vspace{7pt}
\end{center}
\begin{abstract}
Let $f$ be a real completely additive function with $f(p)=O(\log p)$.
We classify the real frequencies $t$ at which the Dirichlet series
with coefficients $e^{\iu t f(n)}$ is entire of finite order and
has a functional equation with gamma factor $\Gamma(2s)$.
The possible sets are exactly the countable symmetric sets avoiding
zero. We realize each set by primitive members of the Selberg
class, with a natural boundary at $\Re s=1$ for every other nonzero
frequency. In particular one function can have all its nonzero
rational coefficient powers in degree four and no irrational ones.
Mixed prime sums can converge precisely on the edges of an arbitrary
countable graph. A second construction gives maximal correlation
between distinct odd powers. For reciprocal quartics with
unimodular parameters we obtain the full convex range of prime
correlation matrices in degree four. The proof uses simultaneous
radial interpolation with one real variable at each selected prime
for the Helson examples.
We also recover all Euler factors of the constructed functions
from uncalibrated zero heights with a strict majority of accurate
records.
\end{abstract}

\section{Introduction}\label{sec:frintro}

For a completely multiplicative $\chi:\mathbb N\to\C$ with
$|\chi(n)|=1$ for every $n$, put
\[
 \zeta_\chi(s)=\sum_{n\ge1}\frac{\chi(n)}{n^s}
            =\prod_p(1-\chi(p)p^{-s})^{-1}\quad(\Re s>1).
\]
These are Helson zeta functions \cite{Seip}. Their coefficients
have the same absolute values as those of the Riemann zeta function.
In this paper they will have a functional equation of degree four.
For $Q>0$ write
\begin{equation}\label{eq:frcomp}
 C_Q(s)=(Q\pi^{-2})^s\Gamma(2s),\qquad
 C_Q(s)F(s)=\overline{C_Q(1-\bar s)F(1-\bar s)} .
\end{equation}

\subsection{A classification of real frequencies}

Let $f:\N\to\R$ be completely additive, so $f(mn)=f(m)+f(n)$,
and put $L_t=\zeta_{\exp(\iu t f)}$ for real $t$.
The coefficients of $L_t$ and $L_u$ multiply pointwise to those
of $L_{t+u}$. At zero we always have $L_0=\zeta$. At which
frequencies can we have an entire function with a fixed gamma
factor and a functional equation?

\begin{theorem}[Frequency classification]\label{thm:frequency}
Assume $|f(p)|\le C\log p$ at all primes. Let $\mathcal T(f)$
be the set of real $t$ for which $L_t$ is entire of finite order
and satisfies
\begin{equation}\label{eq:fredroot}
 C_Q(s)L_t(s)=\omega C_Q(1-s)L_{-t}(1-s)
 \qquad(Q>0,\ |\omega|=1).
\end{equation}
Both parameters may vary with $t$. Then $\mathcal T(f)$ is a
countable symmetric subset of $\R\setminus\{0\}$. The number of
such $t$ with $|t|\le T$ and $Q\le R$ is $O_C(T\log(2RT))$ for
$R,T\ge1$.

Conversely, let $E$ be any countable symmetric subset of
$\R\setminus\{0\}$, and let $B(p)\ge0$ tend to infinity.
There is such an $f$ with $|f(p)|\le B(p)$ and
$\mathcal T(f)=E$, with the following additional properties.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item At each $t\in E$, $L_t$ is a primitive entire member of
 the Selberg class of degree four with $\omega=1$.
 For $t>0$ in $E$, the parameters $Q_t$ can be independently
 prescribed above suitable lower bounds.
 \item At every $t\notin E\cup\{0\}$ the line $\Re s=1$ is a
 natural boundary for meromorphic continuation of $L_t$.
 \item The prime sum $\sum_{p\le x}e^{\iu t f(p)}/p$ converges
 for $t\in E$. At all remaining nonzero frequencies its real
 part tends to $+\infty$ and its imaginary part converges.
 In either case it is $o(\log\log x)$.
\end{enumerate}
\end{theorem}

For example, one may take $E=\Q\setminus\{0\}$. All nonzero
integral powers and their compatible rational roots then have the
stated functional equations. At every irrational frequency even
a local meromorphic continuation through the line of absolute
convergence is impossible. Alternatively one may prescribe any
subset of the positive integral powers by adjoining their negatives.
The criterion in the first paragraph concerns the specific gamma
factor $\Gamma(2s)$.

The necessity follows from Proposition~\ref{prop:helcount},
conjugation and the pole at $t=0$. The construction is
Theorem~\ref{thm:helarbitrary} with $S=E\cup\{0\}$. Its two
ingredients are simultaneous interpolation with finitely many
active constraints on each scale, and compactly supported
probability laws whose characteristic functions vanish at
precisely the desired pairs of frequencies. The converse
bound uses radial test functions whose Fourier transforms give
one equation common to every scale $Q\le R$.

\subsection{A common functional equation}

For finite families we can prescribe the same $Q$ even when
several coefficients are constrained by exact multiplicative
relations. Here and below a member of the Selberg class is
called primitive if it is nonconstant and cannot be factored
there into two nonconstant members.

\begin{theorem}\label{thm:powers}
Let $r\ge1$ and let $E$ be a finite subset of $\Z^r\setminus\{0\}$.
For every sufficiently large $Q$ there exist completely multiplicative
$\chi_1,\ldots,\chi_r$ of modulus one such that
\[
 F_k=\zeta_{\chi^k},\qquad \chi^k=\prod_{l=1}^r\chi_l^{k_l},\qquad k\in E,
\]
are pairwise distinct primitive entire members of the Selberg class
$\mathcal S$ with the common functional equation \eqref{eq:frcomp}.
Their completions are entire. For $k\ne k'$ in $E$,
$\sum_p\chi^{k-k'}(p)p^{-s}$ converges locally uniformly on
$\Re s>.837$.
\end{theorem}

In particular one may take the first $K$ positive powers, all
their nontrivial pairwise quotients, and all their products.
Powers refer throughout to the \emph{coefficients}, using the
specified additive lift $f$ when the power is nonintegral.
When the first $K$ powers satisfy \eqref{eq:fredroot}, even with
different scales $Q_k$, Theorem~\ref{thm:helbound} gives
$\max_{1\le k\le K} Q_k\gg\sqrt K$ for $K$ large. There is a
different choice of phases for which all the odd powers are
maximally correlated.

\begin{theorem}\label{thm:odd}
Put $b_*=10^{-11}$. Let $E$ be a finite set of odd integers.
For every sufficiently large $Q$ there exists a completely
multiplicative $\chi$ of modulus one such that
$\zeta_{\chi^k}$ for $k\in E$ are pairwise distinct primitive
entire members of $\mathcal S$ with \eqref{eq:frcomp} and entire
completions. Outside a set of primes of counting function
$O(x^{1-b_*}/\log x)$ one has $\chi(p)\in\{1,-1\}$.
For every nonzero even integer $l$, $\zeta_{\chi^l}$ is meromorphic
on $\Re s>1-b_*$ with a simple pole at one, and $\Re s=1-b_*$
is a natural boundary for meromorphic continuation.
\end{theorem}

\subsection{Selberg's mixed prime sums}

For $F,G\in\mathcal S$ with Dirichlet coefficients $a_F,a_G$ put
\[
 [F,G]_x=\sum_{p\le x}a_F(p)\overline{a_G(p)}/p.
\]
For distinct primitive members Selberg's orthogonality conjecture
predicts $[F,G]_x=O(1)$ and $[F,F]_x=\log\log x+O(1)$
\cite{Sel,GI}. In Theorem~\ref{thm:odd} all the mixed sums are
$\log\log x+C_{F,G}+o(1)$, while the diagonal sums are exactly
$\sum_{p\le x}1/p$. This answers the degree-four part of
Gu and Iskander's Question~19.4 \cite{GI}. Their Theorem~1.3
treats integer degrees at least five, with the further requirement
that the local degree at every prime equals the global degree.
We obtain the full range of matrices in that setting too.

Theorem~\ref{thm:helodd} treats \emph{all} odd powers at once
if the scales can vary, and more generally replaces parity by
congruence modulo any fixed integer. At the other extreme
Corollary~\ref{cor:helgraph} realizes every countable graph as the
pattern of convergence of the mixed sums. Off its edges the real
parts tend to infinity even though the coefficient of $\log\log x$
vanishes. Thus the leading matrix alone cannot decide boundedness.

Corollary~\ref{cor:separation} gives a complementary distinction.
Two functions can have equal Euler factors outside the sparse set
above and an absolutely convergent logarithmic difference even on
$\Re s=.837-b_*/2$. Yet only a vanishing proportion of their
distinct zero ordinates can match to within $o(1/\log T)$ after
any fixed affine calibration.

For a polynomial $\prod_j(1-\alpha_j z)$ we call the reciprocal
roots $\alpha_j$ its parameters.

\begin{theorem}\label{thm:quartic}
For each prime and each of finitely many coordinates, prescribe
four unit complex numbers $\lambda_{j,p,l}$, allowing repetitions.
For every sufficiently large $Q$ there are pairwise distinct
primitive entire $F_j\in\mathcal S$ with \eqref{eq:frcomp},
entire completions and
\[
 F_j(s)=\prod_p\prod_{l=1}^4(1-\alpha_{j,p,l}p^{-s})^{-1}
 \quad(\Re s>1).
\]
The four parameters in each coordinate at each prime are distinct
and unimodular. For common signs $\varepsilon_p$,
\[
 \alpha_{j,p,l}=\varepsilon_p\lambda_{j,p,l}+O(p^{-1/5000}),
 \qquad
 \prod_{l=1}^4\alpha_{j,p,l}=\prod_{l=1}^4\lambda_{j,p,l}.
\]
If the input multisets are invariant under conjugation one may
require real coefficients. The four parameters can have pairwise
distances $\gg p^{-1/5000}$.
\end{theorem}

The possible leading matrices in $([F_i,F_j]_x)_{ij}=M\log\log x
+C+o(1)$ for these quartics are exactly the convex hull of $ww^*$
with $|w_j|\le4$. For Helson zeta functions use $|w_j|=1$.
Corollary~\ref{cor:range} allows the target matrix to vary from
prime to prime. Theorem~\ref{thm:jointlocal} goes further.
For these functions, which do not vanish at one, a joint law
of the local parameters is attainable as a limit over primes
precisely when each mean trace is zero. We also exhibit a family for which all formal
pairwise tensor products continue meromorphically through $\Re s=1$
although every exterior and symmetric square has this line as a
natural boundary. No automorphy or assertion about all Dirichlet
twists is part of the construction.

\subsection{Zero data}

In Theorems~\ref{thm:frequency}--\ref{thm:quartic} we may impose
the following conclusions on the degree-four members.
Put $D=2$, $\sigma_*=.586$, $\ell_T=D\log T$, and let
$\mathcal Z_F(T)$ be the multiset of zeros $\rho=\beta+\iu\gamma$
with $\beta>1/2$ and $T\le\gamma\le2T$. Write $N_T$ for its size
and $[v]_R=\max(-R,\min(v,R))$.

\begin{theorem}\label{thm:zeros}
The constructed members have $N_T\sim T\ell_T/(2\pi)$.
Apart from $o(T\log T)$ exceptions their nontrivial zeros in
$[T,2T]$ in height are simple and within $o(1)$ of the lines
$\Re s=\sigma_*,1-\sigma_*$. For every fixed positive width
the number of such zeros outside the two strips of this width is
$O(T^{1-\delta})$ for some $\delta>0$ depending on the width.

Let $S_{F,p}(h)$ denote the sum of $h$th powers of the local
parameters at $p$. For each positive integer $h$,
\begin{equation}\label{eq:frrecover}
 S_{F,p}(h)=-2hp^{h\sigma_*}
 \lim_{R\to\infty}\lim_{T\to\infty}
 \frac1{N_T^2}\!
 \sum_{\rho,\rho'\in\mathcal Z_F(T)}
 [\ell_T(\beta-\beta')]_R\,e^{\iu h\gamma\log p}.
\end{equation}
The formula tolerates $o(T\log T)$ arbitrary insertions and
deletions and uniform perturbations of size $o(1)$ in the heights
and $o(1/\log T)$ in the real parts, with the updated sample size.
\end{theorem}

Even the real parts can be discarded. Theorem~\ref{thm:denseaffine}
recovers every multiset of local parameters and $Q$ from heights
alone in unknown affine coordinates $b\gamma+a$, $b>0$.
It suffices to know lists of size $\gg T\log T$ of which a fixed
strict majority match distinct genuine ordinates with
$T\le b\gamma+a\le 2T$ to accuracy $o(1/\log T)$ in the recorded
units. The order, accuracy and majority
conditions are sharp. Corollary~\ref{cor:denselist} gives the
exact bound on the number of possibilities below this threshold.
The reconstruction is an identification from limiting statistics.
We make no claim about a finite sample size that suffices for
a given precision.

\subsection{Background and method}

We use the usual Selberg class \cite{Sel,CG,GI}. A member is given
on $\Re s>1$ by an absolutely convergent Dirichlet series with
$a_F(1)=1$ and $a_F(n)\ll_\epsilon n^\epsilon$ for every
$\epsilon>0$. Multiplying by $(s-1)^j$ for some integer $j\ge0$
gives an entire function of finite order. Its completion
\[
 \Lambda_F(s)=Q_F^s\prod_{\ell=1}^r\Gamma(\lambda_\ell s+\mu_\ell)F(s),
 \qquad Q_F,\lambda_\ell>0,\quad\Re\mu_\ell\ge0,
\]
satisfies $\Lambda_F(s)=\omega\overline{\Lambda_F(1-\bar s)}$
with $|\omega|=1$. The Euler axiom is an expansion
$\log F(s)=\sum_{p,h\ge1}b_F(p^h)p^{-hs}$ on $\Re s>1$,
where $b_F(p^h)\ll p^{h\theta}$ for some $\theta<1/2$,
and the logarithm tends to zero on the positive real axis at infinity.
The degree $2\sum_\ell\lambda_\ell$ is additive under multiplication.
It is determined by $F$, by Stirling's formula applied on a line
$\Re s>1$ sufficiently far to the right and its reflection.

Helson zeta functions allow great freedom of meromorphic continuation.
See Seip \cite{Seip} and Andersson
\cite[Corollary 3 and Theorem 5]{And}, including the earlier
zero-free entire construction of Nazarov cited there.
A zero-free entire Helson zeta function necessarily has infinite
order. Otherwise Hadamard factorization gives the exponential of
a polynomial, and the limit one as $\sigma\to+\infty$ forces it
to be constant. For the examples here, continuation of finite
order and the exact functional equation hold together.

Gu \cite{Gu} introduced sparse large coefficients to disprove
Selberg's orthogonality assertions. Gu and Iskander
\cite[Theorems 1.3, 1.5 and 15.4]{GI} proved the full convex
range for reciprocal polynomials with $d$ unit parameters in
integer degrees $d\ge5$ and constructed examples with very small
completely multiplicative coefficients in every real degree $d>3$.
The small coefficients there have summable absolute prime series
at one, which rules out unit modulus. Their Theorem~15.4 also
establishes simplicity for almost all zeros and concentration
near two lines, at real parts $1/d$ and $1-1/d$. Gaussian
interpolation in real degree also appears in Shaibat \cite{Sha}.

We build on the local variations, randomization and radial
interpolation of \cite[\S\S4--6, 16--19]{GI}. Gu and Iskander
also couple several representations of the same local data in
\cite[Corollary 13.2]{GI}, using independent trace variables in
degree at least nine. There are two
difficulties in combining these methods. First, variations of a
single phase at one prime move several coefficients in just one
real direction. We use a real moment problem over many primes,
with a lower bound on the expected projection onto the permitted
directions. Second, after fixing the random Euler factors we must
still control multipliers that depend on these same factors.
A triangular inverse removes all small dilations before interpolation.
For the remaining ones we prove operator bounds simultaneously in
the input. We use different moments for the aggregate error and
for its concentration on individual cells. These bounds also
control the phase of the main term at most zero heights, which
gives the inverse results.

The proof of the finite interpolation theorem occupies
Sections~\ref{sec:gi-partition}--\ref{sec:frzero}.
Section~\ref{sec:denseaffine} gives the reconstruction from
ordinates. Sections~\ref{sec:helson} and~\ref{sec:quartics}
apply interpolation to finite families. The construction for
countably many frequencies in Section~\ref{sec:helsoninfty}
uses only the estimates through Section~\ref{sec:frzero}.
Section~\ref{sec:helboundary} prescribes the continuation set
exactly, and Section~\ref{sec:helbound} proves the converse
independently of the construction.
\section{A partition of the primes}\label{sec:gi-partition}

We use the subdivision method of Gu and Iskander \cite{GI}.
For the exponents in this proof it is enough to combine two published
estimates on primes in short intervals. We use the journal numbering in \cite{giGT}. Definition~1.2,
Lemma~1.3(ii) and Theorem~1.5 correspond to Definition~1.1,
Lemma~1.1(ii) and Theorem~1.3 of \arxiv{2505.24017v1}.
Tables~1 and~2 have the same numbers.

Write $\mu(\theta)$ for the exceptional exponent in
\cite[Definition~1.2]{giGT}. Thus for fixed $0<\theta<1$ and $\epsilon>0$
the set of real $x\in[P,2P]$ satisfying
\begin{equation}\label{eq:gi-weak-cheb}
 \sum_{x<n\le x+x^\theta}\Lambda(n)<x^\theta/2
\end{equation}
has Lebesgue measure $O_{\theta,\epsilon}(P^{b+\epsilon})$ whenever
$\mu(\theta)\le b$. Here $\Lambda$ is the von Mangoldt function.

\begin{lemma}\label{lem:gi-mu}
For $0<w<1$ one has $\mu(1-w)\le(51/35)w$.
\end{lemma}

\begin{proof}
Denote the zero density and additive energy exponents of
\cite{giGT} by $D(s)$ and $D^*(s)$, writing $s$ for the real
variable $\sigma$ there. Put $V(s)=(1-s)D^*(s)$. By
\cite[Theorem~1.5]{giGT}, it suffices to bound
\begin{equation}\label{eq:gi-mu-min}
 \min\left\{(1-s)D(s)+\frac{2s-1}{w},\
            V(s)+\frac{4s-3}{w}\right\}
\end{equation}
by $51/35+O(\delta)$ for $1/2\le s<1$ with
$1/w\le D(s)+\delta$, and then let $\delta\downarrow0$.
The range $s\le1/2$ contributes at most $w$ to the exceptional
exponent, as in the discussion following that theorem.

For $s\le3/4$, use the convex combination with weights
$(3-4s)/(2-2s)$ and $(2s-1)/(2-2s)$, which cancels $1/w$.
For $s\ge3/4$, use $V(s)+(4s-3)D(s)+O(\delta)$.
Here are the bounds we need from \cite[Tables~1 and~2]{giGT}.
In the third and fourth rows write $Q=5(18-19s)/(2(5s+3))$.
\[
\begin{array}{c|cc}
 s & D(s)\le & V(s)\le \\ \hline
 {}[1/2,2/3] & 3/(2-s)&(10-11s)/(2-s)\\
 {}[2/3,7/10]&3/(2-s)&(18-19s)/(4-2s)\\
 {}[7/10,3/4]&15/(3+5s)&Q+1/70\\
 {}[3/4,7/9]&15/(3+5s)&Q\\
 {}[7/9,4/5]&81/40&4(10-9s)/(5(4s-1))\\
 {}[4/5,5/6]&3/(2s)&4(10-9s)/(5(4s-1))\\
 {}[5/6,7/8]&3/(2s)&12(1-s)/(4s-1)\\
 {}[7/8,1)&3/(10s-7)&12(1-s)/(4s-1)
\end{array}
\]
For clarity, the bounds for $D$ follow by comparing linear
fractions at the endpoints after cross multiplication. The last,
infinite family in \cite[Table~1]{giGT} is bounded by
$3/(n-1)\le3/5$ for $n\ge6$. For the third row the two intervening
bounds for $V$ in \cite[Table~2]{giGT} are
$2(45-44s)/(2s+15)$ and $(457-546s)/(2(61-58s))$.
Subtracting $Q$ from each gives respectively an increasing and a
decreasing function on their indicated ranges, by differentiation.
Both differences are $196/15531<1/70$ at $s=165/226$.
In the fourth row the bounds with numerator proportional to $18-19s$
are at most $Q$ by linear comparison. The remaining bound
$4(10-9s)/(5(4s-1))$ minus $Q$ is increasing from $0.772$ to
$7/9$ and negative at $7/9$.

For the first three rows the convex combination is bounded, up to
the extra $1/70$ in the third row, by the respective functions
\[
 \frac{-1+10s-10s^2}{2(2-s)(1-s)},\quad
 \frac{13s-14s^2}{4(2-s)(1-s)},\quad
 \frac{65s-70s^2}{4(3+5s)(1-s)} .
\]
The first two are increasing and the third is decreasing on their
respective ranges by differentiation. Their maximum is $56/39$,
and $56/39+1/70<51/35$. In the fourth row the bound without the
$O(\delta)$ term is $25s/(2(3+5s))$. In the fifth row it is convex
and both endpoint values are less than $51/35$. In the sixth and
seventh rows, subtracting the bound from $51/35$ and multiplying
by $70s(4s-1)$ gives respectively
\[
 -768s^2+1018s-315,\qquad 9(6s-5)(7-8s).
\]
Both are nonnegative on the given ranges. In the last row the
upper bound agrees with $51/35$ at $7/8$ and decreases thereafter,
since its derivative is $6/(10s-7)^2-36/(4s-1)^2<0$.
This proves the estimate.
\end{proof}

\begin{lemma}\label{lem:gi-partition}
Fix a sufficiently small $\epsilon>0$. There are finitely many levels
\[
 u_0=.475-\epsilon<u_1<\cdots<u_m=.59
\]
with steps at most $\epsilon$. Put $\rho(u)=(51/35)u+5\epsilon$
for $u<u_m$ and $\rho(u_m)=1$.
For every fixed integer $k\ge2$ and every sufficiently large
dyadic $P$, the interval $(P,2P]$ admits a partition into half-open
intervals $I$ with levels $u$, of lengths $Y\asymp P^{1-u}$, such that
\[
 \sum_{I\ \mathrm{of\ level}\ u}|I|\ll P^{\rho(u)} .
\]
In every $I$, each middle third of the $k$ consecutive equal parts of
$I$ contains $\gg_k Y/\log P$ primes. The implied constants may depend on
the fixed levels. 
\end{lemma}

\begin{proof}
For prescribed levels form successive nested subdivisions of $(P,2P]$
into $2^{\lfloor u\log_2P\rfloor}$ equal intervals. Call an interval
good if the prime count in each indicated middle third is at least
$c_kY/\log P$, where the fixed positive $c_k$ is chosen small enough
for all the estimates below. Starting with good intervals at the
first level, subdivide each visited interval if every one of its
children is good, and otherwise retain it. Retain every visited
interval at the last level. If $B(v)$ is the number of bad intervals
of the full subdivision at level $v$, the total retained length at
the preceding level $u$ is
\begin{equation}\label{eq:gi-partition-length}
 \ll \min(P,P^{1-u}B(v)).
\end{equation}
Indeed, each retained parent has its own bad child.

For a child level $v$ with
$w=v+\epsilon<1$, put $\theta=1-w$. If $\mu(\theta)\le b$, then
\begin{equation}\label{eq:gi-partition-bad}
 B(v)\ll_{k,\epsilon} P^{b+\epsilon+v-1}.
\end{equation}
To see this, take the first half of a deficient middle third $J$ in
a bad interval at level $v$. For all $x$ in this half,
$(x,x+x^\theta]\subset J$ for large $P$. The contribution of proper
prime powers in such an interval is
$O((1+P^{\theta-1/2})\log^2P)=o(P^\theta)$, by counting powers
separately for each exponent. Thus outside \eqref{eq:gi-weak-cheb}
there are $\gg P^\theta/\log P$ primes in the interval.
Each prime occurs for a set of $x$ of measure $O(P^\theta)$.
If the lower bound held for a set of $x$ in the first half of $J$
of measure at least $|J|/4$, integration would give
$\gg_k P^{1-v}/\log P$ primes in $J$, a contradiction.
Consequently each bad interval accounts for $\gg_k P^{1-v}$ of
the exceptional measure, proving \eqref{eq:gi-partition-bad}.

Take $u_0=0.475-\epsilon$ and steps at most $\epsilon$ up to
$u_m=0.59$. At $u_0$ the middle thirds have length
$\gg_k P^{0.525+\epsilon}$. The lower bound for
$\pi(x+x^{0.525})-\pi(x)$ in \cite[p.~562]{giBHP} shows that all
intervals at this level are good, by packing disjoint intervals
of length $x^{0.525}$ into each middle third. For each successor
$v$ of $u$, apply Lemma~\ref{lem:gi-mu} in
\eqref{eq:gi-partition-bad} with $b=(51/35)(v+\epsilon)$. The upper
exponent in \eqref{eq:gi-partition-length} is at most
\[
 (51/35)(v+\epsilon)+\epsilon+v-u\le (51/35)u+5\epsilon.
\]
The terminal bound is the length of the entire interval.
\end{proof}

We will also use the following upper bound.

\begin{lemma}\label{lem:upper}
Every interval of length $H\ge2$ contains $O(H/\log H)$ primes.
\end{lemma}
\begin{proof}
Put $z=H^{1/8}$ and $G=\sum_{a\le z}\mu(a)^2/\varphi(a)$, with
$\mu$ and $\varphi$ the M\"obius and Euler functions. We have
$G\gg\log z$, by writing every positive integer uniquely as a square
times a squarefree integer in the harmonic sum up to $z$.
Define $y_a=\mu(a)/(\varphi(a)G)$ for $a\le z$ and
$\rho_d=d\sum_{a\le z,\ d\mid a}\mu(a/d)y_a$. Then
$\rho_1=1$, $|\rho_d|\le d$, and
$\sum_{d\le z,\ a\mid d}\rho_d/d=y_a$ by inversion.
Every prime above $z$ contributes one to the sum over the interval of
$(\sum_{d\le z,\ d\mid n}\rho_d)^2$. By counting multiples of
$[d,e]=\operatorname{lcm}(d,e)$, the sum equals
\[
 H\sum_{d,e\le z}\frac{\rho_d\rho_e}{[d,e]}+O(z^4)
 =H\sum_{a\le z}\varphi(a)y_a^2+O(z^4)
 =H/G+O(z^4).
\]
Adding the primes up to $z$ proves the assertion.

\end{proof}
\section{Radial interpolation}\label{sec:frinterp}

Throughout the construction we use $d=4$, $D=d/2=2$,
$\alpha=(d-1)/2=3/2$ and interpolation order $k=100$.
We recall the Gaussian transform of \cite[\S16]{GI} for complex measures.
\subsection{A reflected Gaussian transform}

Use a positive real variable $x$, radius $r(x)=(x/Q)^{1/d}$ and measure
\[
 d\Omega(r)=\frac{2\pi^D}{\Gamma(D)}r^{d-1}\,dr
           =\frac{\pi^D}{Q\Gamma(1+D)}\,dx.
\]
A density $H(r)$ will also denote the measure $H(r(x))\,d\Omega(r(x))$
on $x>0$. For a complex measure $\nu$ there and $y>0$ set
\[
 \Theta_\nu(y)=\int_0^\infty e^{-\pi y r(x)^2}\,d\nu(x),
 \qquad (R h)(y)=y^{-D}\overline{h(1/y)}.
\]
All Gaussian transforms used below converge absolutely. The map $R$
is a real-linear involution.

Define the real kernel
\[
 j(z)=\frac{\int_{-1}^{1}e^{-2\pi izw}(1-w^2)^{\alpha-1}\,dw}
             {\int_{-1}^{1}(1-w^2)^{\alpha-1}\,dw}.
\]
For a measure of finite variation on a bounded interval put
\[
 \mathcal J\nu(t)=\int j(r(x)t)\,d\overline\nu(x),\qquad t\ge0.
\]
This is a radial density, and
\begin{equation}\label{eq:frJ}
 \Theta_{\mathcal J\nu}=R\Theta_\nu,\qquad
 j^{(\ell)}(z)\ll_{d,\ell}(1+|z|)^{-\alpha}
 \quad(z\in\R,\ \ell=0,1,\ldots).
\end{equation}
Indeed the beta integral gives
\[
 j(z)=\sum_{m\ge0}\frac{\Gamma(D)(-\pi^2 z^2)^m}{m!\,\Gamma(D+m)}.
\]
Integrating $j(r(x)t)e^{-\pi yt^2}$ against $d\Omega(t)$ termwise
gives $y^{-D}e^{-\pi r(x)^2/y}$. The sum of the integrals of the
absolute values is $y^{-D}e^{\pi r(x)^2/y}$, bounded on each bounded
$x$-interval. For the decay, differentiate the defining integral.
For $|z|>2$ remove smooth cutoffs within distance $2/|z|$ of the
endpoints, with derivative of order $h$ bounded by $O_h(|z|^h)$.
The removed pieces contribute $O(|z|^{-\alpha})$.
After $l>\alpha$ integrations by parts, the remaining piece is
$O_l(|z|^{-l}(1+|z|^{l-\alpha}))$ since the $l$th derivative of
$w^\ell(1-w^2)^{\alpha-1}$ is $O_{l,\ell}((1-|w|)^{\alpha-1-l})$.
This proves \eqref{eq:frJ}.

\subsection{Projection onto primes}

Put $P_*=2^{\lfloor(4/5)\log_2 Q\rfloor}$. Use the partitions in
Lemma~\ref{lem:gi-partition} for dyadic $P\ge P_*$. For each resulting
$I=(a,b]$ of length $Y$ let $J(I)$ consist of the primes in the
indicated middle thirds. Also use the initial interval $(0,P_*]$.
There take primes from the middle thirds of $k$ equal parts of its
right half, putting $P=Y=P_*$. The prime number theorem gives the
same lower bound in each part. In every cell
$\#J(I)\ll Y/\log P$ by Lemma~\ref{lem:upper}, since $Y\gg P^{.41}$.

For $x\in I$ define
\begin{align*}
 t_x&=\frac{x^{1/d}-a^{1/d}}{b^{1/d}-a^{1/d}},&
 V_x&=(1,t_x,\ldots,t_x^{k-1})^{\mathsf T},&
 M_I&=\sum_{p\in J(I)}V_pV_p^{\mathsf T}.
\end{align*}
Choosing a prime in each middle third produces $k$ values of $t_p$
with a positive separation depending only on $k,d$. The Vandermonde
determinant and bounded entries give a uniform lower bound for the
least singular value of the matrix of their columns. There are
$\gg Y/\log P$ disjoint such choices, so $M_I\gg(Y/\log P)\Id$
as quadratic forms. Set
\begin{equation}\label{eq:frproj}
 A_p(x)=V_p^{\mathsf T}M_I^{-1}V_x,\qquad
 \Pi\delta_x=\sum_{p\in J(I)}A_p(x)\delta_p ,
\end{equation}
where $\delta_x$ denotes a point mass. Extend $\Pi$ by integrating on
each interval. The construction gives
\begin{equation}\label{eq:frprojbound}
 |A_p(x)|\ll\frac{\log P}{Y},\qquad
 \sum_{p\in J(I)}|A_p(x)|\ll1,\qquad
 \sum_{p\in J(I)}A_p(x)V_p=V_x .
\end{equation}
In particular the signed difference $\delta_x-\Pi\delta_x$ annihilates
all polynomials of degree less than $k$ in $r(x)$. The image of
$\Pi$ is supported on primes above $P_*/2$.

For a complex measure $\nu$ let
$d_I(\nu)=\sup_{J\ \text{prefix of}\ I}|\nu(J)|$, where either
endpoint convention at an interior cut is allowed. Since
$A_p(x)$ is a polynomial of fixed degree in the increasing
variable $t_x$ with coefficients $O(\log P/Y)$, it has total
variation $O(\log P/Y)$. Partial integration gives
\begin{equation}\label{eq:dproj}
 |(\Pi\nu)(\{p\})|\ll (\log P)d_I(\nu)/Y.
\end{equation}
The map $\Pi$ preserves the indicated moments. Idempotence on
general measures supported on the primes will not be needed.
\section{Local data and the two correction estimates}\label{sec:data}

We allow several coordinates to depend on a single real parameter
at each prime. This freedom is essential for taking powers of the
same completely multiplicative function.

\subsection{Permitted local variations}

Let $V$ be a product of $m$ copies of $\R$ or $\C$, with the real
Euclidean structure, regarded as a subspace of $\C^m$. Put
\[
 b_*=10^{-11},\qquad \kappa_0=1/1000 .
\]
The following random choices are independent from prime to prime.
At $p$ take an indicator $X_p$ of mean $p^{-b_*}$. When $X_p=1$
we call $p$ selected.
Sample a real subspace $T_p\subset V$ with orthogonal projection
$R_p$, taking $T_p=0$ at unselected primes. Suppose that
\begin{equation}\label{eq:frame}
 \E(R_p\mid X_p=1)\ \ge c_0\Id_V
\end{equation}
as quadratic forms for a fixed $c_0>0$ at every sufficiently large prime.

For $1\le j\le m$ take a polynomial $P_{j,p,c}(z)$ of degree between
one and four, constant term one, with all roots on the unit circle,
depending continuously on $c\in T_p$, $|c|\le p^{-\kappa_0}$.
At bounded primes we need only $c=0$. The polynomials must be real
in each real coordinate. For each coordinate separately we assume only that the raw
prime coefficient is centered at all sufficiently large primes,
\[
     \E\big[-P'_{j,p,0}(0)\big]=0 .
\]
There is no independence requirement between coordinates.
Suppose the following estimates hold uniformly, with fixed $B$,
\begin{align}
 \frac{P_{j,p,0}(z)}{P_{j,p,c}(z)}
 &=1+\sum_{\nu\ge1}D_{j,p,\nu}(c)z^\nu,\label{eq:localdata}\\
 D_{j,p,1}(c)&=c_j+O(|c|^2),&
 |D_{j,p,\nu}(c)|&\ll (1+\nu)^B |c|\quad(\nu\ge2).
 \label{eq:localbounds}
\end{align}
The random local choices and families are understood to be measurable.

\begin{theorem}[Simultaneous interpolation]\label{thm:interp}
For every sufficiently large real $Q$ there is a realization
of these data and corrections $c(p)\in T_p$ with $|c(p)|\le p^{-\kappa_0}$
and $c(p)=0$ for $p\le P_*/2$, such that all the functions
\begin{equation}\label{eq:global}
 F_j(s)=\prod_p P_{j,p,c(p)}(p^{-s})^{-1}\qquad(\Re s>1)
\end{equation}
are primitive entire members of $\mathcal S$ with the common completion
\eqref{eq:frcomp}. They satisfy the zero conclusions in
Theorem~\ref{thm:zeros}. They have no zeros for $\Re s>.837$.
The number of selected primes up to $x$ is
$O(x^{1-b_*}/\log x)$ for $x\ge 3$. We may impose any additional
probability-one condition and any fixed condition of positive
probability on the raw data at finitely many primes, taking $Q$
large enough.
\end{theorem}

We prove the theorem in Sections~\ref{sec:data}--\ref{sec:frzero}.
Except where otherwise stated the implied constants may depend
on all fixed data but are independent of $Q$.

\subsection{Projection onto the permitted directions}\label{sec:directions}

For the vector problem we modify \eqref{eq:frproj}. In this
subsection $I$ may also be the initial cell. On $\R^k\otimes V$
and $V$, respectively, put
\begin{align}
 M_I'&=\sum_{p\in J(I)}V_pV_p^{\mathsf T}\otimes R_p,\label{eq:Mdense}\\
 A_p'(x)&=(V_p^{\mathsf T}\otimes R_p)(M_I')^{-1}
                         (V_x\otimes\Id_V).\notag
\end{align}
With probability tending to one as $P_*\to\infty$, simultaneously
in all cells,
\begin{equation}\label{eq:successframe}
 M_I'\gg YP^{-b_*}(\log P)^{-1}\Id,\qquad
 \#\{p\in J(I):X_p=1\}\ll YP^{-b_*}/\log P .
\end{equation}
Indeed the expectation satisfies the first bound by \eqref{eq:frame}
and the estimate for $M_I$ in Section~\ref{sec:frinterp}.
For a sum of $n$ independent centered bounded real variables,
its $2h$th moment is $O_h((1+n)^h)$ by expanding and retaining only
terms without singleton indices. Apply this entry by entry with
$n\ll Y/\log P$ and $h=20$, and also to the count of selected primes.
The probability that a deviation exceeds a sufficiently small
constant times $YP^{-b_*}/\log P$ is $O(P^{-7})$ per cell,
since $Y\ge P^{.41}$. A union bound over the cells and scales suffices.

From now on $\Pi$ denotes the real-linear map in \eqref{eq:frproj}
with $A_p'$ in place of $A_p$. Its coefficients are in $T_p$.
The moment identity holds componentwise, by multiplication of
\eqref{eq:Mdense} by its inverse. In particular
\begin{equation}\label{eq:projected}
 |(\Pi\nu)(\{p\})|\ll
      X_p\,P^{b_*}(\log P)d_I(\nu)/Y,\qquad
 |(\Pi\nu)|(I)\ll d_I(\nu) .
\end{equation}
Here $d_I$ uses the Euclidean norm and $|\cdot|$ for a measure
denotes total variation. The proof is that of \eqref{eq:dproj}
using \eqref{eq:successframe}.

\subsection{Sparse sets of correcting primes}\label{sec:densemask}

The same prime may enter many composite coefficients. We give a
uniform bound that accounts for these dependencies. Put
\[
 W(n)=\prod_{p^j\parallel n}(\log(2p))^{-2j},\qquad
 w_n=W(n/P^+(n))\quad(n>1),\qquad w_1=1,
\]
where $P^+(n)$ denotes the largest prime factor of $n$. Thus
$w_p=1$, and $w_{mn}\le w_m$ for all $m,n\ge1$.

\begin{lemma}\label{lem:densemask}
Let $0<b_*\le10^{-10}$. Take independent indicators $X_p$ of
means $p^{-b_*}$ and put $X(n)=\prod_{p\mid n}X_p$.
For $0<\xi<1$, with probability at least $1-\xi$, simultaneously for all dyadic
$P\ge2$ and all intervals $I\subset[P,2P]$ of length $Y\ge P^{.40}$,
\begin{equation}\label{eq:densemask}
 \sum_{n\in I} w_n X(n)\ll YP^{-b_*}/\log P
\end{equation}
with a constant depending only on $\xi$.
\end{lemma}

\begin{proof}
First, for any real $R\ge2$ and interval $J\subset[R,2R]$ of
length $H\ge R^{.20}$,
\begin{equation}\label{eq:denseweight}
 \sum_{\substack{m\in J\\m\ \text{squarefree}}}2^{\omega(m)}w_m\ll H/\log R,
\end{equation}
where $\omega(m)$ counts distinct prime factors. Indeed, for
squarefree $j$ we have $2^{\omega(j)}W(j)\ll(\log(2j))^{-2}$.
Use $\log(2p)/\sqrt2\ge1+c\log p$ for $p\ge3$ with a fixed
$c>0$ and account for $2$ separately. Write $m=jp$ with $p$
largest. This bound suffices pointwise if $j>R^{.10}$.
For smaller $j$ apply Lemma~\ref{lem:upper} on $J/j$, giving
$O(H/(j\log R))$ choices of $p$, and use $\sum_{j\ \text{squarefree}}2^{\omega(j)}W(j)/j<\infty$.

For $r\ge0$ let $v_r$ be multiplicative on squarefree integers,
with $v_r(p)=p^{b_*}X_p$ if $p\le r$ and $v_r(p)=2$ otherwise.
We prove that, with the stated probability, for every dyadic
$P\ge2$, every closed integer-endpoint interval $I\subset[P,2P]$
of length $Y\ge P^{.30}$ and every $r$,
\begin{equation}\label{eq:maskind}
 S_r=\sum_{\substack{n\in I\\n\ \text{squarefree}}}w_n v_r(n)\le B,
 \qquad B=K Y/\log P
\end{equation}
for a fixed $K\ge1$. The individual summands are
$O(P^{b_*})$ by the pointwise bound just used with $j=n/P^+(n)$.

Put $z=(\log P)^{16}$. We first bound $S_r$ for $r\le z$.
With probability at least $1-\xi/2$ we have
\[
 U=\prod_p\left(1+\frac{W(p)(2+p^{b_*}X_p)}p\right)\le C
\]
for $C=C(\xi)$, since $\E U=\prod_p(1+3W(p)/p)<\infty$.
To bound the starting values on this event, write $n=dm$ with $d$ the product of its
prime factors at most $z$. If $d\le P^{.10}$ then $m>1$,
$w_n=W(d)w_m$ and $v_r(m)=2^{\omega(m)}$. Apply
\eqref{eq:denseweight} on $I/d$ and sum over $d$ to get a bound
$O(UY/\log P)$. If $d>P^{.10}$ it has a divisor $h$ between
$P^{.05}$ and $P^{.10}$ for sufficiently large $P$, by multiplying
its prime factors successively. Counting multiples of these $h$
bounds the number of such $n$ by
\[
 2Y P^{-.05/32}\prod_{p\le z}(1-p^{-1+1/32})^{-1}
 \le YP^{-.05/32+o(1)}.
\]
Indeed the logarithm of the product is $O(z^{1/32})$.
The individual bound $O(P^{b_*})$ makes this contribution
$o(Y/\log P)$. Thus $S_r\le B/2$ for $r\le z$ once $K$ is large.

Reveal the remaining primes in increasing order. The increment at
$z<p\le 2P$ is $a_p(X_p-2p^{-b_*})$, where
\[
 a_p=p^{b_*}\!
 \sum_{\substack{m\in I/p,\ p\nmid m\\m\ \text{squarefree}}}
       w_{pm}v_{p-1}(m)
\]
is determined by earlier revelations. If \eqref{eq:maskind} holds
at all smaller dyadic scales, then
\begin{equation}\label{eq:maskstop}
 a_p\le B/(16\log P)
\end{equation}
for all sufficiently large $P$, uniformly in $K\ge1$. For $p>\sqrt P$
the individual bound gives $a_p\ll P^{b_*}(Y/\sqrt P+1)$.
For $z<p\le\sqrt P$ cover $I/p$ in at most two dyadic ranges
$[D,2D]$ with $D\asymp P/p$. Enlarge each piece within its range
to a closed integer-endpoint interval of length at least $D^{.30}$
and at most $Y/p+D^{.30}+2\ll Y/p^{.30}$.
Using $w_{pm}\le w_m$ and \eqref{eq:maskind} there with $r=p-1$
gives $a_p\ll Bp^{b_*-.30}$. This proves \eqref{eq:maskstop}.

Neither the event $U\le C$ nor the preceding-scale conditions are
used for conditioning, as both may involve future revelations.
For each fixed $P,I$ freeze $S_r$ just before the first step
$p>z$ violating \eqref{eq:maskstop}, using only the past.
Write $\widehat S_r$ for the resulting process. For $t=16\log P/B$,
$\exp(t(\widehat S_r-S_z))$ is a nonnegative supermartingale
starting at one at $r=z$. Indeed, at an unfrozen step $x=ta_p\in[0,1]$
and the conditional mean of its multiplicative change is
\[
 e^{-2p^{-b_*}x}\big(1+p^{-b_*}(e^x-1)\big)\le1.
\]
Stopping at the first crossing shows that the probability of
$\widehat S_r-S_z>B/2$ at any step is at most $P^{-8}$.

Choose a starting scale large enough for all these
estimates and for the union bound over $O(P^2)$ intervals at
each subsequent dyadic scale to cost at most $\xi/2$. Increase $K$
to cover all smaller scales deterministically.
On $U\le C$, at the first failing scale in \eqref{eq:maskind},
there is no freezing and a crossing must have occurred. This proves
\eqref{eq:maskind} with probability at least $1-\xi$. Taking $r=2P$
gives \eqref{eq:densemask} for the squarefree terms even when
$Y\ge P^{.30}$. Arbitrary endpoints cost at most two extra units
of length by enlargement.

Finally write $n=hm$ with $h$ the product of the full prime
powers of exponent at least two, so $m$ is squarefree.
For $h\le P^{.06}$ use $w_nX(n)\le w_mX(m)$ and the squarefree
bound on $I/h$, covering in dyadic ranges as above since
$Y/h\ge P^{.34}$. The resulting sum is
\[
 \ll\frac{YP^{-b_*}}{\log P}\sum_{h\ \text{powerful}} h^{-1+b_*}
 \ll\frac{YP^{-b_*}}{\log P},
\]
since every powerful number is a square times a cube.
For $h>P^{.06}$ we have $a^2\mid n$ with
$a=\prod_{p^j\parallel h}p^{\lfloor j/2\rfloor}\ge h^{1/3}>P^{.02}$.
For $a\le P^{1/3}$ sum $Y/a^2+1$ over $a$. For larger $a$ sum
$1+Y/\sqrt{Pm'}$ over $m'=n/a^2\le2P^{1/3}$ by counting
$a$ first at fixed $m'$. Together these give
$O(YP^{-.02}+P^{1/3})$ integers, each of weight at most one.
This completes the proof.
\end{proof}

Apply Lemma~\ref{lem:densemask} with $\xi$ smaller than half the
probability of any prescribed event. The prime part of
\eqref{eq:densemask} on each full dyadic interval gives the claimed
count by summation. We will use the full bound for composites.

\subsection{Two norms}\label{sec:dnorms}

Write $\|h\|_{q,P}=(P^{-1}\int_P^{2P}|h(x)|^q\,dx)^{1/q}$,
using a sum instead for sequences. Letters $P,L,M$ for scales
will denote powers of two. At the bottom scale we include $1$
as necessary. Use the two pairs
\begin{equation}\label{eq:qs}
 (q,s_q)=(2,.163),\ (5,.120),\quad
 \eta=10^{-4},\quad\gamma=10^{-4},\quad\tau=10^{-7}.
\end{equation}
The exponents are exact decimals. A small parameter $\lambda>0$
will be fixed before taking $Q$ large. Impose $c(p)\in T_p$,
$c(p)=0$ for $p\le P_*/2$ and
\begin{equation}\label{osc:cbudget}
 |c(p)|\le p^{-\kappa_0},\qquad
 \sum_{P<p\le2P}|c(p)|^q p^{q s_q}\le
      \lambda^q P(\log(2P))^{-16}
 \qquad(q=2,5).
\end{equation}
The two bounds with $q$ hold at every dyadic $P\ge1$. For
continuous $V$-valued densities relative to $dx$ use the norm
\begin{equation}\label{osc:hbudget}
 \|h\|_{\mathcal V}=
 \sup_{x\ge0}(1+x)^\gamma|h(x)|
   +\sum_{q=2,5}\sup_{P\ge1}P^{s_q+\eta}\|h\|_{q,P}.
\end{equation}
This is a real Banach space. The two norms at the primes play
different roles. The second moment gives the best estimates on
the shortest cells in aggregate. The fifth moment controls the
cost of concentrating the error on a small fraction of the cells
and, after projection, bounds each prime coefficient.

\subsection{Composite coefficients of the correction}

We identify $c$ also with the measure $\sum_p c(p)\delta_p$.
Write $\mathcal C=\sum_{n\ge1}C(n)\delta_n$ for the vector measure
of the Euler quotients \eqref{eq:localdata}. Thus $C(1)=\mathbf1$
and, coordinatewise, $C$ is multiplicative with prime powers
$D_{j,p,\nu}(c(p))$. Set $\mathcal R=\mathcal C-\mathbf1\delta_1-c$.
We prove that
\begin{align}
 \|C\|_{q,P}&\ll P^{-s_q},\label{eq:clq}\\
 \sum_{P<p\le2P}p^{qs_q}|(\Pi\mathcal R)(\{p\})|^q
 &\ll \lambda^{2q}P(\log(2P))^{-16} \quad(q=2,5).\label{osc:pure}
\end{align}
Here and below constants in the estimates for the correction can
be chosen independently of $\lambda$ for $0<\lambda\le1$, once
$Q$ is sufficiently large in terms of $\lambda$.

Use a multiplicative majorant $e$ given by
\[
 e(p^r)=(C_1(1+r)^B |c(p)|)^q p^{r q s_q},\qquad e(1)=1,
\]
with $C_1,B$ sufficiently large, so $|C(n)|^q n^{qs_q}\le e(n)$
for $n>1$. Put $e'(n)=e(n)W(n)^{1-q}$ and let $\Omega(n)$ count
prime factors with multiplicity. We have
\begin{align}
 &\sum_p e'(p)/p\ll\lambda^q,\notag\\
 &\sum_p\sum_{r\ge2}
        \frac{2^r e'(p^r)(\log(2p))^{16}}{p^r}
           \ll\lambda^{2q},\qquad
 \sum_{n>1}\frac{2^{\Omega(n)}e'(n)}{n}\ll\lambda^q .
 \label{eq:dpow}
\end{align}
Indeed the first sum converges by \eqref{osc:cbudget}, since
$16-2(q-1)>1$. In the second the sum for $p\asymp L$, at a
fixed $r$, is bounded by
\[
 \lambda^q (C_2\log(2L))^{C_2r} L^{-(r-1)(1-qs_q)}.
\]
Here $1-qs_q\ge.4$ and $L\ge P_*/2$ on dyadic blocks with
nonzero terms. The sum has a power saving in $P_*$, giving the
extra $\lambda^q$. The last estimate follows by multiplying out.

For a composite $n=jp^r\in(P,2P]$ with $p$ its largest prime
factor and $p\nmid j$, put $a=\Omega(j)+r$. Then $p>P^{1/a}$.
If $r=1$ we have $j>1$. For fixed $j$, the sum of $e(p)$ over
$P/j<p\le 2P/j$ subject to $p>P^{1/a}$ is
$\ll\lambda^q(P/j)a^{16}(\log(2P))^{-16}$ by a dyadic covering.
Multiply by $e'(j)$ and use \eqref{eq:dpow} and $a^{16}\ll 2^a$.
If $r\ge2$ use
\[
 e(n) w_n^{1-q}\le e'(j)e'(p^r),\qquad
 1\ll\frac{P}{jp^r}
       \left(\frac{a\log(2p)}{\log(2P)}\right)^{16}.
\]
Now \eqref{eq:dpow} again applies, allowing $j=1$. This proves
\begin{equation}\label{osc:divbudget}
 \sum_{\substack{P<n\le2P\\ n\ \text{composite}}} e(n)w_n^{1-q}
 \ll\lambda^{2q}P(\log(2P))^{-16}.
\end{equation}
It implies \eqref{eq:clq} together with the prime bound.

For $\mathcal R$ the prime term has norm $O(|c(p)|^2)$.
Consequently the analogous sum over primes with
$|\mathcal R(\{p\})|^q p^{qs_q}$ in place of $e(n)w_n^{1-q}$
satisfies the bound in \eqref{osc:divbudget} by the pointwise
saving and the cutoff. On any cell of level $u$ every atom of
$\mathcal R$ has $X(n)=1$. By H\"older's inequality,
\[
 d_I(\mathcal R)^q\le
   \left(\sum_{n\in I}w_nX(n)\right)^{q-1}
   \sum_{n\in I}|\mathcal R(\{n\})|^q w_n^{1-q}.
\]
The factor in parentheses is $\ll YP^{-b_*}/\log P$ by
\eqref{eq:densemask}. This and the count in \eqref{eq:successframe}
cancel all powers of $P^{b_*}\log P/Y$ from \eqref{eq:projected}
when summing over the output primes. Explicitly,
\[
 \sum_{p\in J(I)}|(\Pi\mathcal R)(\{p\})|^q
   \ll\sum_{n\in I}|\mathcal R(\{n\})|^q w_n^{1-q}.
\]
By \eqref{osc:divbudget}
the result is \eqref{osc:pure} for $P\ge P_*$. On the initial
interval only the quadratic prime error occurs, supported above
$P_*/2$. Use the same argument on that half, with all scales
comparable to $P_*$. No other output primes occur.
\section{A triangular inverse and simultaneous cancellation}\label{sec:signs}

We work with one coordinate at a time until the projection is
applied. Write $b(n)$ for the raw multiplicative coefficients
defined by the local factors $1/P_{j,p,0}$. They and their
Dirichlet inverse are bounded in modulus by the four-fold divisor
function $d_4$. We use $\ll_* P^a$ for a bound
$\ll_\delta P^{a+\delta}$ with a fixed positive loss as small
as required. We take the accumulated loss in any power estimate
below $10^{-12}$. A finite number of losses can be absorbed into
any prescribed loss by choosing each sufficiently small. The
losses are fixed before taking $Q$ large or choosing random data.
This notation does not require one sample to work for all $\delta$.

\subsection{Removing small multipliers}

For $y\ge1$ put
\[
 \mathcal B\delta_y=\sum_{m\ge1} b(m)\delta_{my},\qquad
 \mathcal A\delta_y=\sum_{m\le L_y^\tau} b(m)\delta_{my},
 \qquad
 L_y=\begin{cases}
 P_* & 1\le y\le P_*,\\
 L & L<y\le2L,\quad L\ge P_* .
 \end{cases}
\]
Take $\mathcal A$ to be the identity on $0<y<1$. Put
$\mathcal U=\mathcal A^{-1}$, $\mathcal D=\mathcal U\mathcal B$.
The inverse is triangular on $[1,\infty)$ and has only finitely
many dilates in each bounded interval. The operator $\mathcal B$
is only used on measures supported in $[1,\infty)$.
All these definitions apply to measures by superposition.

An integer is powerful if every prime divisor occurs with
exponent at least two. Include $1$ among these integers. Write
$m=hn$ with $h$ the product of the full prime powers of exponent
at least two in $m$, so $n$ is squarefree and $(h,n)=1$.
Write $a(m,y)$ for the mass of either $\mathcal U\delta_y$ or
$\mathcal D\delta_y$ at $my$. For $1\le y\le my\le2P$,
\begin{equation}\label{eq:powerfulfactor}
 a(m,y)=d(m,y)\prod_{p\mid n}b(p),\qquad
 |a(m,y)|+|d(m,y)|\ll_*1,
\end{equation}
where $d(m,y)$ depends only on the polynomials at primes dividing
$h$. The coefficient at $m=1$ is one. For $\mathcal D$ the
coefficients vanish when $P<my\le2P$ and $1<m<P^{\tau/2}$ for
large $P$.

To prove these assertions let $\mathcal A'$ be the operator with
the same cutoff using the Dirichlet inverse of $b$. For
$\mathcal E_1=\mathcal A\mathcal A'-1$ the terms with $m\le L_y^\tau$
all vanish by convolution because the cutoff is nondecreasing.
Thus
\[
 \mathcal U=\mathcal A'\sum_{j\ge0}(-\mathcal E_1)^j .
\]
The right inverse is also a left inverse, since $\mathcal A-1$
is nilpotent after restriction to any bounded range in $[1,\infty)$.
The analogous small-multiplier cancellation for $\mathcal D$
follows also from $\mathcal D=1+\mathcal U(\mathcal B-\mathcal A)$
and $L_y\ge y/2>P/(2m)$ when $my>P$. Each step from
$\mathcal E_1$ multiplies the source by at least two and, once
the source is large, increases its logarithm by a factor at least
$1+\tau/2$. There are at most $J=O_\tau(\log\log(8P))$ steps.
The nonvanishing terms of each step agree with those of
$\mathcal A\mathcal A'$. At any prime occurring once in $m$, exactly one local
term in each path contributes the factor $b(p)$ or its negative.
Remove all these factors, without dividing by any of them.
The sum of absolute values of the remaining terms for fixed $m$
is still bounded by $\sum_{j\le J}d_{4(2j+2)}(m)$ using Dirichlet
convolution. For fixed $0<\epsilon<1$,
\[
 d_l(m)\le m^\epsilon\prod_{p\mid m}(1-p^{-\epsilon})^{-l}
 \le m^\epsilon\exp\big(O_\epsilon(l(\log(2P))^{1-\epsilon})\big)
\]
by ordering the $O(\log P)$ distinct primes. This gives the
claimed bound. As functions of $y$ the coefficients for fixed
$m$ can change only when $ry$ crosses $1$ or a dyadic endpoint
for some divisor $r$ of $m$.

\subsection{Cancellation from centered prime coefficients}

We give the probabilistic bound that allows the correcting prime
coefficients to be chosen after all the raw data are known.
For $LM\asymp P$, take a deterministic family of disjoint
subintervals $J$ of $(P,2P]$ of lengths at most $Z$, $1\le Z\le P$.
With rows $J$ and columns $l$ consider
\begin{equation}\label{osc:matrix}
 \left(\sum_{\substack{m\asymp M\\m(l+r)\in J}}
        a(m,l+r)\right)_{J,l},\qquad l+r\asymp L,\quad 0\le r\le1 .
\end{equation}
We may include the bottom integer $1$ in the source and restrict
the dyadic blocks by fixed endpoints. With probability tending to
one as $P_*\to\infty$, simultaneously for all dyadic $P\ge P_*$,
both coefficient arrays, all such scales, all $r$ and all the
families of cells and subdivisions used below, we have
\begin{equation}\label{osc:matop}
 \|\eqref{osc:matrix}\|_{\ell^2\to\ell^2}\ll_* (Z+M)^{1/2}.
\end{equation}
This holds for polynomially many deterministic families of
polynomial size per scale. There are only polynomially many
changes as $r$ varies, by the cutoff description above and the
interval indicators. For every interval $J\subset[1,2P]$ and
$1\le y\le2P$ we shall also have
\begin{equation}\label{osc:scalar}
 \left|\sum_{\substack{m\asymp M\\ my\in J}}a(m,y)\right|
 \ll_* M^{1/10}(1+|J|/y)^{1/2}.
\end{equation}
The loss $M^{1/10}$ in the scalar estimate will be compensated
by a separate bound on short sources.

Here are details of the matrix moment estimate. Write $\|\cdot\|_{2k,S}$
for the Schatten norm, the $\ell^{2k}$ norm of the singular values.
For deterministic finite rectangular matrices $B_i$ and independent
signs $\varepsilon_i$,
\begin{equation}\label{osc:kh}
 \left(\E\left\|\sum_i\varepsilon_i B_i\right\|_{2k,S}^{2k}\right)^{1/(2k)}
 \le C\sqrt{k}\max\left(
  \left\|\begin{bmatrix}B_1&\cdots&B_n\end{bmatrix}\right\|_{2k,S},
  \left\|\begin{bmatrix}B_1\\ \vdots\\ B_n\end{bmatrix}\right\|_{2k,S}
 \right).
\end{equation}
To see this, dilate the $B_i$ to Hermitian block matrices $A_i$
with off-diagonal blocks $B_i,B_i^*$. Replacing signs by independent
real standard Gaussians $g_i$ costs at most a factor
$1/\E|g_1|$ by Jensen's inequality conditional on their signs.
For $G=\sum_i g_i A_i$, integration by parts gives
\[
 \E\Tr G^{2k}
 =\sum_i\sum_{j=0}^{2k-2}
          \E\Tr(A_i G^j A_i G^{2k-2-j})
 \le (2k-1)\E\Tr\left(\left(\sum_i A_i^2\right)|G|^{2k-2}\right).
\]
For the inequality diagonalize $G$ and use the weighted arithmetic-geometric
mean inequality on the two absolute eigenvalues in each summand,
then interchange the eigenvalue indices. The case $k=1$ is immediate.
H\"older's inequality for traces and expectation gives the claimed
bound since $\sum_i A_i^2$ is block diagonal. The trace inequality
here also follows by diagonalizing $|G|$ and applying Jensen to
the diagonal entries of the positive matrix $\sum_i A_i^2$.

The same inequality holds, with $8C$ in place of $C$, for
independent centered complex scalars of modulus at most four.
Subtract independent copies by conditional Jensen. The
differences have a joint law invariant under independent changes
of sign. Insert these signs and condition on the differences
in \eqref{osc:kh}. The two concatenated matrices are obtained
from the original ones by multiplying on one side by a block
diagonal matrix of norm at most eight.

Fix $N$ such that $\E b(p)=0$ for $p>N$ and condition on the
polynomials at the smaller primes. Refine the factorization to
\[
 m=e h n
\]
where $e$ contains all prime powers from primes $\le N$, $h$
is the powerful part of $m/e$ and $n$ its coprime squarefree
part. The factorization \eqref{eq:powerfulfactor} now holds with
the remaining coefficient depending only on primes dividing $eh$,
by absorbing any single factors at the small primes.

First fix $e,h$ in \eqref{osc:matrix}, and condition also on the
polynomials at primes dividing $h$. Group by $s=\omega(n)$, so
$s=O(\log P/\log\log P)$ by comparison with $s!$.
For $s>0$ color the remaining primes independently with $s$
colors, keep terms using all colors and average over colorings,
multiplying by $s^s/s!\le \exp(s)$.
For a fixed coloring apply the centered form of \eqref{osc:kh}
successively to the $s$ classes, conditioning at each step
on the other variables. More explicitly, for the matrix $B$ of
this sum the resulting conditional bound is
\[
 \left(\E\|B\|_{2k,S}^{2k}\right)^{1/(2k)}
 \le (8C\sqrt{k})^s\!
 \left(\sum_{A\subseteq\{1,\ldots,s\}}
                 \|B_A\|_{2k,S}^{2k}\right)^{1/(2k)} .
\]
Here $B_A$ places the prime indices of colors in $A$ on the
rows and those of the other colors on the columns, retaining
the coefficients after removal of the single prime factors.
The inequality follows by bounding the maximum of two
$2k$th powers by their sum at each step. The case $s=0$ simply
uses the original matrix for $n=1$. All these costs, including
$2^{s/(2k)}$, are $P^{o(1)}$ for fixed $k$.

In $B_A$ write $n=ab'$ where $a$ is the product of the primes
adjoined to the row and $b'$ the product of those adjoined to the
column. These products determine the prime indices in color order.
For $a\asymp A_1$, a row $(J,a)$ has
$O((M/(ehA_1))(1+Z/M))$ possible entries by counting $b'$ then
$l$, and a column $(l,b')$ has $O(A_1)$ by disjointness of the
intervals. The same counts hold for an empty group of colors.
Each entry is $\ll_*1$. The row and column sum bound gives
operator norm $\ll_*(Z+M)^{1/2}/\sqrt{eh}$. There are $O(P)$
nonzero entries by counting pairs $(m,l)$, so the Schatten norm
costs at most a further $O(P^{1/(2k)})$.
Remove the conditioning, average over colorings and sum the bounds
by the triangle inequality in the moment norm. The sums over the
dyadic $A_1$ and $s$ cost at most logarithms. For the others use
\begin{equation}\label{eq:epowers}
 \sum_{\substack{h\le 2M\\h\ \mathrm{powerful}}}h^{-1/2}
 \ll\log(2M),\qquad
 \sum_e e^{-c}=\prod_{p\le N}(1-p^{-c})^{-1}<\infty
 \quad(c>0).
\end{equation}
The first follows by writing $h=a^2 b^3$ with $b$ squarefree.
This proves the required matrix moment bound.

\paragraph{The scalar estimate.}
For fixed $e$ the possible $m/e$ lie in an interval of $H$
consecutive positive integers of size $\asymp R=M/e$, before
imposing coprimality to the small primes. We may
suppose $H\ge1$, so $R\gg1$ and $H\ll R$.
Let $N_n$ count the possible powerful factors $h$ at a fixed $n$.
We claim
\begin{equation}\label{eq:powinterval}
 N_n\ll (R/n)^{1/5}+H/\sqrt{Rn},\qquad
 \sum_n N_n^2\ll HR^{1/5}+\frac{H^2}R\log(2+R).
\end{equation}
Indeed $h=a^2b^3$ has size $\asymp X=R/n$ and lies in an
interval of length at most $H/n$. For $b\le X^{1/5}$ count
$a$ by spacing, giving $O(1+(H/n)X^{-1/2}b^{-3/2})$ per $b$.
Otherwise $a\ll X^{1/5}$ and counting $b$ at fixed $a$ costs
$O(1+(H/n)X^{-2/3}a^{-2/3})$. This proves the first estimate
after summation. For the second, bound
$N_n^2\ll R^{1/5}N_n+H^2/(Rn)$ using the first estimate, then
use $\sum_n N_n\le H$ and $n\ll R$.

To sum at fixed $n$ without allowing the random powerful factors
to affect the single prime factors, first color primes above $N$
independently red or blue with equal probabilities. Keep only
terms with $h$ blue and $n$ red, multiply by
$2^{\omega(hn)}=P^{o(1)}$ and average over colorings.
For fixed colors condition on the blue polynomials. The sum is
now a multilinear polynomial in the centered red coefficients,
with the coefficient of $\prod_{p\mid n}b(p)$ bounded by
$\ll_* N_n$. Group again by $s=\omega(n)$ and use the color
argument with $s$ classes just given on the red primes alone. For scalar entries
each rearranged matrix has Schatten norm bounded by its
Hilbert--Schmidt norm, at most $\ll_* (\sum_n N_n^2)^{1/2}$.
This gives conditional $2k$th moment norm $\ll_* H^{1/2}R^{1/10}$
by \eqref{eq:powinterval}. The bounds are uniform in the blue
polynomials, so undo the conditioning and average. Since
$H\le 1+|J|/y$, summing over $e$ by \eqref{eq:epowers} with
$c=1/10$ proves the scalar moment estimate.

Fix the intended power loss in \eqref{osc:matop} and
\eqref{osc:scalar}. Taking the losses in the intermediate steps
smaller and $k$ sufficiently large, Markov's inequality gives
failure probability $O(P^{-C_1})$ for any prescribed $C_1$.
The scalar sum likewise has only polynomially many choices since
its multiplier endpoints are integers and the coefficient changes
in $y$ are at a polynomial number of deterministic cutoffs.
A union bound over these choices, the indicated matrices and
the dyadic scales proves both assertions. Here $k$ in the moment
argument is independent of the order of interpolation.

\paragraph{Uniformity at finitely many primes.}
If $b$ is completely multiplicative with $|b(p)|=1$, both
bounds apply simultaneously over \emph{all} choices of the
phases at $p\le N$, with constants depending on $N$. Indeed
every dilation coefficient is $b(m)$ times a deterministic
number by complete multiplicativity. For each fixed $e$ the
factor $b(e)$ is therefore a common unit scalar. In both
moment proofs the supremum is bounded before summing over
$e$ by the same triangle inequality, omitting this factor.
The resulting event depends only on the phases at $p>N$.

The raw operator estimates in each coordinate pull back to the
original joint law. A union bound requires no independence across
coordinates or between these estimates and the frame event.
Together with \eqref{eq:successframe} and Lemma~\ref{lem:densemask},
we fix a realization with all these properties and any additional
conditions in Theorem~\ref{thm:interp}. The operator bounds permit
the sources in the matrices to depend on all the polynomials.
\section{Bounds on all cell prefixes}\label{sec:prefix}

For $c$ satisfying \eqref{osc:cbudget} and a continuous density
$h$ with $\|h\|_{\mathcal V}\le1$, put
\begin{equation}\label{osc:Kdef}
 K=\mathcal D\mathcal C-c-\mathcal U(h\,dx)
   =\mathcal R+\mathbf1\delta_1+
       (\mathcal D-1)\mathcal C-\mathcal U(h\,dx).
\end{equation}
We prove that $c'=-\Pi K$ is admissible and bound the energy
of $(1-\Pi)K$. The latter estimate will be used for both the
radial transform and the Mellin integral.

Every individual mass of $K$ at an integer $\le2P$ and its density
on $(0,2P]$ are $\ll_*1$ for $P\ge P_*$. Indeed the bounds
\eqref{eq:localbounds} give $|C(n)|\ll_\varepsilon n^\varepsilon$
for every $\varepsilon>0$, by bounding the polynomial in the prime
exponent by a divisor function of fixed order, or directly by the
Euler factors. Sum over divisors for the atoms, and over $m$ with
the extra Jacobian factor $1/m$ for densities. Use the identity
on $0<y<1$ for $\mathcal U$.

\subsection{The initial cell}

On $(0,P_*]$ we have
$K=\mathcal D(\mathbf1\delta_1)+\mathcal R-\mathcal U(h\,dx)$
since $c$ is supported above $P_*/2$. For the terms other than $\mathcal R$ sum \eqref{osc:scalar}
over dyadic multipliers $M\ll P_*/y$, with $y\ge1$.
The total on any prefix is
\[
 \ll_* 1+P_*^{3/5}
          \left(1+\int_1^{P_*}|h(y)|y^{-3/5}\,dy\right)
 \ll_* P_*^{1-s_2-\eta}.
\]
Indeed the integral at $y\asymp L$ is
$O(L^{2/5-s_2-\eta})$ by the second moment, a positive power. The projection is supported
above $P_*/2$ and its entries for these terms are
$\ll_*P_*^{-s_2-\eta+b_*}$ by \eqref{eq:projected}.
Together with \eqref{osc:pure} this suffices for both moment bounds
on $c'$ for small $\lambda$ and then large $Q$. For the pointwise
bound the quadratic prime error on this cell can instead be included
using $\sum_{p\le P_*}|c(p)|^2\ll P_*^{1-2s_2}$.

\subsection{A mixed estimate at two exponents}

Fix a dyadic $P\ge P_*$ and a level $u$ there. Subdivide each of
its cells of length $Y\asymp P^{1-u}$ into equal subcells $J$
of length $Z\asymp P^{1-v}$, $u\le v\le1$. Use dyadic subdivisions,
including the original cells for $v=u$, down to lengths between
$1$ and $2$. For any measure $\nu$ put
\[
 N_{q,v}(\nu)=\left(\frac ZP\sum_J
       \left(\frac{d_J(\nu)}Z\right)^q\right)^{1/q}.
\]
Write $a_2=1/2$, $a_5=.637$, $\delta_1'=10^{-9}$. We claim that
\begin{align}
 N_{q,v}(K-\mathcal R)&\ll_*P^{-s_q-\delta_1'+a_q(v-u)},
             \label{eq:mix}\\
 N_{q,v}(K)&\ll_*P^{-s_q+a_q(v-u)},\qquad
 N_{2,v}(K)\ll_* P^{-\min(s_2,(1-v)/2)}.\label{eq:prefboth}
\end{align}
Rounding $v$ to the mesh costs only constants. The contribution
from $\mathcal R$ is $\ll P^{-s_q}$ by \eqref{eq:clq}, the prime
bound and H\"older in each $J$, since $Z\ge1$.

Consider dyadic multipliers $m\asymp M$ with source $y\asymp L$,
$LM\asymp P$. For $(\mathcal D-1)\mathcal C$ we have
$M\gg P^{\tau/2}$. For $\mathcal U(h\,dx)$ with $M\le P^\tau$,
the density itself has $q$ norm on this scale
\[
 \ll_* \sum_{m\asymp M} m^{-1}(P/m)^{-s_q-\eta}
 \ll_* P^{-s_q-\eta+\tau(s_q+\eta)} .
\]
This suffices by H\"older on the subcells.

For the remaining multiplier blocks the map from the source
values to the integrals on one arbitrary mesh prefix per $J$ has
$\ell^2$ operator norm $\ll_* (Z+M)^{1/2}$, or the same norm
from $L^2(dx)$ for the density. Here are the details about prefixes.
At each depth of the bisections of every $J$, use
\eqref{osc:matop} for all the subintervals at that depth, with
the original upper length bound $Z$. Each prefix up to a grid
point is a disjoint union of at most one such interval at each
depth, allowing the whole cell. The triangle inequality gives
the estimate with only a logarithmic loss down to a mesh shorter
than $1/2$. For densities write
$x=l+r$ on the source and integrate the resulting matrices over
$0\le r\le1$, using Cauchy--Schwarz. For each fixed $r$ the
support points are at $m(l+r)$. 
For arbitrary prefixes the residual intervals $J_0$ after this
decomposition are disjoint and of length less than $1/2$. In an
atomic row at most one product integer and hence $\ll_*1$ pairs
occur. For a density the total integration length in each row
is $\sum_{m\asymp M}|J_0|/m\ll1$. Cauchy--Schwarz in each row
thus bounds the squared output by $\ll_*1$ times the sum or
integral of squared input values over its pairs. Upon summing
over rows each source is counted at most once per multiplier.
The residual operator norm is $\ll_* M^{1/2}$, proving the full
estimate for arbitrary prefixes.

The $\ell^\infty$ operator bound for arbitrary prefixes is
$\ll_* Z$, by the divisor bound for atoms. For continuous input
of supremum norm one, the intervals of integration have lengths
at most $Z/m$, giving the same result. Interpolate these two
bounds by the Riesz--Thorin theorem, divide the output by $Z$
and use normalized source and target measures. Writing $\theta=1/q$, the resulting
factor in the $q$ norm is
\begin{equation}\label{osc:opq}
 \ll_*\left(\frac{Z+M}{ZM}\right)^\theta .
\end{equation}
Indeed the change of normalizations gives $(ZL/P)^\theta$,
while interpolation gives $(Z+M)^\theta Z^{-2\theta}$.
Each row may use its own prefix, so we can take suprema.

When $M\le Z$ this gives $\ll_* M^{-1/q}L^{-s_q}$ by
\eqref{eq:clq} or \eqref{osc:hbudget}. This is
$\ll_* P^{-s_q-\delta_1'}$ since
$M\ge P^{\tau/3}$ and $(1/q-s_q)\tau/3>2\cdot10^{-9}$.
For $M\ge Z$ equation \eqref{osc:opq} gives
$\ll_* Z^{-1/2}L^{-s_2}$ in the second moment norm. In particular
the last bound in \eqref{eq:prefboth} follows.

For the fifth moment we improve on direct interpolation of
operator norms. Still suppose $M\ge Z$ and put
$\ell=\log L/\log P$, so $0\le\ell\le v+O(1/\log P)$.
For $L\ge Z$ the largest normalized prefix is
\begin{equation}\label{eq:row}
 \ll_* Z^{-1/2} L^{1/2-s_2}.
\end{equation}
Indeed each integer source gives $O(1)$ hits and there are
$\ll_* Z$ pairs in all by the divisor bound. Cauchy--Schwarz
and \eqref{eq:clq} prove the estimate. For continuous input use
\[
 \int_{y\asymp L}
   \left(\sum_{m\asymp M}\one_J(my)\right)^2dy\ll Z.
\]
The multiplicity is bounded by $1+O(Z/L)$ and the sum of the
lengths is $O(Z)$. Interpolating the actual output between the
second moment and this supremum gives a fifth moment norm
$\ll_*Z^{-1/2}L^{.137}$, saving at least
$.5-.637v$ in the exponent.

If $L\le Z$, sum over the multipliers for each source first.
Both the absolute bound and \eqref{osc:scalar} apply. The
absolute source mass is $\ll L^{1-s_2}$, so after division by
$Z$ the largest prefix is
\[
 \ll_* \min\{L^{-s_2},\,Z^{-1/2}M^{1/10}L^{1/2-s_2}\}.
\]
Interpolating as above with $Z^{-1/2}L^{-s_2}$ in the second
moment, with weight $2/5$ on the latter, yields fifth moment
saving at least
\[
 \max\{.2(1-v)+.163\ell,\ .44-.5v-.077\ell\}
       \ \ge\ .363-.40375v .
\]
The inequality takes the weighted average with weights
$77/240$ and $163/240$. Since $u\le.59$ and $v\ge u$, the
savings in both cases are at least $.12417-.637(v-u)$.
For the second moment the saving is at least
$(1-v)/2\ge .205-(v-u)/2$. This proves \eqref{eq:mix}
and \eqref{eq:prefboth} after summing the logarithmically many
blocks. 

\subsection{The projection and the energy}

At $v=u$, applying \eqref{eq:projected} and \eqref{eq:successframe}
to $K-\mathcal R$ gives a contribution to the $q$th root of
the moment sum in \eqref{osc:cbudget} bounded by
\[
 \ll_* P^{1/q-\delta_1'+b_*}
\]
by \eqref{eq:mix}. For the tightest case $q=5$ the saving before
reserving $\delta_1'$ was $.08\tau/3>2.6\cdot10^{-9}$. The
projection costs at most $10^{-11}$ in the exponent besides
logarithms. We absorb all logarithms, divisor losses and the
finite number of power losses within the aggregate $10^{-12}$
allowance in Section~\ref{sec:signs}. The part from
$\mathcal R$ is controlled by \eqref{osc:pure}. Taking $\lambda$
small and then $Q$ sufficiently large yields the claimed moment
bounds. For the pointwise requirement use \eqref{eq:prefboth}
with $q=5$ on a single cell. Each projected coefficient is
\[
 \ll_* P^{b_*+u/5-s_5}\le P^{b_*-.002}
 \quad\text{up to the indicated loss.}
\]
This suffices for $p^{-\kappa_0}$. Thus $c'=-\Pi K$ satisfies
all of \eqref{osc:cbudget}.

Set $\nu=(1-\Pi)K$ on the union of the level $u$ cells, and write
$\rho=\rho(u)$. For later use define
\[
 \begin{aligned}
 w&=\begin{cases}s_5-(1-\rho)/5& u<.59,\\
 s_2&u=.59,\end{cases}\\
 B_u(v)&=\min\{\rho-2w+1.274(v-u),\ \max(.674,v)\}.
 \end{aligned}
\]
We have proved
\begin{equation}\label{osc:energy}
 \sum_J d_J(\nu)^2\ll_* ZP^{B_u(v)},\qquad B_u(v)\le v+.125 .
\end{equation}
Indeed $\Pi K$ satisfies \eqref{eq:prefboth} as well, by the just
proved moment bounds, since $Z\ge1$. At nonterminal levels apply
H\"older with $q=5$ on the $O(P^\rho/Z)$ subcells. At the terminal
level use $q=2$ directly and enlarge the slope $1$ to $1.274$.
These give the first entry of the minimum. The last estimate in
\eqref{eq:prefboth} gives the second since $1-2s_2=.674$.
For $v\ge .55$ the second entry is at most $v+.124$. When $v<.55$
the first entry minus $v$ equals
\[
 .6\rho+.16-u+.274(v-u).
\]
Using $\rho=(51/35)u+5\epsilon$ and $u\ge .475-\epsilon$ this
is less than $.122$ for all sufficiently small $\epsilon$.
This proves \eqref{osc:energy}.
\section{Radial decay of the grouped errors}\label{sec:radial}

For $K$ in \eqref{osc:Kdef} define a density relative to $dx$ by
\begin{equation}\label{osc:operator}
 \mathcal T K(x)=\frac{c_d}{Q}
   \sum_I\mathcal J\!\left(\mathcal A(1-\Pi)(K|_I)\right)(r(x)),
 \qquad c_d=\pi^D/\Gamma(1+D).
\end{equation}
Group all cells at the same $(P,u)$ together and keep the initial
interval separate. We will prove that the sum of the $\mathcal V$
norms of these groups is $O(Q^{-\beta_0})$ for some $\beta_0>0$.
The bound holds also with $K$ replaced by $-\mathcal U(h\,dx)$
and right side multiplied by $\|h\|_{\mathcal V}$. For this last
assertion we work with a unit input and then use homogeneity.

\subsection{The margins of the estimates}
For $A=\alpha u-\rho+w$, the inequalities needed at the cutoff
frequency are
\begin{align}
 A&>(4u-1)\gamma+.001,\notag\\
 A+(\rho+u-1)/q&>(4u-1)(s_q+\eta)+.001\qquad(q=2,5).
 \label{eq:radmarg}
\end{align}
At nonterminal levels all three differences before subtraction of
$.001$ are affine and increasing in $u$. For clarity, the values
when $\epsilon=0$ and before adding the small weights $\gamma,\eta$
are as follows, rounded down.
\[
\begin{array}{cc|ccc}
 u&\rho&A&A+(\rho+u-1)/2-(4u-1)s_2&A+(\rho+u-1)/5-(4u-1)s_5\\\hline
 .475&(51/35)u&.0787&.0156&.0042\\
 .59 &(51/35)u&.1172&.1204&.0439\\
 .59 &1&.0480&.1213&.0028
\end{array}
\]
Thus \eqref{eq:radmarg} holds with the fixed $\eta,\gamma,\tau$
of \eqref{eq:qs} for small enough $\epsilon$.

\subsection{The initial interval}

On this interval all atoms and the density of $(1-\Pi)K$ have
size $\ll_*1$ by Section~\ref{sec:prefix}. The kernel for the
$m$th dilation at input $y$ has modulus at most a constant times
$(1+xy/Q^2)^{-3/8}$ by \eqref{eq:frJ}. This decreasing bound
integrates and sums on the initial interval to
$O(P_*(1+P_*x/Q^2)^{-3/8})$. There are at most $P_*^\tau$
dilates with coefficients $\ll_*1$. Thus the contribution to
\eqref{osc:operator} is
\[
 \ll_* Q^{-1}P_*^{1+\tau}(1+P_*x/Q^2)^{-3/8}.
\]
In this estimate the small loss is a power of $P_*$. Its
$\mathcal V$ norm, using the pointwise bound on each dyadic range,
is
\[
 \ll_* Q^{-1}P_*^{1+\tau}(Q^2/P_*)^{s_2+\eta}
 \ll Q^{-.004}.
\]
The last inequality uses $P_*\asymp Q^{4/5}$. No cancellation is
needed across the change of cutoff at $y=1$.

\subsection{The other groups}

Fix one such group and first omit $\mathcal A$. Write
$\nu=(1-\Pi)K$ on that group, $B=(P/Q)^{1/d}$,
$R=(X/Q)^{1/d}$ with $X\le x\le2X$, and
$\Lambda=BR$. In the range $1\le\Lambda\le P$ put
$v=\max(u,\log\Lambda/\log P)$ and use the previous subcells of
length $Z\asymp P^{1-v}$. Put $L_0(v)=.637(v-u)$ and let $J_\nu(x)=\mathcal J\nu(r(x))$.
We claim
\begin{align}
 \|J_\nu\|_{\infty,X}
 &\ll_* \Lambda^{-\alpha}
  \min(1,(\Lambda/P^u)^k)\,P^{\rho-w+L_0(v)},\label{osc:jsup}\\
 \|J_\nu\|_{2,X}
 &\ll_* \Lambda^{-\alpha}
  \min(1,(\Lambda/P^u)^k)
  (1+P^v/\Lambda)^{1/2} Z^{1/2}P^{\rho/2-w+L_0(v)}.
 \label{osc:jmean}
\end{align}
Here $\|\cdot\|_{\infty,X}$ denotes the supremum on $[X,2X]$.
Changing $v$ by $O(1/\log P)$ to fit the subdivisions changes
only constants.

For a proof, split the defining integral for $j(z)$ by a smooth
partition near $-1,1$ to write
\[
 j(z)=\sum_{\pm} e^{\pm2\pi\iu z}j_\pm(z),\qquad
 j_\pm^{(a)}(z)\ll_a z^{-\alpha-a}\quad(z\ge1/2).
\]
After the endpoint exponential is removed, the $a$th derivative
adds the $a$th power of distance from that endpoint to the
integrand. The cutoff and integration by parts argument of
\eqref{eq:frJ} with exponent $\alpha+a$ proves the estimate.
Write $r(x)=Rz$ with $z$ in a fixed positive compact interval.
In a subcell with left endpoint $y_J$ extract the exponential
$e^{\pm2\pi\iu Rr(y_J)z}$. The remaining kernel and its first two
$z$ derivatives have size and total variation in the source variable
bounded by $O(\Lambda^{-\alpha})$ on the subcell. Indeed
$R|r(y)-r(y_J)|\ll\Lambda P^{-v}\ll1$ there and the derivative of
order $a$ in the radius is $O_a(\Lambda^{-\alpha}R^a)$, also
after the indicated $z$ derivatives. If $\Lambda\le P^u$, each
subcell is an original cell. Expand the remaining kernel in the
source radius to degree $k-1$. These polynomials disappear when
integrated against $\nu$, and both the remainder and its total
variation gain $(\Lambda/P^u)^k$, by Taylor's formula applied also
to the first derivative. The same estimates hold on a fixed
slightly larger compact interval in $z$.

Integration by parts against the cumulative mass in each subcell
bounds the resulting amplitude and its first two derivatives by
\[
 C\,\Lambda^{-\alpha}\min(1,(\Lambda/P^u)^k)d_J(\nu).
\]
Summing these bounds and using Cauchy--Schwarz with
\eqref{osc:energy} gives \eqref{osc:jsup}. For \eqref{osc:jmean},
use a smooth majorant on the $z$ interval and expand the square,
working with each sign separately. Two integrations by parts give
the product of the amplitude bounds times
$O((1+R|r(y_J)-r(y_{J'})|)^{-2})$. The frequencies are separated
by $\gg\Lambda P^{-v}$, so the sum of these extra factors over
$J'$ is $O(1+P^v/\Lambda)$. This proves \eqref{osc:jmean} by
\eqref{osc:energy}, since $dx/X$ is bounded by a fixed multiple
of $dz$.

At $\Lambda=P^u$ the supremum bound is $\ll_*P^{-A}$.
Interpolation gives $\ll_*P^{-A-(\rho+u-1)/q}$ in the normalized
$q$ norm. Multiplying by $X^\gamma$ or $X^{s_q+\eta}$ and using
$X=Q^2\Lambda^4/P$ gives a power saving in $P$, apart from
$Q^{2\gamma}$ or $Q^{2(s_q+\eta)}$, by \eqref{eq:radmarg}.
For $P^u\le\Lambda\le P$ the exponents decrease with $v$.
Indeed the weighted supremum exponent has slope
$-\alpha+.637+4\gamma<0$ and the weighted $q$ exponents have slopes
$-\alpha+.637-1/q+4(s_q+\eta)<0$.
For $1\le\Lambda<P^u$ the factor $(\Lambda/P^u)^k$ absorbs
the remaining powers. When $\Lambda<1$ a direct Taylor estimate
in the radius gives $\ll_* P^\rho(\Lambda/P^u)^k$ in all norms
before weighting, by \eqref{eq:frJ}. For $\Lambda>P$ the pointwise
bound $\ll_*P^\rho\Lambda^{-\alpha}$ suffices for all of them since
\[
 1-\alpha+3(s_2+\eta)<-.01 .
\]
These estimates also hold without the supremum weight for $x\le1$.
Thus before applying $\mathcal A$ and the normalizing factor,
\[
 \|J_\nu\|_{\mathcal V}\ll Q^{2(s_2+\eta)}P^{-1/2000}.
\]

Reinstate $\mathcal A$. There are only $m\le P^\tau$ terms.
Each replaces $J_\nu(x)$ by $\overline{b(m)}J_\nu(mx)$.
Dilation by $m\ge1$ costs a bounded factor in $\mathcal V$, by
covering translated dyadic ranges by two dyadic ranges. Thus
$\mathcal A$ costs $\ll_* P^\tau$. Multiplying by $c_d/Q$ and
summing gives the claimed bound for \eqref{osc:operator}.
The same estimates for $K=-\mathcal U(h\,dx)$ hold with the
additional factor $\|h\|_{\mathcal V}$ by homogeneity.
In particular the reflected Gaussian identity for
\eqref{osc:operator} follows group by group from \eqref{eq:frJ}.
The transforms converge by the norm estimate on one side and
Gaussian decay against polynomially bounded variation on the other.
\section{A symmetric density and the fixed point}\label{sec:gi-gaussian}

Take
\[
 \kappa=.328,\qquad \mu([0,a])=a^\kappa\quad(0\le a\le1),
 \qquad c=\exp(i\pi D/4).
\]
The symbol $c$ in the next lemma is a scalar phase, unrelated
to the prime corrections. Put $U(B)=\Gamma(1+\kappa)B^{-\kappa}$
for $B\ge1$. Use the radial measure in Section~\ref{sec:frinterp}
and principal logarithms.

\begin{lemma}\label{lem:gi-gaussian}
The real density
\begin{equation}\label{eq:gi-gaussian}
 g(r)=\Re\left[c\int_0^1
 \left(e^{-\pi(a+i)r^2}+(a+i)^{-D}e^{-\pi r^2/(a+i)}\right)\,d\mu(a)\right]
\end{equation}
is bounded and continuous, is $O(U(r^2))$ for $r\ge1$,
and satisfies $\Theta_g(y)=y^{-D}\Theta_g(1/y)$ for $y>0$.
Its Mellin integral
$L_g(s)=\int_0^\infty y^{Ds}\Theta_g(y)\,dy/y$
converges absolutely for $0<\Re s<1$.
Uniformly for $s=\sigma+it$ with $\sigma$ in a fixed compact
subinterval of $(0,1)$ and $t\to+\infty$,
\begin{equation}\label{eq:gi-g-phase}
 \frac{L_g(s)}{C_Q(s)}
 =\left(\frac{\pi^D}{Q}\right)^s
 \frac{\Gamma(D(1-s))}{\Gamma(D)}
 e^{\pi Dt/2+i\pi D(1-2\sigma)/4}U(Dt)\,(1+o(1)).
\end{equation}
In particular, as $|t|\to\infty$,
\begin{equation}\label{eq:gi-g-main}
 \left|\frac{L_g(\sigma+it)}{C_Q(\sigma+it)}\right|
 \sim
 \frac{\sqrt{2\pi}}{\Gamma(D)}
 \left(\frac{\pi^D}{Q}\right)^\sigma
 (D|t|)^{D(1-\sigma)-1/2}\,U(D|t|).
\end{equation}
\end{lemma}

\begin{proof}
For $z=a+i$ with $0<a\le1$, we have
$\Re(1/z)\ge a/2$ and $|z|\ge1$. The two terms in the
integrand in \eqref{eq:gi-gaussian} are bounded by $e^{-\pi ar^2/2}$.
This proves continuity by dominated convergence and the decay
by integrating $e^{-\pi a r^2/2}$ against $\kappa a^{\kappa-1}da$.
The radial Gaussian integral gives
\[
 \Theta_g(y)=\Re\left[c\int_0^1
    \big((y+z)^{-D}+(1+zy)^{-D}\big)\,d\mu(a)\right].
\]
It is symmetric and $O((1+y)^{-D})$, since $|y+z|$ and $|1+zy|$
are both at least $(1+y^2)^{1/2}$. This also gives absolute convergence
for interchanging the $y$ and $a$ integrals.

For $u=Ds$, $v=D-u$, set
\[
 I_\pm(w)=\int_0^1 (a\pm i)^{-w}\,d\mu(a) .
\]
Euler's beta integral, continued in $z$ from the positive real axis to
$\Re z>0$, gives
\[
 L_g(s)=\frac{\Gamma(u)\Gamma(v)}{2\Gamma(D)}
   \left[c\big(I_+(u)+I_+(v)\big)
        +\overline c\big(I_-(u)+I_-(v)\big)\right].
\]
Indeed the Mellin integrals of the two summands in the formula for
$\Theta_g$ give the beta factor times $z^{-v}$ and $z^{-u}$ respectively.
Conjugation is applied to the density before taking the Mellin integral.

For $t>0$ put $B=Dt$ and $x=D\sigma$. Then
\begin{align*}
 I_+(x+iB)&=e^{\pi B/2-i\pi x/2}\int_0^1 h_B(a)\,d\mu(a),\\
 h_B(a)&=e^{-B\arctan a}
 (1+a^2)^{-x/2}
 \exp\left(ix\arctan a-\frac{iB}{2}\log(1+a^2)\right).
\end{align*}
Since $\arctan a\ge\pi a/4$ and $\log(1+a^2)\le a^2$,
substitution $a=y/B$ and dominated convergence give
$\int h_B\,d\mu=(1+o(1))U(B)$ uniformly for the indicated $x$.
After multiplication by $B^\kappa$ the limiting integrand is
$\kappa y^{\kappa-1}e^{-y}$ with integrable majorant
$\kappa y^{\kappa-1}e^{-\pi y/4}$.
The two large terms $c I_+(u)$ and $\overline c I_-(v)$
have the same leading phase $e^{i\pi(D-2x)/4}$.
The other two terms are $O(e^{-\pi B/4})$ since
$\arg(a+i)\ge\pi/4$. Divide by $C_Q(s)$ to get \eqref{eq:gi-g-phase}.
The density is real, so Stirling's formula gives \eqref{eq:gi-g-main}
at both positive and negative heights.
\end{proof}

\subsection{Construction}\label{sec:frfixed}

For each admissible $c$, with $K$ depending on $c,h$ as in
\eqref{osc:Kdef}, solve
\begin{equation}\label{osc:fixed}
 h(x)=\frac{c_d}{Q}\mathbf1\,g(r(x))+\mathcal T K(x).
\end{equation}
The first term has $\mathcal V$ norm $O(Q^{-1+s_2+\eta})$
since $2\kappa/d=.164>s_2+\eta$. By Section~\ref{sec:radial}
the right side is a contraction of the closed unit ball into
itself. With its unique solution define $c'=-\Pi K$. The
result is admissible by Section~\ref{sec:prefix}.

This map on prime corrections is continuous for coordinatewise
convergence. The forcing in \eqref{osc:fixed} depends continuously
on finitely many prime entries in each bounded group of cells,
since every local coefficient is continuous there. The tails
converge uniformly in norm by the grouped bounds. The uniform
contraction gives norm continuity of $h$. Each prime output then
uses only a bounded interval, on which the operators on densities
in $\mathcal U$ use just finitely many dilations.
Set all but the first $n$ prime entries to zero and retain the
first $n$ outputs. The truncated constraints \eqref{osc:cbudget},
with the support and subspace constraints, define a nonempty
compact convex set in finite real dimension. Brouwer's fixed
point theorem gives a fixed point there. Extend it by zero and
pass to a coordinatewise convergent subsequence as $n\to\infty$.
The constraints are closed and continuity gives $c=-\Pi K$.

At the resulting fixed point we have
\begin{align}
 \nu_F=\mathcal B\mathcal C
 &=\mathcal E+h\,dx,\qquad \mathcal E=\mathcal A(1-\Pi)K,
       \label{eq:frmeasures}\\
 \Theta_{h\,dx}&=\mathbf1\Theta_g+R\Theta_{\mathcal E},
 &\Theta_{\nu_F}&=R\Theta_{\nu_F}.\label{eq:frsym}
\end{align}
Indeed, $\mathcal U(\mathcal B\mathcal C-h\,dx)=K+c$.
The transform equations then follow from \eqref{osc:fixed},
\eqref{eq:frJ} and the symmetry of $g$.
In each coordinate $\nu_F$ has the coefficients of
\eqref{eq:global}, by multiplication of the Euler series.

\subsection{The Selberg axioms}

Consider one coordinate $F$. Its coefficients have modulus at most
$d_4(n)$ and its Euler logarithm has coefficients of modulus at most
$4/r$ at $p^r$, by the hypothesis on the polynomials. In particular
the Dirichlet series and Euler product converge absolutely on
$\Re s>1$. In fact the Euler logarithm converges locally uniformly
on $\Re s>1-s_2$. For the raw linear term, the independent bounded variables
$b(p)$ have mean zero at all sufficiently large primes by
hypothesis. Almost
surely $\sum_{p\le x}b(p)\ll_\epsilon x^{1/2+\epsilon}$ for every
$\epsilon>0$ by the even moment estimate used in
Section~\ref{sec:directions}, summing the probabilities at all
integer $x$ with sufficiently large moment order, then taking
countably many $\epsilon$. Impose this probability-one condition.
Partial summation suffices for the raw series. The changes to the
linear term are $O(|c(p)|)$, with dyadic sums
$O(P^{1-s_2})$ by Cauchy--Schwarz and \eqref{osc:cbudget}.
All higher prime powers are absolutely summable on compact sets
in $\Re s>1/2$. In particular $F$ is nonzero on $\Re s\ge1$.

For $\Re s>1$, integration termwise gives
\[
 C_Q(s)F(s)=\int_0^\infty \Theta_{\nu_F}(y)y^{Ds}\,\frac{dy}y .
\]
The transform is $O_Q(e^{-c_Q y})$ as $y\to\infty$ for some
$c_Q>0$, by the subpower bound and support on the positive integers.
By \eqref{eq:frsym} the integral continues to the entire function
\[
 \int_1^\infty
 \big(\Theta_{\nu_F}(y)y^{Ds}+
       \overline{\Theta_{\nu_F}(y)}y^{D(1-s)}\big)\,\frac{dy}y.
\]
This is symmetric as required and bounded by
$\exp(O_Q((1+|s|)\log(2+|s|)))$ by the gamma integral.
Dividing by $C_Q(s)$ gives an entire function of finite order,
since $1/\Gamma$ is entire of finite order. This proves
\eqref{eq:frcomp} and all the Selberg axioms.
\section{The error in the critical strip}\label{sec:err}

\subsection{Mellin decomposition}

For $0<\sigma=\Re s<1$ let $E_0(s)$ be the integral of $x^{-s}$
against the initial group in $\mathcal E$, including its dilates.
This term is bounded on closed substrips since near zero the
density is bounded. For a group $(P,u)$ put
\[
 E_{P,u}(s)=\int_0^\infty x^{-s}\,d(\mathcal A\nu)(x)
 =\bigg(\sum_{m\le P^\tau}b(m)m^{-s}\bigg)
                     \int x^{-s}\,d\nu(x)
\]
where $\nu=(1-\Pi)K$ restricted to this group, in one coordinate.
Then
\begin{equation}\label{eq:frpoint}
 |E_{P,u}(\sigma+it)|\ll_*
  P^{\rho+\tau-\sigma}\min\{1,((2+|t|)P^{-u})^k\}.
\end{equation}
Indeed the variation of $\nu$ is $\ll_*P^\rho$. Expand
$x^{-s}=Q^{-s}r(x)^{-4s}$ on each cell in the radius.
The polynomial terms of degree below $k$ vanish, and the $k$th
derivative is $O_k(P^{-\sigma}(2+|t|)^k(P/Q)^{-k/4})$ on that cell.
The dilation factor costs $\ll_*P^\tau$.

With $E(s)=E_0(s)+\sum_{P,u}E_{P,u}(s)$, a locally uniformly
convergent series, and $X(s)=C_Q(1-s)/C_Q(s)$, we have
\begin{equation}\label{eq:frsplit}
 F(s)=\frac{L_g(s)}{C_Q(s)}+E(s)+X(s)\overline{E(1-\bar s)} .
\end{equation}
To see this, take the Mellin integral in \eqref{eq:frmeasures}
and use \eqref{eq:frsym}. The only interchange requiring care
is in $\Theta_{\mathcal E}$. For a dilation $m$ and
$r\asymp B=(P/Q)^{1/d}$ the $k$th radial derivative of
$e^{-\pi ym^{2/d}r^2}$ is
$O_k(B^{-k}(1+z)^k e^{-c z})$, $z=ym^{2/d}B^2$.
After subtracting the Taylor polynomial on each cell, the integral
of the absolute remainder against $y^{D\sigma}\,dy/y$ is
$O(P^{-ku}m^{-\sigma}B^{-2D\sigma})$. Multiplying by the
variations and summing the dilations gives a convergent series
since $k=100$, $u>.47$. The initial group is absolutely integrable.
The Gaussian integral now gives $C_Q(s)E(s)$, and the reflected
term follows by $y\mapsto1/y$.

\subsection{Mean squares on long and short blocks}

We work on fixed closed substrips of $0<\sigma<1$. Put
$z=\sigma-1/2$. For $P\le T$, we have
\begin{equation}\label{eq:denselow}
 \int_T^{2T}|E_{P,u}(\sigma+it)|^2\,dt
   \ll_* T P^{-2z+2\tau}.
\end{equation}
Indeed, before dilation use the elementary inequality
\[
 \int_T^{2T}\left|\sum_{n\le N} c_n n^{-it}\right|^2dt
 \ll (T+N\log(2N))\sum_{n\le N}|c_n|^2
\]
for the atomic part. Expand the square and use
$|\log(n/m)|\ge |n-m|/N$ off the diagonal.
For the continuous part $f(x)\,dx$ use Plancherel in $\log x$,
giving an upper bound $2\pi\int |f(x)|^2 x^{1-2\sigma}dx$.
All atoms and the density before dilation are $\ll_*1$ by
Section~\ref{sec:prefix}. The dilation multiplier costs
$\ll_*P^\tau$.

For $P>T$ put $v=\max(u,\log T/\log P)$. We claim
\begin{equation}\label{eq:densehigh}
 \int_T^{2T}|E_{P,u}(\sigma+it)|^2\,dt
   \ll_* P^{B_u(v)-2z+2\tau}\min\{1,(T/P^u)^{2k}\}.
\end{equation}
Before dilation, on writing $t=Tt'$, use the subdivision at
$v$ as in Section~\ref{sec:radial}. In each subcell extract
the phase $e^{-\iu Tt'\log y_J}$ at its left endpoint $y_J$.
The amplitude and its first two $t'$ derivatives have bounds
\[
 \ll P^{-\sigma}\min\{1,(T/P^u)^k\}d_J(\nu).
\]
Indeed $T|\log(x/y_J)|\ll1$ on the subcell. Partial integration
uses the same bounds on the total variations of the remaining
kernels. For $T\le P^u$ use the Taylor polynomial in the radius
as in \eqref{eq:frpoint}, also for the differentiated amplitudes.
Indeed the first two $t'$ derivatives insert powers of
$-\iu T\log(x/y_J)$ of degree at most two, bounded on $J$.
For $B=(P/Q)^{1/4}$, differentiating a positive number $a$ of
times in the radius costs $O_a(T^a B^{-a})$ for each such power
by the product rule. Thus the $k$th radial derivative of the
amplitude kernel is $O_k(P^{-\sigma}T^kB^{-k})$ as required.

The spacing of the extracted frequencies is $\gg TP^{-v}$.
Integrating the square with a smooth majorant in $t'$ and
integrating by parts twice off the diagonal, as in
\eqref{osc:jmean}, gives at most $O(T+P^v)$ times the sum of the
squared amplitude bounds in the original variable $t$.
Now $T\le P^v$ and $P^vZ\asymp P$. Equation \eqref{osc:energy}
and the dilation cost give \eqref{eq:densehigh}.
Both estimates hold with $[T,2T]$ enlarged by one at either end.

At the center, $B_u(v)\le v+.125$ and $v>.47$ give
$(B_u(v)+2\tau)/v<1.27$. The terms with $P^u\le T$ thus have
squared norms $\ll T^{1.28}$. The other terms form a geometric
tail in the bound \eqref{eq:densehigh}, now with $v=u$, by
the power $2k$. Adding the $L^2$ norms yields
\begin{equation}\label{eq:centerfinal}
 \int_T^{2T}|E(1/2+it)|^2\,dt\ll_Q T^{1.30}.
\end{equation}
Here the implied constant may depend on the chosen functions.

\subsection{A deficit of central zeros and primitivity}
\label{sec:denseprimitive}

Let $M=L_g/C_Q$ and $H=F-M$. We claim that for each fixed
$0<r<\sigma_*-1/2=.086$ there is some $\delta_r>0$ such that
\begin{equation}\label{eq:densefew}
 \#\{\beta+i\gamma:F(\beta+i\gamma)=0,\ 
   |\beta-1/2|\le r,\ T\le\gamma\le2T\}
 \ll_{F,r} T^{1-\delta_r}.
\end{equation}
We count with multiplicity. Use
$\sigma_*=1-(1/2+\kappa)/D=.586$. The choice of the Gaussian
measure gives
\[
 |M(1/2+z+it)|^2\asymp_Q T^{.344-4z}
\]
uniformly for real $|z|\le .086$ and $T-1\le t\le 2T+1$,
by \eqref{eq:gi-g-main}.

Consider first $0\le z\le .086$. For $P>T$, compare the squared
norm bound \eqref{eq:densehigh} to $T^{1.344-4z}$, for both
$E(s)$ and $X(s)\overline{E(1-\bar s)}$ at $s=1/2+z+it$.
The latter includes $|X(s)|^2\ll_Q T^{-8z}$. For $T=P^v$ the
excesses of the exponents of $P$, apart from $2\tau$ and the
arbitrarily small loss, are at most
\[
 .125-.344v\ \pm(4v-2)z \le -.026 .
\]
Indeed the left side is maximized over $.47\le v\le1$ at one
of the two endpoints. For $P^u>T$ use the same comparison
at $T=P^u$ followed by the geometric decay of $(T/P^u)^{2k}$,
which dominates the remaining powers. The ratio $|H/M|$ has
the same modulus at $z$ and $-z$, by reflection of the completed
functions.

For $P\le T$, \eqref{eq:denselow} gives a direct bound
$\ll_*TP^{-2z+2\tau}$ and a reflected bound
$\ll_{*,Q}T^{1-8z}P^{2z+2\tau}$. Both are smaller than
$T^{1.344-4z}$ by a fixed power on every closed subinterval
of $0\le z<.086$. For example, use $z\le.01$ and $z\ge.01$
separately. The initial term satisfies the same comparison.
Summing the norm bounds gives, for $r<r'<.086$,
\[
 \sup_{|z|\le r'}\int_{T-1}^{2T+1}
      |H(1/2+z+it)/M(1/2+z+it)|^2dt
   \ll_{F,r'} T^{1-\delta}
\]
for some $\delta>0$. The quotient here is holomorphic for large
$T$ by the uniform asymptotic. On each unit height interval
containing a zero as in \eqref{eq:densefew}, its supremum on the
corresponding rectangle is at least one. Using discs of fixed
radius less than $r'-r$ and bounded overlap gives
$O_{F,r'}(T^{1-\delta})$ such intervals by the sub-mean inequality.
Each contains $O_F(\log T)$ zeros by Jensen's formula on fixed
discs centered far enough to the right that $|F-1|<1/2$ at their
centers. Polynomial growth on each fixed vertical strip follows
by absolute convergence, reflection, Stirling's formula and the
strip Phragm\'en--Lindel\"of principle with the finite order axiom.
This proves \eqref{eq:densefew} after decreasing the saving.

For a nonconstant \(L\in\mathcal S\) of degree \(h\le2\), we claim
\begin{equation}\label{eq:densemany}
 \#\{\beta+i\gamma:L(\beta+i\gamma)=0,\
    |\beta-1/2|\le r,\ T\le\gamma\le 2T\}
 \sim\frac{h}{2\pi}T\log T .
\end{equation}
Here \(h\ge1\) by Conrey and Ghosh \cite[Theorem~3.1]{CG}.
We use the mean bound
\begin{equation}\label{eq:denselowdegree}
 \int_T^{2T}|L(1/2+it)|^2\,dt
 \ll_{L,\epsilon}T^{1+\epsilon}\qquad(\epsilon>0).
\end{equation}
For completeness, \(L\) has polynomial growth in each fixed
vertical strip away from its possible pole, by the same strip
argument as for \(F\) after removing that pole.
Set \(s=1/2+it\), \(V=T^{h/2}\),
\(N=\lceil VT^\eta\rceil\), with \(\eta>0\) small. Shift
\[
 \frac1{2\pi i}\int_{\Re w=b} L(s+w)V^w e^{w^2}\,\frac{dw}{w}
\]
to \(\Re w=-b\), with \(b>2\) sufficiently large in terms of
\(\eta\). The residue at zero is \(L(s)\), and the possible pole
at \(1-s\) contributes \(O_L(e^{-T^2/2})\). Truncate both lines
at \(|\Im w|\le T/2\) with negligible error by polynomial growth.
Insert the functional equation
\(L(z)=\chi(z)\overline{L(1-\bar z)}\) on the left.
Stirling gives \(|\chi(s+w)|\ll_{b,L}V^{-2\Re w}\) throughout
this truncated rectangle. Truncating the two Dirichlet series at
\(N\) costs \(O_{b,L}(V^bN^{3/4-b})=O_{b,L}(T^{-10})\)
by \(|a_L(n)|\ll_L n^{1/4}\). Move the polynomial integrals to
\(\Re w=\eta,-\eta\), respectively, with exponentially small
horizontal errors. The gamma quotient has no poles in the
rectangles of these shifts for large \(T\). For each fixed
\(\Im w\), after removing the weight of size
\(O_{\eta,L}(V^\eta e^{-(\Im w)^2})\), the polynomials in \(t\)
have frequencies \(\pm\log n\) and coefficient moduli
\(|a_L(n)|n^{-1/2-\eta}\), with bounded sum of squares by
Ramanujan's bound. Their squared \(L^2\) norms are
\(O_{\eta,L}(T+N\log(2N))\), by expanding the square and using
\(1/|\log(n/m)|\le N/|n-m|\) off the diagonal.
The integral triangle inequality now bounds the left side of
\eqref{eq:denselowdegree} by
\(O_{\eta,L}(V^{2\eta}(T+N\log(2N)))\). Since \(V\le T\),
taking \(\eta\) sufficiently small proves the estimate.

Take \(t_1\in[T-1,T]\), \(t_2\in[2T,2T+1]\) avoiding zero
ordinates and \(c>2\) so large that \(|L(c+it)-1|<1/2\).
The argument principle for the completion on the rectangle
with sides \(1-c,c\) gives \(hT\log T/(2\pi)+O_L(T)\) zeros.
Indeed, Stirling's formula gives a change of argument
\((h/2)T\log T+O_L(T)\) on the right, and reflection gives the
same on the left. On each horizontal side the gamma factors
contribute \(O_L(1)\) and the argument of \(L\), continued from
the right, is \(O_L(\log T)\). For the latter bound apply Jensen
to \((L(z+it_j)+\overline{L(\bar z+it_j)})/2\) in
\(|z-c|\le3c\). Its value at \(c\) is greater than \(1/2\), so
polynomial growth bounds the number of its zeros on
\(|z-c|\le 2c\) by \(O_L(\log T)\). These include all zeros
of the real part of \(L\) along the side.

Littlewood's rectangle formula, or integration of the argument
principle in the left edge from \(1/2\) to \(c\), now gives
\[
 2\pi\!\sum_{\substack{L(\beta+i\gamma)=0,\ 1/2<\beta<c\\
                        t_1<\gamma<t_2}}
      (\beta-1/2)
 =\int_{t_1}^{t_2}\log|L(1/2+it)|\,dt+O_L(T).
\]
The right edge costs \(O_L(T)\), the horizontal integrals cost
\(O_L(\log T)\), and any left-edge zeros are handled by a limit
since their logarithmic singularities are integrable.
Concavity of the logarithm and \eqref{eq:denselowdegree} bound the
upper limit of the right side divided by \(T\log T\) by
\(\epsilon/2\) for every \(\epsilon>0\).
Reflection gives the same conclusion to the left of the center.
The two end intervals cost \(O_L(\log T)\) zeros by Jensen,
proving \eqref{eq:densemany}.

In a factorization of \(F\) into two nonconstant members of
\(\mathcal S\), degree additivity forces one factor to have degree
at most two. All its zeros at these heights survive in \(F\)
since the other factor has no pole there. This contradicts
\eqref{eq:densefew}.
This proves primitivity.
\section{Prime data from the zeros}\label{sec:frzero}

We prove the remaining assertions of Theorems~\ref{thm:zeros}
and~\ref{thm:interp}. Our local comparison with an
exponential follows the method of Gu and Iskander
\cite[\S\S19.1--19.3]{GI}. We will also need a way to pass back
from zeros to Lebesgue measure on the height interval. Precisely
one period of the comparison exponential, centered at each zero,
gives the requisite change of measure.

\subsection{The remainder near the right line}

Fix $Q$ and the functions already constructed. For a single member
write, as in \eqref{eq:frsplit},
\[
 F(s)=M(s)+H(s),\qquad
 M(s)=L_g(s)/C_Q(s),\qquad
 H(s)=E(s)+X(s)\overline{E(1-\bar s)} .
\]
The letters $H_j$ will distinguish the remainders of different members.
Write $s_t=\sigma_*+it$. We choose $t$ uniformly on $[T,2T]$.
All limits in probability below refer to this choice.

\begin{lemma}\label{lem:frrest}
There is a fixed $r>0$ for which
\begin{equation}\label{eq:frmeanapprox}
 \lim_{N\to\infty}\limsup_{T\to\infty}
 \frac1T\int_T^{2T}\sup_{|z|\le r}
 \left|H(s_t+z)-\sum_{n\le N}a_F(n)n^{-s_t-z}\right|^2\,dt=0 .
\end{equation}
The limit in $N$ is taken through dyadic values. In particular
$\sup_{|z|\le r/2}|H'(s_t+z)|$ is bounded in probability.
\end{lemma}

\begin{proof}
We prove the following quantitative estimate. On any fixed
$ .582\le \sigma\le b<1$ and for $N$ sufficiently large in
terms of $Q$, $N\le T^{1/4}$ dyadic,
\begin{equation}\label{eq:strongapprox}
 \frac1T\int_{T-1}^{2T+1}
 \left|H(\sigma+it)-\sum_{n\le N}a_F(n)n^{-\sigma-it}\right|^2dt
 \ll_{F,b} N^{-.16}+T^{-.01}.
\end{equation}
Set $z=\sigma-1/2\ge.082$. For $P>T$ with $T=P^v$ the
exponents of $P$ in \eqref{eq:densehigh} after division by $T$,
for the direct and reflected terms respectively, are at most
\[
 .125-2z+2\tau,\qquad .125+2z(1-4v)+2\tau .
\]
Both are below $-.019$ since $v>.47$. When $P^u>T$ start at
$T=P^u$ and use the power $2k$ in \eqref{eq:densehigh} as before.
Thus $T^{-.01}$ covers these blocks including summation.
For $P\le T$ the reflected terms are negligible by \eqref{eq:denselow}
and $T^{-8z}$, and the direct terms with $N\le P\le T$ have total
normalized $L^2$ norm $\ll N^{-.08}$ by dyadic summation.

The remaining direct groups, including the initial one, have
support up to $O(N^{1+\tau})$ and contain exactly the required
atoms through $N$ by \eqref{eq:frmeasures}. Indeed dilation never
decreases an index. For atoms above $N$ the partial coefficient
is $O_\epsilon(n^\epsilon)$ for any sufficiently small fixed loss
by the divisor bound, since each divisor gives only one possible
source group. The elementary mean inequality in
Section~\ref{sec:err} therefore bounds their normalized squared
norm by $O(N^{-.16})$.
For the continuous part the density is $O_\epsilon((1+x)^\epsilon)$
by the extra factor $1/m$ under dilation, summing over $m\le x$
when $x\ge1$. Plancherel in $\log x$ bounds its normalized squared
norm by $O_{F,b}(N^{1.01}/T)$, since $1-2\sigma>-1$.
This proves \eqref{eq:strongapprox}.

The sub-mean inequality on discs bounds the squared supremum in
\eqref{eq:frmeanapprox} by a constant times the area integral
on a slightly larger disc in the same strip. Integrating in $t$
and applying \eqref{eq:strongapprox} proves the assertion. Fix
one large $N$ to get boundedness in probability of the supremum
of $|H|$ there. Cauchy's estimate gives the derivative assertion.
\end{proof}

This also bounds the zeros to the right of the transition line.
For any fixed $\varepsilon>0$ one has, for some $\delta>0$,
\begin{equation}\label{eq:denseouter}
 \#\{\rho=\beta+\iu\gamma:F(\rho)=0,\ 
    \beta\ge\sigma_*+\varepsilon,\ T\le\gamma\le2T\}
    \ll_{F,\varepsilon} T^{1-\delta}.
\end{equation}
It suffices to take small $\varepsilon$. The Euler product excludes
zeros for $\beta>1-s_2$. On
$\sigma_*+\varepsilon/2\le\sigma\le.9$ we have
$M(s)\ll_{F,\varepsilon} T^{-\varepsilon}$, for large heights
$t\asymp T$. Let $D_L(s)$ be the Dirichlet polynomial of the
inverse Euler coefficients through $L=\lfloor T^\theta\rfloor$,
where $0<\theta<\min(.001,\varepsilon/2)$. Its coefficients are
bounded by $d_4$, so $|D_L(s)|\ll L^{1/2}$.

Use \eqref{eq:strongapprox} with $N\asymp T^{1/4}$ and multiply
the approximant by $D_L$. The product is one plus a polynomial
supported on $L<n\le LN$ with coefficients bounded by $d_8(n)$.
The mean inequality and the divisor bound give a normalized
second moment $O(L^{-.16})$ for this last polynomial throughout
the strip. Hence $FD_L-1$ has normalized second moment bounded
by a negative power of $T$. At a zero the modulus is one.
The sub-mean and Jensen argument for \eqref{eq:densefew} proves
\eqref{eq:denseouter}.

\subsection{The limiting distribution}

Let $(\zeta_p)_p$ be independent uniform random variables on the
unit circle, extended completely multiplicatively to $\zeta_n$.
For real $h$ set
\begin{equation}\label{eq:frB}
 B_j(h)=\prod_p P_{j,p,c(p)}(\zeta_p p^{-\sigma_*-ih})^{-1},\qquad
 Y_j(h)=-\log |B_j(h)|.
\end{equation}
For every finite list of shifts $h$ and primes $p$ we have joint
convergence in distribution
\begin{equation}\label{eq:frjoint}
 \big((H_j(s_{t+h}))_{j,h},(p^{-it})_p\big)
 \ \Longrightarrow\ \big((B_j(h))_{j,h},(\zeta_p)_p\big).
\end{equation}
Indeed $|a_{F_j}(p)|\le4$ by construction.
The linear terms in the logarithm converge almost surely and in
$L^2$ by independence and square summability, using the Ramanujan
bound and $\sigma_*>1/2$. The higher terms converge absolutely and
uniformly in the phases. In particular $B_j(h)$ is finite and
nonzero almost surely, and $Y_j(h)$ has mean zero and finite variance.
By orthogonality of the $\zeta_n$, the random Dirichlet polynomials
converge in $L^2$, since $\sum_n |a_{F_j}(n)|^2 n^{-2\sigma_*}<\infty$.
The finite Euler products have the same $L^2$ limit by expansion,
since terms with a prime factor above $N$ have index above $N$. For each fixed cutoff the claimed convergence
follows from equidistribution of the prime phases, by rational
independence of their logarithms. Now apply
\eqref{eq:frmeanapprox} and the random $L^2$ convergence.
Translating the sampling interval by fixed $h$ changes the probability
of any event by $O(|h|/T)$, so the approximation in probability
holds for all the listed shifts.

\subsection{From local comparison to a sampling identity}

Put
\[
 \mu_T=\log\left(\frac{\sqrt{2\pi}\,\Gamma(1+\kappa)}{\Gamma(D)}
   \left(\frac{\pi^D}{Q}\right)^{\sigma_*}\right).
\]
This is independent of $T$, since $D(1-\sigma_*)=1/2+\kappa$.
Equation~\eqref{eq:gi-g-main} gives
$|M(s_t)|=\exp(\mu_T)(1+o(1))$ uniformly on the sampling interval.
In \eqref{eq:gi-g-phase} the exponential is
$\exp(i\pi D(1-2s)/4)$. The logarithmic derivative of the analytic
factor multiplying $U(Dt)$ in that formula is
$-D\log T+O_Q(1)$ in a fixed small disc about $s_t$, by Stirling's
formula. Also $U(D(t+y))/U(Dt)\to1$ uniformly for bounded $y$. Consequently
\begin{equation}\label{eq:frlocal}
 F\left(s_t+\frac{\mu_T+z}{\ell_T}\right)
 =H(s_t)+\omega_t e^{-z}+o_{\mathbb P}(1),
 \qquad \omega_t=\frac{M(s_t)}{|M(s_t)|}.
\end{equation}
Here the error tends to zero in probability uniformly for $z$ in
each fixed compact set. Indeed, the displacement is $o(1)$, so
Lemma~\ref{lem:frrest} controls the change in $H$.
We need no independence of $\omega_t$ and $H(s_t)$.

We record the total number of zeros at these heights,
counted with multiplicity,
\begin{equation}\label{eq:frtotal}
 \#\{\rho:0<\Re\rho<1,\ T\le\Im\rho\le2T\}
   = T\ell_T/\pi+O_F(T).
\end{equation}
Here and below the zeros refer to a single member.
For completeness take $b>1$ large enough that $|F(b+it)-1|<1/2$
for all real $t$. The completion has no zeros with $\Re s\ge1$ or
$\Re s\le0$ by the Euler product and reflection. Apply the argument
principle on the rectangle with sides $1-b,b$ and ordinates $T,2T$,
first avoiding zero ordinates. On the right side the change of
argument is $D T\log T+O_F(T)$ by Stirling's formula, and the left
side contributes equally by reflection. On a horizontal side at
height $v$ the gamma factor contributes $O_F(1)$ to the change.
To treat $F$, it has polynomial growth in each fixed vertical strip
by its functional equation, Stirling's formula and the
Phragm\'en--Lindel\"of principle for a finite-order function.
The analytic function
$(F(z+iv)+\overline{F(\bar z+iv)})/2$
is $>1/2$ at $z=b$ and polynomially bounded on $|z-b|\le3b$.
Jensen's formula bounds its zeros in $|z-b|\le 2b$ by $O_F(\log v)$.
These include all zeros of the real part along the side, giving
$O_F(\log v)$ for the change of argument of $F$.
Moving the two heights by at most one, inward and outward,
also gives \eqref{eq:frtotal} for arbitrary endpoints.

For $M_0>1$ restrict to $M_0^{-1}\le |H(s_t)|\le M_0$.
By \eqref{eq:frjoint} the upper limiting probability of the excluded
set can be made arbitrarily small. Choose a zero $z_t$ of
$H(s_t)+\omega_t e^{-z}$ with $|\Im z_t|\le\pi$.
Then $\Re z_t=-\log |H(s_t)|$. On $|z-z_t|=\epsilon_0$ for
fixed $0<\epsilon_0<1$, the modulus of this model is bounded below
by $M_0^{-1}\min_{|w|=\epsilon_0}|1-e^{-w}|>0$.
By \eqref{eq:frlocal} and Rouch\'e's theorem, outside a further set
of probability $o(1)$ the disc contains exactly one zero of the
rescaled $F$, counted with multiplicity. It gives a simple zero
$\rho=\beta+i\gamma$ to the right of the critical line, with
\[
 |\gamma-t|\le(\pi+\epsilon_0)/\ell_T,\qquad
 |x_T(\rho)|\le \log M_0+\epsilon_0,\qquad
 x_T(\rho)=\ell_T(\beta-\sigma_*)-\mu_T.
\]
We may discard a unit interval at either endpoint of $[T,2T]$.
Each such zero accounts for a set of heights of length at most
$2(\pi+\epsilon_0)/\ell_T$. Letting $M_0\to\infty$ and $\epsilon_0\downarrow0$,
and using reflection together with \eqref{eq:frtotal}, proves
the count and simplicity assertions of Theorem~\ref{thm:zeros}. It also proves tightness of $x_T(\rho)$
when $\rho$ is sampled uniformly from $\mathcal Z_F(T)$.

For each $\rho\in\mathcal Z_F(T)$ form
$I_\rho=[\gamma-\pi/\ell_T,\gamma+\pi/\ell_T]$ and put
$V_T(t)=\sum_{\rho\in\mathcal Z_F(T)}\mathbf 1_{I_\rho}(t)$.
The preceding argument implies
\begin{equation}\label{eq:frwindows}
 \frac1T\int_{\R}|V_T(t)-\mathbf 1_{[T,2T]}(t)|\,dt=o(1).
\end{equation}
Indeed the enlarged windows of radius $(\pi+\epsilon_0)/\ell_T$ cover
all but $o(T)$ of $[T,2T]$ for fixed $\epsilon_0$, by letting
$M_0\to\infty$. Shrinking the windows loses at most
$2\epsilon_0 N_T/\ell_T$. First let $T\to\infty$ and then $\epsilon_0\downarrow0$.
The uncovered length is therefore $o(T)$, while
the sum of the lengths is $2\pi N_T/\ell_T\sim T$.

With probability $1-o(1)$ a uniform height lies in exactly one
window. Denote the corresponding zero by $\rho_F(t)$, making an
arbitrary choice from the multiset on the exceptional event.
The law of this selected zero differs in total variation by $o(1)$
from the uniform law on the multiset. In fact the sum, over the
windows, of the lengths discarded by restricting to $[T,2T]$ and
requiring multiplicity one is $o(T)$ by \eqref{eq:frwindows}.
Moreover
\begin{equation}\label{eq:frread}
 x_T(\rho_F(t))=-\log|H(s_t)|+o_{\mathbb P}(1).
\end{equation}
For any fixed bound on $|x_T(\rho_F(t))|$ the selected zero has
rescaled coordinate $z$ in a fixed compact set since
$|\Im z|\le\pi$ on its window. Evaluating \eqref{eq:frlocal} there
gives $|H(s_t)|=e^{-\Re z}+o_{\mathbb P}(1)$. Tightness allows the
bound to be taken arbitrarily large, which proves \eqref{eq:frread}.
For a finite list of shifts $h$, apply the same rule at $t+h$
to the same multiset. The exceptional probabilities still tend to
zero. Thus the variables $x_T(\rho_{F_j}(t+h))$ have joint limit
$Y_j(h)$, jointly with any fixed list of prime phases as in
\eqref{eq:frjoint}.

\subsection{Individual coefficients and correlations}

For $h\ge 1$ write $S_{F,p}(h)$ for $\sum_{\alpha\in A_{F,p}}\alpha^h$, where $A_{F,p}$ is the multiset of reciprocal roots of the local denominator. Choose two independent uniform zeros from $\mathcal Z_F(T)$.
By \eqref{eq:frwindows}--\eqref{eq:frread}, and since
$|p^{ih\gamma}-p^{iht}|\le h\pi\log p/\ell_T$ on $I_\rho$,
the inner limit in \eqref{eq:frrecover} is
\[
 \mathbb E\left([Y_j(0)-Y_j'(0)]_R\,\overline{\zeta_p^h}\right)
 \quad\text{for }F=F_j ,
\]
where $Y_j'$ is an independent copy, independent also of all the
unprimed phases. The test is bounded and continuous.
Now let $R\to\infty$ using integrability of the limiting variables.
Expanding the logarithm in \eqref{eq:frB} and using orthogonality
of the random characters gives
\[
 \mathbb E\big(Y_j(0)\overline{\zeta_p^h}\big)
   =-\frac{S_{F_j,p}(h)}{2h}p^{-h\sigma_*}.
\]
Only the term of degree $h$ at $p$ contributes. This proves \eqref{eq:frrecover}.

Changing $o(N_T)$ entries changes a bounded two-sample average
by $o(1)$ for fixed $R$. On the remaining entries the truncation is
$1$-Lipschitz and the phase is $h\log p$-Lipschitz in $\gamma$,
so the stated perturbations also give $o(1)$. For $h=1,\ldots,4$ the answers give all elementary
symmetric functions through degree four by Newton's identities,
allowing zero padding for shorter tuples. Discard padding to
recover each multiset, since its elements have modulus one.

The prime matrices also admit a second extraction using only
shifted horizontal statistics. Take an independent uniform height
$t'$ and subtract $x_T(\rho_{F_j}(t'+h))$ from
$x_T(\rho_{F_j}(t+h))$. This difference uses only the real parts
and $\ell_T$ once the windows are chosen. The joint limiting
variables are $Y_j(h)-Y_j'(h)$ with an independent copy of the
whole process. Write $K_{ij}(h)$ for half the covariance of these
limiting differences at $(i,0)$ and $(j,h)$. The logarithmic series
gives
\begin{equation}\label{eq:frK}
 K_{ij}(h)=\frac12\Re\sum_p\sum_{l\ge1}
 \frac{S_{F_i,p}(l)\overline{S_{F_j,p}(l)}}{l^2p^{2l\sigma_*}}
 e^{ilh\log p}.
\end{equation}
This series is absolutely and uniformly convergent by the
Ramanujan and Euler bounds above. The covariance here is taken
\emph{after} the weak limit, or equivalently by truncating both
differences before the limit and then removing the truncations.
Uniqueness of prime powers gives
\[
 a_{F_i}(p)\overline{a_{F_j}(p)}
 =4p^{2\sigma_*}
 \lim_{L\to\infty}\frac1{2L}
 \int_{-L}^{L}K_{ij}(h)e^{-ih\log p}\,dh .
\]
\section{Recovering the local parameters from uncalibrated heights}
\label{sec:denseaffine}

Here the degree is known and the local factors are reciprocals of polynomials
of degrees from one through four. Their degrees may also be unknown. We give two inversion formulas for ordinates measured in
unknown units from an unknown origin. The first reads the entire
Euler product from a family of Fourier coefficients. The second
permits arbitrary omissions and false records under sharp size and
accuracy conditions. Both concern limiting data.

Write $D=2$, $L=D(1-\sigma_*)$, $\lambda_0=2\log Q$ and
\[
 W(y)=e^{i\pi D(1-2\sigma_*)/2}\pi^{2iDy}
           \frac{\Gamma(L-iDy)}{\Gamma(L+iDy)},\qquad
 V_\lambda(y)=W(y)e^{-i\lambda y}.
\]
For a multiset $A$ of $1\le h\le4$ unit complex numbers, put
\[
 P_{p,A}(u)=\prod_{\alpha\in A}(1-\alpha p^{-\sigma_*}u),\qquad
 R_{p,A}(u)=\frac{\overline{P_{p,A}(u)}}{P_{p,A}(u)}
 \quad (|u|=1).
\]
Write $A_{0,p}$ for the true multiset at $p$. The rational extension
of $R_{p,A}$ is
\begin{equation}\label{eq:densephase}
 R_{p,A}(u)=u^{-h}
 \frac{\prod_{\alpha\in A}(u-\bar\alpha p^{-\sigma_*})}
      {\prod_{\alpha\in A}(1-\alpha p^{-\sigma_*}u)}.
\end{equation}
In particular $u^hR_{p,A}(u)$ is regular and nonzero at zero,
and its poles all have modulus $p^{\sigma_*}$. These two facts
will distinguish the prime frequencies even at primes where the
trace vanishes.

\subsection{Sampling the phase}

Let $\mathcal Y_U$ be the set of distinct ordinates of nontrivial
zeros in $[U,2U]$, and write $\mathbb E_U$ for uniform averaging over
$\gamma\in\mathcal Y_U$. Put $\ell=D\log U$. The windows in
\eqref{eq:frwindows} give $|\mathcal Y_U|\sim U\ell/(2\pi)$ and,
uniformly for measurable $|\phi|\le1$,
\begin{equation}\label{eq:densewindow}
 \mathbb E_U\frac{\ell}{2\pi}\int_{-\pi/\ell}^{\pi/\ell}
       \phi(\gamma+x)\,dx
    = \frac1U\int_U^{2U}\phi(t)\,dt+o(1).
\end{equation}
Indeed any ordinate repeated among right-hand zeros has its window
contained in the set of overlap, which has total window mass $o(U)$.
Reflection adds no ordinates and the remaining exceptions contribute
$o(U\log U)$ records. Shifting either endpoint by a bounded amount
also changes only $o(U\log U)$ records. This follows from the same
window estimate on $[U,2U]$ and the adjacent dyadic intervals.

Consequently any fixed finite family of linear phases
$e^{i\omega\gamma}$ has as limit Haar measure on the closure of
the corresponding one-parameter subgroup, independently of
$\gamma/U$, which tends to the uniform law on $[1,2]$. Indeed one
can use \eqref{eq:densewindow} on characters times continuous
functions of $t/U$, since the variation over a window is $o(1)$.
The assertion follows by integration of each character. In
particular the limits $\zeta_p$ of $p^{-i\gamma}$ are independent
uniform phases by unique factorization.

Jointly with these limits one has
\begin{equation}\label{eq:densephasejoint}
 V_{\lambda_0}(\gamma)\ \Longrightarrow\
 Z=\prod_p R_{p,A_{0,p}}(\zeta_p).
\end{equation}
Indeed the limit product converges almost surely and in mean by the
random Euler product in \eqref{eq:frjoint}. By the window sampling
argument one may take $\gamma=\Im\rho_F(t)$ in bounded tests,
with $t$ uniform on $[U,2U]$. For $\rho=\rho_F(t)$,
\[
 M(\rho)=-H(\rho)=-H(s_t)+o_{\mathbb P}(1)
\]
by \eqref{eq:frmeanapprox} and tightness of $x_U(\rho)$.
The limit of $H(s_t)$ is nonzero almost surely.
Replacing $\Re\rho$ by $\sigma_*$ in the phase of $M$ gives
an error $o_{\mathbb P}(1)$ because the analytic factor in
\eqref{eq:gi-g-phase} has logarithmic derivative with bounded
imaginary part on that segment, and the remaining multiplier
is positive up to a relative $o(1)$. Dividing the leading term
by its conjugate gives
\[
 V_{\lambda_0}(\gamma)=
       H(s_t)/\overline{H(s_t)}+o_{\mathbb P}(1).
\]
The right side can be assigned any bounded value at zeros of $H$.
The joint distribution with the fixed linear phases and $t/U$
is obtained as in \eqref{eq:frjoint}, first for finite Dirichlet
polynomials on a fixed finite collection of subintervals and
then by \eqref{eq:frmeanapprox}. Only in the linear phases and
$t/U$ may we replace $t$ by $\gamma$ using $|\gamma-t|\le\pi/\ell$
with probability tending to one. This gives \eqref{eq:densephasejoint}.

\subsection{The upper endpoint at each prime}

\begin{proposition}\label{prop:denseupper}
Suppose the data consist of the distinct ordinates in the range
$T\le b\gamma+a\le2T$ recorded as $v=b\gamma+a$, for fixed unknown
$b>0$ and $a\in\R$. Allow $o(T\log T)$ insertions and deletions in
total, and uniform errors $o(1/\log T)$ on the remaining records.
Along any sequence $T\to\infty$ the data determine $b,a,Q$ and
all local parameters at every prime.
\end{proposition}

\begin{proof}
For the resulting list $\mathcal L_T$ of size $n_T$ one has
\[
 b=\frac D{2\pi}\lim_{T\to\infty}\frac{T\log T}{n_T}.
\]
With this exact $b$, form for real $\lambda$ and bounded continuous
$f$ on $\R$ the averages
\[
 A_T(\lambda;f)=\frac1{n_T}\sum_{v\in\mathcal L_T}
                    f(v/T)V_\lambda(v/b),\qquad
 A(\lambda)=\lim_{U\to\infty}\mathbb E_U V_\lambda(\gamma).
\]
The last limit exists by \eqref{eq:densephasejoint}. Put
$c=a/b$ and $U=T/b$. Stirling's formula gives
\begin{align}
 A_T(\lambda;f)
 &=e^{-i\lambda c}\left(\frac{\pi}{DU}\right)^{2iDc}
   A(\lambda)\int_1^2 f(x)x^{-2iDc}\,dx+o(1).
 \label{eq:denseweighted}
\end{align}
Indeed $W(\gamma+c)/W(\gamma)=(\pi/(D\gamma))^{2iDc}+o(1)$
uniformly in this range, and $\gamma/U$ is asymptotically independent
of the phases. The derivative of $V_\lambda$ is $O_\lambda(\log T)$
throughout the relevant range, so perturbations give $o(1)$.

Define $\Xi=\{\lambda:\lim_T|A_T(\lambda;1)|>0\}$.
This is exactly $\{\lambda:A(\lambda)\ne0\}$ since
$\int_1^2x^{-2iDc}\,dx\ne0$. Write $m$ for uniform probability
on the circle and put
\[
 c_p(k)=\int u^k R_{p,A_{0,p}}(u)\,dm(u)\qquad(k\in\Z).
\]
By \eqref{eq:densephasejoint}, $A(\lambda)$ vanishes unless
$\lambda-\lambda_0=\sum_p k_p\log p$ for finitely supported
integers $k_p$, in which case
\begin{equation}\label{eq:densefourier}
 A(\lambda)=\prod_p c_p(k_p).
\end{equation}
This follows first for finite products by averaging characters,
then by mean approximation. By \eqref{eq:densephase}, $c_p(k)=0$
for $k>h_p$ and $c_p(h_p)\ne0$, where $h_p=|A_{0,p}|$. Also $c_p(0)=1+O(p^{-2\sigma_*})$
by expanding the local ratio to first order and averaging. Thus
$\Xi$ is nonempty. One can choose $k_p=h_p$ at the finitely
many primes with $c_p(0)=0$ and zero elsewhere.

Fix any $\lambda_*\in\Xi$. The limits of
$A_T(\lambda_*;f)/A_T(\lambda_*;1)$ determine $c$ by
\eqref{eq:denseweighted}, since distinct $c$ give nonproportional
densities $x^{-2iDc}$ on $[1,2]$. This recovers $a$ and then all
$A(\lambda)$. Let $v_p$ be the usual valuation of a
positive rational. All $e^{\lambda-\lambda_*}$ with
$\lambda\in\Xi$ are positive rationals. Define
\[
 l_p=\max_{\lambda\in\Xi}v_p(e^{\lambda-\lambda_*}),
 \qquad \lambda_p=\lambda_*+l_p\log p.
\]
If $k_p^*$ are the finitely supported coordinates of
$\lambda_*-\lambda_0$ in \eqref{eq:densefourier}, then
$l_p=h_p-k_p^*$ since we can replace the $p$ coordinate
by $h_p$ with all others unchanged. In particular $\lambda_p\in\Xi$.
The data thus determine
\[
 \sum_{r\ge0}\frac{A(\lambda_p-r\log p)}{A(\lambda_p)}u^r
 =\frac{u^{h_p}R_{p,A_{0,p}}(u)}{c_p(h_p)}
 \qquad(|u|<p^{\sigma_*}).
\]
The zeros in the open unit disc are precisely
$\bar\alpha p^{-\sigma_*}$ for $\alpha\in A_{0,p}$, with
multiplicity. This gives both $A_{0,p}$ and $h_p$. Finally
$\lambda_0=\lambda_*-\sum_p(h_p-l_p)\log p$ determines $Q$.
\end{proof}

\subsection{Arbitrary subsets and errors}

We next allow the genuine observations to be selected adversarially.
The scale can no longer be read from the count. Use trial values
$\theta=(\lambda,b,a)$, with $b>0$, $\lambda,a\in\R$, and
$y_\theta(v)=(v-a)/b$. For each $p$ let $\mathcal G_p$ consist
of finite products
\[
 g(y)=\prod_{q\in J}R_{q,A_q}(q^{-iy})
 \qquad(p\notin J)
\]
over primes, with arbitrary trial multisets of one to four unit numbers.
For a trial multiset $A$ at $p$ use
\begin{align*}
 f_j(y)&=\exp\big(-j|V_\lambda(y)-R_{p,A}(p^{-iy})g(y)|\big),\\
 S_p(\theta,A)
 &=\lim_{j\to\infty}\ \sup_{g\in\mathcal G_p}\
   \limsup_{T\to\infty}\frac1{n_T}\sum_{v\in\mathcal L_T}f_j(y_\theta(v)).
\end{align*}
The outer limit exists by monotonicity. Each finite product is fixed
in the innermost limit. Roots of unity suffice for the parameters
of $g$ by uniform approximation.

\begin{theorem}\label{thm:denseaffine}
Along any sequence $T\to\infty$ let $\mathcal L_T$ be lists of real
numbers of size $n_T\gg T\log T$. Suppose at least a fraction
$1/2+\delta$, for some fixed $\delta>0$, of each list can be matched
injectively to distinct ordinates $\gamma$ of nontrivial zeros of
one constructed function with
\[
 T\le b_0\gamma+a_0\le2T,\qquad
 v=b_0\gamma+a_0+o(1/\log T)
\]
uniformly, for fixed unknown $b_0>0$ and $a_0\in\R$. The other
entries are arbitrary. Exactly one $\theta$ admits at every prime
$p$ a multiset $A$ with $S_p(\theta,A)>1/2$. For that $\theta$
each $A$ is unique. The answers are $\theta_0=(2\log Q,b_0,a_0)$
and $A=A_{0,p}$.
\end{theorem}

\begin{proof}
Use first the full set of genuine ordinates. We may average over
$\mathcal Y_U$ for $U=T/b_0$ by the endpoint observation above.
Write $r=b_0/b$ and $c=(a_0-a)/b$. The trial argument of an exact
record is $r\gamma+c$. At the true parameters and true $A$ the
full average of $f_j$ can be made arbitrarily close to one in
the limit for each $j$ by taking $g$ to contain all factors except
$p$ up to a sufficiently large cutoff, by \eqref{eq:densephasejoint}.

For exclusion fix $\theta,p,A$. It suffices to show for some
positive integer $k$ that
\begin{equation}\label{eq:denseexclude}
 \left(\frac{V_\lambda(r\gamma+c)}
              {R_{p,A}(p^{-i(r\gamma+c)})}\right)^k
\end{equation}
has a limiting law, jointly with the trial phases at $q\ne p$,
which conditionally on those phases and possibly additional
variables is a rotation of a fixed nonatomic law. It suffices
to have such a limit on a further subsequence of each subsequence,
with the same law up to rotation. In fact the maximal mass
$m(\epsilon)$ of a closed disc of radius $\epsilon$ for the fixed
law tends to zero by compactness. If the distance in the test is
at most $\epsilon$, \eqref{eq:denseexclude} lies within $k\epsilon$
of $g(r\gamma+c)^k$. By the closed-set bound for weak convergence,
\[
 \limsup_{U\to\infty}\mathbb E_U f_j(r\gamma+c)
       \le m(k\epsilon)+e^{-j\epsilon}.
\]
This bound survives taking the supremum over $g$ and tends to
zero on first letting $j\to\infty$ and then $\epsilon\downarrow0$.

By Stirling's formula,
\begin{align*}
 V_\lambda(y)
  &=\exp\big(i(-2Dy\log y+B_\lambda y+\pi(1-D)/2)\big)(1+o(1)),\\
 B_\lambda&=2D(1+\log(\pi/D))-\lambda
 \qquad(y\to+\infty).
\end{align*}
Suppose $r$ is irrational. For any fixed nonzero integer $h$ and
real $\omega$, the average over $U\le t\le2U$ of
$\phi(t)=V_\lambda(rt+c)^h e^{i\omega t}$ tends to zero.
After removing the uniform $o(1)$ the phase has monotone derivative
of magnitude $\gg\log U$, so this follows by integration by parts.
Uniformly for $|x|\le\pi/\ell$,
\[
 \phi(\gamma+x)=\phi(\gamma)e^{-2ihr\ell x}+o(1).
\]
Thus \eqref{eq:densewindow} gives
\[
 \frac{\sin(2\pi hr)}{2\pi hr}\mathbb E_U\phi(\gamma)=o(1).
\]
The prefactor is nonzero. By the character criterion the trial
phase $V_\lambda(r\gamma+c)$ therefore has uniform limit independent
of all fixed linear phases. This gives exclusion with $k=1$.

Now write $r=m/n$ in lowest terms, $m,n$ positive integers.
Expanding the phases at the ordinate $\gamma$ gives
\begin{align}
 V_\lambda(r\gamma+c)^n
   &= C_U (\gamma/U)^{-2inDc}e^{i\nu\gamma}
             V_{\lambda_0}(\gamma)^m+o(1),\label{eq:denseres}\\
 \nu&=m(B_\lambda-2D\log r-B_{\lambda_0}),\qquad |C_U|=1.
 \notag
\end{align}
Here $C_U$ is independent of $\gamma$. Pass to a subsequence on
which $C_U$ converges. If $c\ne0$, the factor in $\gamma/U$ has a
nonatomic limit independent of the remaining limiting factors by
\eqref{eq:densephasejoint}. This gives exclusion with $k=n$.
Suppose $c=0$. If $\nu$ lies outside the rational span of the
logarithms of primes, the limit of $e^{i\nu\gamma}$ is uniform
independently of all true and trial prime phases, giving the same
conclusion.

Otherwise take an integer $h\ge1$ with $h\nu=-\sum_q k_q(\log q)/n$
for finitely supported integers $k_q$. The phases $q^{-i\gamma/n}$
have independent uniform limits $u_q$. Raise \eqref{eq:denseres}
to the $h$th power. Conditioning on all $u_q$ except $u_p$ leaves
in \eqref{eq:denseexclude}, for $k=nh$, a rotation of
\[
 u^{k_p}
 \frac{R_{p,A_{0,p}}(u^n)^{mh}}{R_{p,A}(u^m)^{nh}},
 \qquad u=u_p.
\]
A nonconstant rational function without poles on the circle has
nonatomic law there because each fibre is finite. Constancy requires
$m=n$ by \eqref{eq:densephase}. Indeed the finite poles outside the unit
disc of the numerator have modulus $p^{\sigma_*/n}$, and those
of the denominator have modulus $p^{\sigma_*/m}$. They must agree
with multiplicities. Hence $m=n=1$, and comparison of the poles
then gives $A=A_{0,p}$. Constancy now requires $k_p=0$.
If at each prime some $A$ survives exclusion, we therefore have
$r=1$, $c=0$, $\nu=0$ and $\lambda=\lambda_0$. For this calibration
every incorrect multiset is excluded.

For fixed tests, perturbations on the genuine entries change each
summand by $o(1)$ by the derivative bound for $V_\lambda$ and
bounded derivatives of the fixed local factors. The full set size
divided by $n_T$ is bounded. Thus the sum of a nonnegative test
over the matched records, divided by $n_T$, is bounded by a fixed
multiple of its full average plus $o(1)$. Apply this to $1-f_j$
for the true parameters and to $f_j$ in the exclusion cases.
The true scores are at least $1/2+\delta$ and the excluded scores
at most $1/2-\delta$.
\end{proof}

\begin{remark}\label{rem:denseunknownline}
The displacement $\sigma_*$ can even be treated as an unknown
in $(1/2,1)$ if the preceding sampling hypotheses hold with that
value. The displayed Stirling asymptotic for $V_\lambda$ is
independent of $\sigma_*$, so one may use any fixed value in $W$.
In Proposition~\ref{prop:denseupper} the common modulus of the
zeros gives $p^{-\sigma_*}$. In Theorem~\ref{thm:denseaffine}
use a trial exponent $\sigma\in(1/2,1)$ for all trial factors.
Equality of the exterior pole sets requires
$\sigma/\sigma_*=m/n$. A common pole lying over parameters of
multiplicities $d_0,d$ requires $m d_0=n d$, so $n\mid d_0$
and $m\mid d$. Counting all the poles with multiplicity shows
that the true and trial local degrees coincide, say at $h_p$.
Thus $mn\mid h_p\le4$. Since $1/2<m/n<2$ and $(m,n)=1$, this
forces $m=n=1$ and $\sigma=\sigma_*$. It allows repeated
parameters and unknown degrees.
\end{remark}

\begin{corollary}\label{cor:denselist}
Replace $1/2+\delta$ in the matching hypothesis of
Theorem~\ref{thm:denseaffine} by any fixed $0<\eta\le1$.
Then at most $\lfloor1/\eta\rfloor$
different tuples $(a_0,b_0,Q,(A_{0,p})_p)$ can explain the lists.
The bound is sharp.
\end{corollary}

\begin{proof}
For two different explanations the index sets of their matched
records intersect in $o(n_T)$ entries. Otherwise along a subsequence
the intersection would itself form lists of size $\gg T\log T$
with two perfect explanations, contrary to
Theorem~\ref{thm:denseaffine}. Summing over any fixed finite number
of explanations gives the bound. Conversely take equal numbers
$\asymp T\log T$ of records from each of $\lfloor1/\eta\rfloor$
distinct constructed functions, with units and origin fixed.
\end{proof}

\subsection{Sharpness of the sampling conditions}

Even with $Q$, units and origin known, a vanishing majority margin,
a smaller order of list size, or a fixed positive error allowance
in units of $1/\log T$ can each preclude identification. Take two
different members $F_1,F_2$ constructed with the same $Q$. We first
show that for every fixed $0<\epsilon<1$ there are
$\gg_\epsilon T\log T$ distinct real numbers in $[T,2T]$ admitting
injective matches to ordinates of both members with errors
$<\epsilon/\ell_T$, where $\ell_T=D\log T$.

For $t$ uniform on $[T,2T]$, the common phase $\omega_t$ in
\eqref{eq:frlocal} has a uniform limit independent of the limiting
pair of remainders $H_j(s_t)$. Indeed by the Gaussian asymptotic
and Stirling's formula its phase is
$-Dt\log t+B_{\lambda_0}t/2+\pi(1-D)/4+o(1)$ modulo $2\pi$.
Every nonzero integral multiple of this phase plus a fixed linear
phase has vanishing exponential average by integration by parts as
above. Approximation by the finite Dirichlet polynomials in
\eqref{eq:frmeanapprox} proves the assertion.

The arguments of the two limiting random Euler products in
\eqref{eq:frjoint} differ by less than $\epsilon/4$ modulo $2\pi$
with positive probability. To see this, use logarithms defined by
their local power series. At each prime the imaginary part of
the difference is a continuous real function of the uniform phase,
with mean zero. Thus every neighbourhood of zero has positive
probability for that term. The terms are independent across primes,
and the tail of the series tends to zero in mean square. First
choose the tail small with positive probability and then restrict
the finitely many remaining terms independently to sufficiently
small neighbourhoods of zero. The independent uniform limit of
$\omega_t$ now gives a positive limiting lower bound for the event
\[
 \big|\arg(-\omega_t/H_j(s_t))\big|<\epsilon/2
 \quad(j=1,2),
\]
with arguments in $(-\pi,\pi]$. One may also restrict both
$|H_j(s_t)|$ to a fixed compact subinterval of $(0,\infty)$
by tightness and nonvanishing of the limits. The model zeros in
\eqref{eq:frlocal} with these imaginary parts then lie in a
fixed compact set. Rouch\'e's theorem on discs of radius
$\epsilon/4$ around them gives, outside a set of probability
$o(1)$, an ordinate of each member within $\epsilon/\ell_T$ of
$t$. Discard unit intervals at the two endpoints. A maximal
$3/\ell_T$-separated subset of these $t$ has size
$\gg_\epsilon T\log T$, since intervals of radius $3/\ell_T$
about it cover a set of measure $\gg_\epsilon T$. The matches to
each function are injective, as claimed.

This proves the assertion about a fixed error allowance. For any
prescribed positive integer sizes $m_T=o(T\log T)$, let
$\epsilon\downarrow0$ in steps sufficiently slowly to retain at
least $m_T$ common records at every large $T$. Keeping just $m_T$
gives ambiguity with errors $o(1/\log T)$. Finally take any
$0<\delta_T\downarrow0$ and even $n_T\asymp T\log T$ smaller than
both full counts. Use $m_T=2\lceil\delta_T n_T\rceil$ common records
and append $(n_T-m_T)/2$ unused ordinates of each member.
Each admits a match on at least a fraction $1/2+\delta_T$ of the
list with the required small errors. This proves all three claims.
\section{Helson zeta functions}\label{sec:helson}

We apply Theorem~\ref{thm:interp} with linear denominators. The
real-linearity of the projection in Section~\ref{sec:directions}
lets us keep the trace on the unit circle, with exact algebraic
relations between different coordinates.

\subsection{Characters of a torus}

Fix $r\ge1$ and finitely many distinct vectors
$k_1,\ldots,k_m\in\Z^r\setminus\{0\}$. Begin with no two opposite.
For each prime $p$ choose an independent uniform point
$z_p=(z_{1,p},\ldots,z_{r,p})$ on the unit torus, independently
of $X_p$, and put $u_j=z_p^{k_j}$. For $v\in\R^r$ write
\[
 L_pv=(\iu u_j\,k_j\cdot v)_{j=1}^m.
\]
Take $V=\C^m$ as a real vector space. At selected primes take
$T_p=\operatorname{im} L_p$. There is a right inverse on $T_p$
taking $c$ to $v\in(\ker L_p)^\perp$ with $|v|\ll |c|$, since
the singular values of $L_p$ do not depend on $z_p$. Moreover
$\|L_p\|^2 R_p\ge L_p L_p^*$, using the real adjoint. For
$x\in\C^m$, orthogonality of distinct characters gives
\[
 \E |L_p^*x|^2
 =\E\left|\sum_j k_j\Re(\iu u_j\bar x_j)\right|^2
 =\tfrac12\sum_j |k_j|^2 |x_j|^2 .
\]
This proves \eqref{eq:frame}. The condition on opposite characters
prevents cross terms between an exponent and the negative of another.

At unselected primes put $v=0$. In either case the denominators
\[
 P_{j,p,c}(w)=1-u_j e^{\iu k_j\cdot v}w
\]
have the required centering at $c=0$, since each $u_j$ is
uniform. The linear coefficient of the quotient is
$u_j(e^{\iu k_j\cdot v}-1)=c_j+O(|c|^2)$. Its subsequent
coefficients are that same difference times powers of
$u_j e^{\iu k_j\cdot v}$. Thus \eqref{eq:localbounds} holds.

We get completely multiplicative functions $\chi_l$ by setting
$\chi_l(p)=z_{l,p}e^{\iu v_l}$, where $v$ is the vector found for
the prime $p$. The $j$th function is exactly $\zeta_{\chi^{k_j}}$.
For opposite characters take the complex conjugates of the
coefficients. This preserves the completion and primitivity,
since conjugation of coefficients is an involution of $\mathcal S$.
The same mean estimates apply at negative heights by the identical
proof. Alternatively, conjugate all the inputs in the construction,
using conjugate permitted directions and the same real density.
This proves the zero assertions also for the opposite characters.
To distinguish all characters simultaneously, require $z_2^k\ne1$
for every nonzero $k\in\Z^r$, an event of probability one.
There is no correction at 2. This proves Theorem~\ref{thm:powers}.

For any two distinct exponents in the list, the raw prime products
$z_p^{k_j-k_l}$ are centered, bounded and independent. The same
partial sum estimate as in Section~\ref{sec:frfixed} applies.
Since corrections have dyadic absolute sum $O(P^{1-s_2})$, the
mixed prime series converges locally uniformly on $\Re s>1-s_2$.
The coefficientwise product of any two characters is itself a
character, so any desired \emph{finite} collection of nontrivial
products and quotients can be included in the list. The zero
exponent gives the ordinary Riemann zeta function.

\subsection{Maximal correlations}

There is a second choice of raw phases when all $k_j$ are odd
integers and $r=1$. At unselected primes take $z_p$ to be a
uniform sign. At selected primes retain the uniform circle law.
The previous calculation of the conditional expectation is unchanged.
The raw mean vanishes in each coordinate since the exponents
are odd. At 2 require selection and an irrational argument divided
by $2\pi$. This event has positive probability under the original law, so all the functions
including opposite characters are again distinct. Outside the
selected set all their prime coefficients agree exactly.
By \eqref{eq:densemask} the sum of $p^{-s}$ over the selected
primes converges absolutely for $\Re s>1-b_*$.

Thus all the mixed sums over odd exponents equal $\log\log x$
plus a constant and $o(1)$ by Mertens' theorem. The diagonal
sums are exactly $\sum_{p\le x}1/p$. This choice has a necessary
consequence for even exponents. For every nonzero integer $l$
the product $\zeta_{\chi^{2l}}/\zeta$ continues holomorphically
and without zeros to $\Re s>1-b_*$ by absolute convergence of
the logarithmic difference. In particular $\zeta_{\chi^{2l}}$
has a simple pole at one.

In fact we can arrange that \emph{every one} of these even powers
has a natural boundary at $\Re s=1-b_*$. Choose distinct positive
frequencies $\lambda_n$ dense in $(0,\infty)$ and put
\[
 w(t)=\tfrac34+\sum_{n\ge1}2^{-n-3}\cos(\lambda_nt).
\]
At selected primes choose the uniform circle law with probability
$w(\log p)$ and the fair sign law otherwise. The conditional
covariance in \eqref{eq:frame} still has a uniform positive lower
bound. Keep the choices independent between primes and at $2$ require selection,
the circle alternative and irrational argument divided by $2\pi$. Under the original law, before imposing the condition at 2,
for any fixed $l\ne0$,
\[
 \E(z_p^{2l}-1)=-p^{-b_*}w(\log p).
\]
All centered series converge locally uniformly for $\Re s>1/2$
almost surely by the same even moment estimate as before,
simultaneously for countably many $l$. The corrections to the
linear coefficients are $O_l(|c(p)|)$ and only the selected primes
can change. All powers of $p^{-s}$ beyond the first are absolutely
summable on compact subsets of $\Re s>1/2$. Consequently, for
$\Re s>1-b_*$ the logarithm of $\zeta_{\chi^{2l}}/\zeta$ is
\begin{equation}\label{eq:helboundary}
 -\tfrac34\log\zeta(s+b_*)-
 \sum_{n\ge1}2^{-n-4}\sum_{\pm}\log\zeta(s+b_*\pm\iu\lambda_n)
 +H_l(s)
\end{equation}
where $H_l$ is holomorphic for $\Re s>1-s_2$.

For $s=1-b_*+h+\iu\lambda_n$, $h\downarrow0$, divide the real
part of \eqref{eq:helboundary} by $\log(1/h)$. The result tends
to $-2^{-n-4}$, since $\zeta$ has no zero on $\Re s=1$ and its
only pole there is at one. Dominated convergence follows from
$|\log\zeta(1+h+\iu t)|\le\log\zeta(1+h)$ for the Euler branch
and summability of the weights. A nonzero meromorphic function
has an integer as this limit wherever it continues meromorphically.
Thus no such continuation exists near these points or their
counterparts at negative heights. Density proves the assertion.
This proves Theorem~\ref{thm:odd}.

\subsection{Correlations of arbitrary unimodular sequences}

For given $v_{j,p}$ of modulus one, use a common independent
uniform circle phase $u_p$ and let the raw values be $u_p v_{j,p}$.
This time take $V=\C^m$ and use the following direct sum of
real lines at selected primes,
\[
 T_p=\bigoplus_{j=1}^m\iu u_p v_{j,p}\R .
\]
The expectation of the orthogonal projection is $\tfrac12\Id$.
For $c_j=\iu u_p v_{j,p}t_j$ take the corrected values
$u_p v_{j,p}e^{\iu t_j}$. The same quotient estimate holds and
$c(p)=0$ off the selected set. At $2$ choose the $v_{j,2}$ distinct before
multiplying them by $u_2$. This gives the claimed pointwise
approximation at every other prime. In particular the differences
in the matrices of prime products are absolutely summable against
$p^{-\sigma}$ for $\sigma>1-s_2$ by \eqref{osc:cbudget}.

\subsection{Agreement of Euler factors and separation of ordinates}

The next consequence relates the size of the exceptional prime set
to the zero data. For comparison, the strong multiplicity one
theorem of Farmer \cite[Theorem~1.1]{Farmer} has an exceptional
set of size $O(x^{1/2-\delta})$ with additional hypotheses.
Our bound on the exceptional set is much weaker.

\begin{corollary}\label{cor:separation}
For each $m$ and all sufficiently large $Q$ there are $m$ distinct
primitive entire Helson zeta functions with \eqref{eq:frcomp}
that coincide at every prime outside a common set of counting
function $O(x^{1-b_*}/\log x)$. For any two distinct members
$F,G$ put $d_p=|a_F(p)-a_G(p)|$. Then
\[
 \sum_p d_p p^{-.837+b_*/2}<\infty,\qquad
 \sum_p d_p p^{-\sigma_*}=\infty .
\]
For any fixed $a\in\R$ and $b>0$, at most $o(T\log T)$ distinct
ordinates of $F$ in $[T,2T]$ can be matched injectively to distinct
ordinates of $G$ in the coordinates $b\gamma+a\in[T,2T]$ with
uniform errors $o(1/\log T)$.
\end{corollary}

\begin{proof}
Set $v_{j,p}=1$ for all $p>2$ in the preceding construction.
Then $d_p\ll|c(p)|$ there and $d_p=0$ at unselected primes.
On a dyadic block, Cauchy--Schwarz, \eqref{osc:cbudget} and the
count of selected primes give
\[
 \sum_{P<p\le2P}d_p\ll P^{.837-b_*/2}(\log P)^{-8}.
\]
This proves convergence. A positive proportion of matching
ordinate records on any subsequence would give a list satisfying
Theorem~\ref{thm:denseaffine} with two perfect explanations.
This is impossible since the local parameters differ at $2$.

Suppose the second series also converged. Then the logarithm of
$F/G$ given by the Euler expansions would converge absolutely
on $\Re s>\sigma_*$, since the higher powers converge there.
Hence $F$ and $G$ would share all zeros in this half-plane.
Yet a positive proportion of the right-hand zeros of $F$ are
strictly to the right of $\sigma_*$. Indeed the limiting variable
$Y$ in \eqref{eq:frB} has unbounded upper support. Each independent
summand can be arbitrarily close to $\log(1+p^{-\sigma_*})$
with positive probability, the sum of these maxima diverges, and
the centered tail tends to zero in mean square. Thus
$\Pr(Y>1-\mu_T)>0$, where $\mu_T$ is constant in $T$.
By \eqref{eq:frread} and the window estimate these zeros give
$\gg T\log T$ distinct ordinates, a contradiction.
\end{proof}
\section{Reciprocal quartics}\label{sec:quartics}

\subsection{Prescribing all four local parameters}\label{sec:densesatake}

Gu and Iskander \cite[\S4.2, especially (19)]{GI} vary a local
polynomial to change its first coefficient. In degree four we can
keep the determinant fixed and start from an arbitrary configuration
of four points on the unit circle, even one with repetitions. This
will also let us prescribe the second elementary symmetric function
exactly for uniformly separated configurations.

\begin{lemma}\label{lem:densesatake}
Fix $\kappa_0>0$ and $0<\eta_0<\kappa_0/4$. At each prime $p$ let
$\lambda_1,\ldots,\lambda_4$ be any four unimodular numbers with
product $\Delta$. For a sign $\varepsilon\in\{1,-1\}$ there are
polynomials
\[
 P_c(T)=\prod_{j=1}^4(1-\alpha_j(c)T),\qquad
 |\alpha_j(c)|=1,\qquad \prod_j\alpha_j(c)=\Delta ,
\]
for $|c|\le p^{-\kappa_0}$ at sufficiently large primes, and for
$c=0$ at the remaining primes. The construction is uniform in the
initial configuration. The parameters have pairwise distances
$\gg p^{-\eta_0}$ and can be labelled so that
\[
 \alpha_j(c)=\varepsilon\lambda_j+O(p^{-\eta_0}),\qquad
 |\alpha_j(c)-\alpha_j(c')|\ll p^{3\eta_0}|c-c'|.
\]
Writing $b=\sum_j\alpha_j(0)$, we have
\begin{align}
 P_c(T)&=P_0(T)-cT-\Delta\bar c T^3,\qquad
 \sum_j\alpha_j(c)=b+c,\label{eq:densequartic}\\
 \frac{P_0(T)}{P_c(T)}
 &=1+cT+\sum_{\nu\ge2}d_\nu(c)T^\nu,\qquad
 |d_\nu(c)|\ll (1+\nu)^3|c|.\label{eq:densequotient}
\end{align}
The functions $d_\nu$ are Lipschitz with constants
$O((1+\nu)^7)$. The raw polynomial $P_0$ is obtained from a fixed
polynomial by replacing $T$ by $\varepsilon T$. We may retain the
initial parameters exactly up to this sign at $c=0$ whenever their
minimum circular angular gap is at least $p^{-\eta_0}$. For
conjugation-invariant initial multisets, $P_c$ can be taken real
for real $c$.
\end{lemma}

\begin{proof}
Put $r=p^{-\eta_0}$. First separate the parameters, before introducing
the sign. If their minimum angular gap is less than $r$, take
nondecreasing arguments in an interval of length $2\pi$. Move each
argument a fraction $r$ of the way to the corresponding member of
an arithmetic progression of common difference $\pi/2$ with the
same mean. The sum is unchanged, each displacement is $O(r)$, and
every circular gap, including the last one, is at least $\pi r/2$.
For a conjugation-invariant multiset of product one, take the two
conjugate pairs with arguments $\pm u,\pm v$, $0\le u\le v\le\pi$.
Move $(u,v)$ a fraction $r$ of the way to $(\pi/3,2\pi/3)$. For
product $-1$ retain $1,-1$ and move the remaining pair in the
same manner towards $\pm\pi/2$. These alternatives preserve the
product and give gaps at least $r$. Multiply all four parameters
by $\varepsilon$ and form $P_0$.

Define $P_c$ by \eqref{eq:densequartic}. Its coefficients give
$P_c(T)=\Delta T^4\overline{P_c(1/\bar T)}$. Thus for either
choice of square root,
\[
 t\longmapsto\Delta^{-1/2} e^{-2\iu t}P_c(e^{\iu t})
\]
is real. At $c=0$ it has opposite signs at the two ends of each
arc of angular radius $r/4$ about a root of $P_0$. At these ends
its modulus is $\gg r^4$ by the product formula. The perturbation
has modulus at most $2p^{-\kappa_0}=o(r^4)$. Each arc therefore
contains a root of $P_c$, and degree four implies simplicity and
exhaustion. Label the parameters by these arcs. Evaluating $P_{c'}$
at $1/\alpha_j(c)$ gives an upper bound $2|c-c'|$ and a lower
bound $\gg r^3|\alpha_j(c)-\alpha_j(c')|$ from the other three
factors. This proves the claims on the parameters.

Finally $|[T^\nu]P_c^{-1}|\le\binom{\nu+3}{3}$. Apply this bound
first to $(P_0-P_c)/P_c$, then to
$P_0(P_{c'}-P_c)/(P_cP_{c'})$. The first application gives
\eqref{eq:densequotient}, and the convolution of the two cubic
bounds in the second gives the stated Lipschitz constants.
\end{proof}

In particular $\kappa_0=1/1000$ and $\eta_0=1/5000$ give a
Lipschitz constant $O(p^{3/5000})$ for the individual parameters.
The coefficient bounds in \eqref{eq:densequotient} have no such
loss. Every complex trace of modulus at most four is available
before separation, by rotating two copies of a conjugate pair.
Every real trace in $[-4,4]$ is available with real data of
determinant one.

\paragraph{Fixed determinant.}
The classical trace figure of $\mathrm{SU}(4)$ is the filled
astroid (see Kaiser \cite[Figure~2]{Kaiser}, where traces are divided by four).
For completeness the precise constraint for determinant one is
\[
 z=x+\iu y,\qquad R=(|x|/4)^{2/3}+(|y|/4)^{2/3}\le1.
\]
Indeed, pair the points as $e^{\iu(u\pm v)}$ and
$e^{\iu(-u\pm w)}$. With $A=\cos v$ and $B=\cos w$, their sum
has coordinates $2(A+B)\cos u$ and $2(A-B)\sin u$.
H\"older gives $R\le ((|A+B|+|A-B|)/2)^{2/3}\le1$.
Conversely set $X=|x|/4$, $Y=|y|/4$. When $R>0$ choose
\[
 (\cos u,\sin u)=R^{-1/2}(X^{1/3},Y^{1/3}),\qquad
 A,B=\sqrt R\big(\operatorname{sgn}(x)X^{2/3}
                  \mathbin{\pm}\operatorname{sgn}(y)Y^{2/3}\big).
\]
Both $|A|$ and $|B|$ are at most $R^{3/2}$, and substitution
gives the required trace. For $R=0$ use $A=B=0$.
For determinant $\Delta$ rotate the astroid by any fourth root
of $\Delta$. Lemma~\ref{lem:densesatake} keeps this determinant
exactly, even when the requested trace is on the boundary and
has to be approximated.

\paragraph{Vanishing second Dirichlet coefficient.}
There is another real choice when we require $a(p^2)=0$.
For $|b|\le1$, $c$ real and $|t|=|b+c|\le3/2$, take
\[
 P_c(T)=1-tT+t^2T^2-tT^3+T^4,\qquad t=b+c .
\]
It factors as $(1-uT+T^2)(1-vT+T^2)$, where
$u,v=(t\pm\sqrt{8-3t^2})/2$. Their difference is at least
$\sqrt5/2$ and their moduli are at most $\sqrt{8/3}<2$ by
Cauchy--Schwarz. Thus the four parameters are uniformly separated
and unimodular, with product one. The coefficient of $T^2$ in
$P_c^{-1}$ vanishes. The quotient bounds
\eqref{eq:densequotient} and the same Lipschitz estimates for
$d_\nu$ follow as before since the coefficients of $P_c$ are
uniformly Lipschitz in $c$. Taking $b=\varepsilon(1-p^{-\kappa_0})$
at the large primes ensures $|t|\le1$ and
$t=\varepsilon+O(p^{-\kappa_0})$.

\subsection{From local parameters to global functions}

Apply Lemma~\ref{lem:densesatake} independently to the prescribed
multisets at each prime, using signs $\varepsilon_p$ common to
all coordinates and independent from prime to prime. At selected
primes let $T_p=V$. To obtain complex corrections use $V=\C^m$,
or take $V=\R^m$ for real data. Condition \eqref{eq:frame} holds
with $c_0=1$. Equations \eqref{eq:densequartic} and
\eqref{eq:densequotient} verify all local conditions in
Theorem~\ref{thm:interp}. At $p=2$ one can separate the $m$
configurations while retaining each determinant, allowing the
implicit constant in the approximation to depend on the finite
tuple. For a given determinant choose three phases freely and
the fourth by the product constraint, avoiding coincidences.
For real configurations use the choices of conjugate pairs,
or one pair with $1,-1$ when the determinant is $-1$.
At this prime the tuples stay distinct since the correction vanishes.
This proves the prescription in Theorem~\ref{thm:quartic}.

When the input gaps are uniformly positive, the second elementary
symmetric functions as well as the determinants can be retained
exactly. Start with the given configurations at all primes, and
before applying the sign at $2$ change each local polynomial there
by $-dT-\Delta\bar d T^3$, using a sufficiently small $d$, real for
real data. The fixed-gap version of the arc argument in
Lemma~\ref{lem:densesatake} preserves distinct unimodular parameters
and permits avoidance of finitely many earlier traces. This changes
neither of the two prescribed coefficients. The common sign
and the subsequent corrections also preserve both.

If the input parameters are already distinct, we may leave them
exactly as prescribed up to the common sign at all unselected primes
other than $2$. Indeed these never need a nonzero local perturbation,
and the estimates for the raw coefficients require only unimodularity.
In this variant the lower bound for pairwise separation need only
hold on the selected set.

\subsection{An exact range for prime sums}

For a tuple $F$ write $a(p)=(a_{F_j}(p))_{j=1}^m$ as a column.
Let $\mathcal V_0$ be any of the following sets of columns.
\begin{enumerate}[label=\textup{(\roman*)}]
\item All entries have modulus one, for Helson zeta functions.
\item All entries have modulus at most four, for reciprocal
quartics with unimodular parameters.
\item All entries lie in the filled trace figure above, for
those quartics with determinant one.
\item All entries lie in $[-4,4]$, for real quartics of
determinant one.
\end{enumerate}

\begin{corollary}\label{cor:range}
In any of the four settings, for any sequence
$B_p\in\mathcal K:=\operatorname{conv}\{ww^*:w\in\mathcal V_0\}$
there is a tuple of pairwise distinct functions as in
Theorem~\ref{thm:interp} of the specified kind such that
\begin{equation}\label{eq:matrix}
 \sum_p (a(p)a(p)^*-B_p)p^{-s}
\end{equation}
converges locally uniformly on $\Re s>1-1/5000$, also after
any fixed number of differentiations. In particular
$\mathcal K$ is the exact set of possible $M$ in
\[
 \sum_{p\le x}a(p)a(p)^*/p = M\log\log x+C+o(1).
\]
\end{corollary}

\begin{proof}
Choose independent $w_p$ of finite support in $\mathcal V_0$ with
$\E(w_pw_p^*)=B_p$. Here finite support concerns the law at each
prime. Almost surely
$\sum_{p\le x}(w_pw_p^*-B_p)\ll_\epsilon x^{1/2+\epsilon}$
by the bounded-variable argument in Section~\ref{sec:frfixed}.
Fix such a realization. For Helson zeta functions take the
prescription in Section~\ref{sec:helson}. For quartics, choose
initial multisets giving the required traces as above. Apply
the preceding construction with $\eta_0=1/5000$. The common
unimodular scalar disappears in $a(p)a(p)^*$. The error relative
to $w_pw_p^*$ is $O(p^{-1/5000})$ in all cases. This proves
\eqref{eq:matrix} by partial summation and absolute convergence
of the last error. Take $B_p=M$ to obtain the assertion about
constant leading terms. Conversely division by $\sum_{p\le x}1/p$
gives convex combinations of the defining matrices, and $\mathcal K$
is compact as the convex hull of a compact set in finite dimension.
\end{proof}

\subsection{Joint distributions without a common phase}

The centering assumption in Theorem~\ref{thm:interp} gives a
range result for the entire distribution of the local data.
Let $\mathcal X$ be a finite product of spaces chosen from the
unit circle and the unordered unimodular quartets, with the
option of prescribing a fixed determinant or conjugation
invariance in each quartet coordinate. Use the maximum distance
after optimal matching and let $a_j$ denote the sum of the
parameters in coordinate $j$, a single parameter in a circle
coordinate.

\begin{theorem}\label{thm:jointlocal}
A probability measure $\mu$ on $\mathcal X$ occurs as the weak
limit of the empirical distributions over $p\le x$ of the local
parameters of pairwise distinct functions as in
Theorem~\ref{thm:interp} if and only if
$\int a_j\,d\mu=0$ for every $j$. The same characterization
holds with prime weights $1/p$ normalized to sum to one.
In the existence assertion both limits hold simultaneously,
and all quartet parameters at $p$ can have pairwise distances
$\gg p^{-1/5000}$ within their coordinate.

More generally let $(\mu_p)$ be any sequence of probabilities
on $\mathcal X$ satisfying these centering conditions at each
prime. For any specified countable list of Lipschitz functions
$\Phi$ on $\mathcal X$ we can achieve, with $A_p$ the resulting
local data, locally uniform convergence of
\[
 \sum_p\left(\Phi(A_p)-\int_{\mathcal X}\Phi\,d\mu_p\right)p^{-s}
 \qquad(\Re s>1-b_*)
\]
for the whole list.
\end{theorem}

\begin{proof}
For necessity it suffices that the reciprocal Euler products
be holomorphic and nonvanishing at one, as proved in
Section~\ref{sec:frfixed}. The Euler logarithm is bounded as
$\sigma\downarrow1$ on the real axis, by comparison with a
local logarithm. The higher prime powers are absolutely
summable there. Thus $\sum_p a_j(A_p)p^{-\sigma}=O(1)$,
while $\sum_p p^{-\sigma}\to\infty$. A limiting average with
either set of weights must equal the limit of this ratio by
partial summation, using the decreasing weights $p^{-\sigma}$
or $p^{1-\sigma}$ respectively.

For sufficiency draw independent target tuples $A_p^0$ of
laws $\mu_p$, independently of the mask. At an unselected
prime retain the circle coordinates and separate the quartets
by Lemma~\ref{lem:densesatake} with sign $+1$. The conditional
mean trace $m_{j,p}$ is zero for a circle and $O(p^{-1/5000})$
for a quartet. At selected primes use independent uniform
circle coordinates and for each quartet choose a raw tuple
of conditional mean trace
\[
             -(p^{b_*}-1)m_{j,p}=o(1).
\]
Such tuples can be chosen uniformly separated. For determinant
one the distinct parameters $e^{\pm\iu\pi/3},e^{\pm\iu\pi/2}$
have trace one. Rotating the tuple by the fourth roots of unity
gives traces whose convex hull contains a neighborhood of zero.
A common rotation first accommodates any other fixed determinant.
For conjugation invariance use the two real traces $\pm1$,
using the preceding determinant-one example and its negative,
or the quartet $1,-1,e^{\pm\iu\pi/3}$ and its negative for
determinant $-1$. If no determinant is fixed one may take one.
This makes the unconditional raw traces exactly centered at
all sufficiently large primes.

Take the direct sum of the tangent lines of the selected circle
coordinates and the full real or complex trace spaces for the
selected quartets. The expected projection given selection is
at least $\Id/2$. Use the variations of Section~\ref{sec:helson}
and Lemma~\ref{lem:densesatake}. All hypotheses of
Theorem~\ref{thm:interp} hold. As before, distinguish all
coordinates of the same type at $2$, where centering and
variation are unnecessary.

For each of the listed tests the sums of
$\Phi(A_p^0)-\int\Phi\,d\mu_p$ up to $x$ are almost surely
$O_{\Phi,\epsilon}(x^{1/2+\epsilon})$ for all $\epsilon>0$
by the bounded moment argument. Impose this simultaneously
for the given list and a countable uniformly dense set of
Lipschitz tests in the continuous functions on $\mathcal X$.
The change to $\Phi(A_p)$ is $O_\Phi(p^{-1/5000})$
at unselected primes and bounded on the selected set.
The former error and the latter exceptional set give absolute
convergence on $\Re s>1-b_*$. This proves the series assertion.
For $\mu_p=\mu$ the same bounds and the prime number theorem
give the two weak limits by density.
\end{proof}
\subsection{Natural boundaries of formal products}\label{sec:denseformal}

Gu and Iskander \cite[Theorem~4.3]{GI} construct natural boundaries
for formal Rankin--Selberg products. In the following example all
pairwise tensor products extend meromorphically past $\Re s=1$.
The two factors of each tensor square, its symmetric and exterior
squares, both have that entire line as a natural boundary. We give
a criterion that covers all algebraic characters simultaneously.

For $m$ systems of four unimodular parameters at every prime, write
$\boldsymbol\alpha_p$ for the $4m$ parameters together. Let $\chi$
be an integral Laurent polynomial in these variables, symmetric
within each group of four. Define its formal Euler product by
\begin{equation}\label{eq:densecharacter}
 L_\chi(s)=\exp\left(\sum_p\sum_{h\ge1}
 \frac{\chi(\boldsymbol\alpha_p^h)}{h p^{hs}}\right)
 \qquad (\Re s>1),
\end{equation}
where powers are componentwise. This includes virtual algebraic
characters of $\mathrm{GL}_4^m$. Write $\chi$ in the elementary
symmetric functions of each group, allowing negative powers of the
fourth. Define $H_\chi\in\mathbb Z[Y_1,\ldots,Y_m]$ by retaining
only the monomials invariant under simultaneous negation of all
$4m$ parameters and substituting
\[
 (e_1,e_2,e_3,e_4)=(1,Y_j,1,1)\quad\text{in group }j.
\]

\begin{proposition}\label{prop:denseformal}
There are real local data with four uniformly separated unimodular
parameters of determinant one, having the following property for
almost every choice of independent fair signs $\varepsilon_p$.
Allow \emph{arbitrary} real corrections $|c_j(p)|\le p^{-\kappa_0}$
at large primes, even after the signs are known. The resulting
traces satisfy $|a_j(p)|\le1$ and
$a_j(p)=\varepsilon_p+O(p^{-\kappa_0})$. For every $\chi$ as above,
the following dichotomy holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $H_\chi=k$ is constant, then $L_\chi(s)/\zeta(s)^k$
extends holomorphically and without zeros to
$\Re s>\max(1/2,1-\kappa_0)$.
\item Otherwise $\Re s=1$ is a natural boundary for meromorphic
continuation of $L_\chi$.
\end{enumerate}
For characters invariant under simultaneous negation, the dichotomy
holds for every sign sequence.
\end{proposition}

\begin{proof}
For each $1\le j\le m$ choose a sequence $\xi_{j,n}>0$ with
every tail dense in $(0,\infty)$, such that the combined family
is linearly independent over $\mathbb Q$. Enumerate a countable
base of intervals repeatedly for each $j$ and avoid the countable
rational span of the previous choices. Put
\[
 Y_j(v)=1+\sum_{n\ge1}2^{-n-1}\cos(\xi_{j,n}v).
\]
For $|t|\le1$ and $1/2\le y\le3/2$ the polynomial
\[
 1-tT+yT^2-tT^3+T^4
\]
has four uniformly separated unimodular parameters. Indeed the
quadratic traces are $(t\pm\sqrt{t^2+8-4y})/2$, separated by
at least $\sqrt2$ and bounded by $(1+\sqrt7)/2<2$ in modulus.
Take $y=Y_j(\log p)$ and
$t=\varepsilon_p(1-p^{-\kappa_0})+c_j(p)$. This is the variation
\eqref{eq:densequartic} and gives the claimed trace bounds.
At finitely many primes one may instead take arbitrary real traces
of modulus at most one and zero correction, keeping the same $y$.

For each $\chi$ its value at $p$ is
\begin{equation}\label{eq:denseparity}
 H_\chi(Y(\log p))+\varepsilon_p J_\chi(Y(\log p))
   +O_\chi(p^{-\kappa_0}),
\end{equation}
where $Y=(Y_1,\ldots,Y_m)$ and $J_\chi$ is obtained from the
odd part by the same substitution. This follows by replacing every
$t$ by $\varepsilon_p$ on the compact range of the coefficients.
The terms $h\ge2$ in the logarithm in \eqref{eq:densecharacter}
converge absolutely for $\Re s>1/2$, since $\chi$ is bounded
on the torus. For fixed $\chi$, almost surely
\[
 \sum_{p\le X}\varepsilon_p J_\chi(Y(\log p))
      \ll_{\chi,\epsilon} X^{1/2+\epsilon}
 \qquad(\epsilon>0).
\]
Indeed the expected squared maximum up to $2^n$ is
$O_\chi((n+1)^2 2^n)$ by writing a prefix as a union of at most
one dyadic interval at each level, applying Cauchy--Schwarz, and
summing the variances at each level. Markov's inequality and
Borel--Cantelli suffice. There are only countably many $\chi$,
so partial summation handles all odd parts simultaneously in
$\Re s>1/2$. If the character is even, there is no random term.
Equation \eqref{eq:denseparity} now proves (i) by subtracting
$k\log\zeta(s)$ on $\Re s>1$ and exponentiating the extended
difference.

Suppose $H_\chi$ has total degree $d\ge1$. Its evaluation on
$Y(v)$ has an absolutely convergent Fourier series
$\sum_\lambda A_\lambda e^{\iu\lambda v}$ with real coefficients.
Select a monomial of degree $d$ with coefficient $B\ne0$ and
exponents $k_j$. For each $j$ choose $k_j$ distinct indices
$n_{j,r}$. At the frequency
$\lambda=\sum_{j,r}\xi_{j,n_{j,r}}$ the coefficient is exactly
\[
 A_\lambda=B\prod_j k_j!\prod_{j,r}2^{-n_{j,r}-2}.
\]
Indeed rational independence forces each indicated frequency to
occur, and the degree bound leaves no extra factor. Taking all
indices sufficiently large gives a dense set of positive frequencies
with $0<|A_\lambda|<1$, and evenness gives their negatives.

On $\Re s>1$ the logarithm in \eqref{eq:densecharacter} differs
from $\sum_\mu A_\mu\log\zeta(s-\iu\mu)$ by a function holomorphic
across $\Re s=1$, by the same absolute bounds for higher powers
and the treatment of \eqref{eq:denseparity}. For every indicated
frequency $\lambda$ this yields
\[
 \lim_{h\downarrow0}\frac{\log|L_\chi(1+h+\iu\lambda)|}
                          {\log(1/h)}=A_\lambda .
\]
In fact $|\log\zeta(1+h+\iu t)|\le\log\zeta(1+h)$ for the Euler
branch, and the classical nonvanishing of $\zeta$ on $\Re s=1$
away from the pole gives zero contribution in the limit for each
$\mu\ne\lambda$. Absolute summability permits dominated convergence.
Meromorphic continuation near $1+\iu\lambda$ would give an integer
as the displayed limit. Density proves (ii).
\end{proof}

For a tensor product of any two standard factors, including two
copies of one, $H_\chi=1$. For the exterior and symmetric squares
in the $j$th group it is respectively $Y_j$ and $1-Y_j$. Thus
the natural boundaries of both squares disappear in their product.

One can enlarge the half-plane in (i) if the pointwise trace
bound is relaxed to $1+O(p^{-\kappa_0})$. Use $t=\varepsilon_p+c_j(p)$
at sufficiently large primes. Uniform separation persists by
compactness. If for some $s_1>0$ the corrections satisfy
$\sum_{P<p\le2P}|c_j(p)|^2\ll P^{1-2s_1}$, the error in
\eqref{eq:denseparity} is now $O_\chi(\sum_j|c_j(p)|)$.
Cauchy--Schwarz gives absolute convergence of its prime series for
$\Re s>1-s_1$, so (i) holds on $\Re s>\max(1/2,1-s_1)$.

To realize Proposition~\ref{prop:denseformal} globally apply
Theorem~\ref{thm:interp} with $V=\R^m$ and $T_p=V$ at selected
primes. Choose different real traces in $[-1,1]$ at $2$, still
multiplying by the common sign. The displayed dichotomy is a
probability-one condition on the signs and holds for every correction
returned by interpolation. In particular all the pairwise products
have the specified continuation although both factors of each tensor
square have natural boundary $\Re s=1$.
\section{All powers of one Helson zeta function}\label{sec:helsoninfty}

We now construct a single completely multiplicative unimodular
function all of whose nonzero integral powers give primitive entire
members of the Selberg class. The parameters in the functional
equations can grow with the power. More generally, the powers can
be parametrized by any countable subgroup of the real line.

\begin{theorem}\label{thm:helinf}
Let $G\subset\R$ be a countable additive subgroup. For each prime
$p$ give a closed interval $J_p\subset\R$ of length tending to
infinity arbitrarily slowly. There is a completely additive real
function $f$ with $f(p)\in J_p$ such that, for every nonzero $t\in G$,
\begin{equation}\label{eq:helinf}
 L_t(s)=\sum_{n\ge1} e^{\iu t f(n)}n^{-s}
       =\prod_p(1-e^{\iu t f(p)}p^{-s})^{-1}\qquad(\Re s>1)
\end{equation}
extends to an entire primitive member of $\mathcal S$ of degree four.
It satisfies \eqref{eq:frcomp} with $Q=Q_{|t|}$, and the zero
concentration and simplicity conclusions in Theorem~\ref{thm:zeros}.
For each positive $t\in G$ there is a lower bound $Q_t^0$ such that
all $Q_t\ge Q_t^0$ can be prescribed independently. The values of
$f$ at finitely many primes can also be prescribed in their intervals
before choosing these lower bounds.

The functions are pairwise distinct, including $L_0=\zeta$. For
$t,u\in G$ there are constants $C_{t,u}$ such that
\begin{equation}\label{eq:helorth}
 [L_t,L_u]_x=\mathbf1_{t=u}\log\log x+C_{t,u}+o(1).
\end{equation}
The coefficientwise product of the series for $L_t$ and $L_u$ is
exactly $L_{t+u}$.
\end{theorem}

In particular $G=\Q$ gives compatible roots of every order as well
as powers. Taking $G$ generated by a countable rationally independent
set gives a sequence of completely multiplicative functions for
which \emph{every} nontrivial finite product of integer powers
has the asserted property. Taking $J_p=[\log p,\log p+\log\log(3p)]$ gives
$f(p)\sim\log p$. For $G=\Z$, reducing the answer modulo $2\pi$
at each prime even allows arbitrary closed intervals of length
$2\pi$ at every prime. In all cases the group operation here is
on the coefficients. The ordinary product of two nonconstant
members has degree equal to the sum of their degrees.

\subsection{Finite sets of directions on each scale}

We give the modifications to the proof of Theorem~\ref{thm:interp}.
There are two cutoffs for each frequency. Below the smaller one
all changes of phase are absorbed into that frequency's raw
multiplicative function. At the larger one we begin imposing its
moment equations. The freedom to choose this second cutoff much
larger than the first makes the estimates uniform over all possible
changes of the early phases.

Assume $G\ne\{0\}$ and list its positive elements as
$t_1,t_2,\ldots$ without repetitions. Choose increasing dyadic
numbers $N_j$ as large as necessary below, including every prime
where the answer was prescribed in $[1,N_1]$. If any $J_p$ is unbounded we first restrict to closed bounded
subintervals whose lengths still tend to infinity and which retain
any prescribed values. For the frequencies
\[
 \mathcal H_j=\{t_a,2t_a:1\le a\le j\}
  \cup\{t_a+t_b,|t_a-t_b|:1\le a<b\le j\}
\]
require $|J_p|\ge2+\sum_{\omega\in\mathcal H_j}2\pi/\omega$
for $p>N_j$. For $N_j<p\le N_{j+1}$ let $x_p$ be the left
endpoint of $J_p$ plus one plus the sum, over
$\omega\in\mathcal H_j$, of independent uniforms on
$[0,2\pi/\omega]$. Take the samples independently across primes,
and choose arbitrary allowed $x_p$ at $p\le N_1$ subject to the
prescriptions. Write
\[
 u_{jp}=\exp(\iu t_j x_p),\qquad z_{jp}=\iu u_{jp}.
\]
For each $p>N_j$ the variables $u_{ap}$, $1\le a\le j$, are each
uniform on the unit circle. The $2j$ real coordinates of
$(z_{ap})_{a\le j}$ have second moment matrix $\Id/2$ since the
nonconstant exponentials occurring in its entries have frequencies
in $\pm\mathcal H_j$. No independence between frequencies is needed.

Use the common independent mask $X_p$ of
Lemma~\ref{lem:densemask}, independent also of the $x_p$.
We write $f(p)=x_p+\delta(p)$ with $\delta(p)$ real and zero
outside the mask. Impose \eqref{osc:cbudget} on $\delta$, with
$\lambda=1$ and with cutoff $\min_j P_j$ in place of $P_*/2$, where
\[
 P_j=2^{\lfloor (4/5)\log_2 Q_{t_j}\rfloor}>N_j.
\]
The restrictions on $N_j$ below may depend on the first $j$ frequencies,
the intervals and the error budgets fixed below. They are independent
of the choices of the larger cutoffs $P_i$. We always take the lower bounds on
$P_j$ large enough that
\begin{equation}\label{eq:helactive}
 \mathcal I(P)=\{j:P_j\le P\}
 \ \subseteq\ \{j:j+t_j+t_j^{-1}\le\log P\}.
\end{equation}
The number of active indices on each scale is therefore finite.
The sample inequalities are proved for any fixed choice of the
$Q_{t_j}$ above their lower bounds. A common random event over
the uncountably many possible choices is unnecessary.
We use the loss convention $\ll_*$ from Section~\ref{sec:signs}
with a fixed loss as small as necessary compared with $10^{-11}$.
An initial interval $(0,P_j]$ for coordinate $j$ has \emph{no}
projection. On $(P,2P]$ use the partition in
Lemma~\ref{lem:gi-partition} for all $j\in\mathcal I(P)$ at once.

Here and below we identify complex vectors with real vectors by
taking real and imaginary parts. For a cell $I$ on this scale let
\[
 U_p=V_p\otimes(z_{jp})_{j\in\mathcal I(P)},\qquad
 B_I=\sum_{p\in J(I)}X_p U_pU_p^{\mathsf T}.
\]
We omit empty systems. On an event of probability tending to one
as $\min_jP_j\to\infty$, simultaneously in the cells,
\begin{equation}\label{eq:helinverse}
 \|B_I^{-1}\|_{\ell^1\to\ell^1}\ll P^{b_*}(\log P)/Y .
\end{equation}
In fact for $J=\max\mathcal I(P)$ all sample primes satisfy
$p>P\ge P_J>N_J$. The active second moment matrix is a
principal submatrix of the one for the first $J$ frequencies.
Thus the mean of $B_I$ is the tensor product of
$\sum_{p\in J(I)}p^{-b_*}V_pV_p^{\mathsf T}$ with $\Id/2$.
Its inverse has the required norm by the Vandermonde bound and
the fixed size $k$ of each block. The moment estimate in the proof
of \eqref{eq:successframe} bounds every entrywise deviation by
$YP^{-b_*}(\log P)^{-3}$, except with probability
$O(P^{-7})$ per entry. This still permits summation over
$O((\log P)^2)$ entries, the cells and the scales. The maximum
absolute column sum of the deviation is therefore
$O(YP^{-b_*}(\log P)^{-2})$ and the inverse estimate follows
by a geometric series. The use of the column sum norm avoids
a factor growing with the number of active coordinates.

For a family $K=(K_j)$ of complex measures set, for $p\in J(I)$,
\begin{align}
 \delta'(p)
 &=-X_p U_p^{\mathsf T}B_I^{-1}
   \int_I V_x\otimes(t_j^{-1}\,dK_j(x))_{j\in\mathcal I(P)},
     \label{eq:heloutput}\\
 D_j\delta'&=\sum_{p>P_j}t_j z_{jp}\delta'(p)\,\delta_p,\qquad
 \nu_j=K_j+D_j\delta'.\notag
\end{align}
Here $\delta_p$ denotes the unit atom at $p$.
Set all other output coefficients to zero. On each active cell
$\nu_j$ has zero moments through radial degree $k-1$, since
$\int_I V_x\,d\nu_j(x)=0$ by matrix multiplication. The radius
for index $j$ differs from $x^{1/4}$ by a constant factor.
As in \eqref{eq:dproj}, bounded variation gives
\begin{equation}\label{eq:helproject}
 |\delta'(p)|\ll X_p\,\frac{P^{b_*}\log P}{Y}
                \sum_{j\in\mathcal I(P)} t_j^{-1}d_I(K_j).
\end{equation}
All constants here are independent of $|\mathcal I(P)|$.

\subsection{Absorbing the earlier phase changes}

For an input $\delta$, let $b_j$ be completely multiplicative with
\[
 b_j(p)=
 \begin{cases}
   u_{jp}\exp(\iu t_j\delta(p)),&p\le N_j,\\
   u_{jp},&p>N_j.
 \end{cases}
\]
Use the dilation operators $\mathcal B_j,\mathcal A_j,\mathcal U_j,
\mathcal D_j$ with these raw coefficients, so that
$\mathcal B_j\delta_y=\sum_{m\ge1} b_j(m)\delta_{my}$,
$\mathcal U_j=\mathcal A_j^{-1}$ and
$\mathcal D_j=\mathcal U_j\mathcal B_j$.
For precision, the truncation in $\mathcal A_j$ is $m\le P^\tau$
on $(P,2P]$ for $P\ge P_j$, $m\le P_j^\tau$ on $[1,P_j]$
and $m=1$ for $y<1$.

The scalar and matrix estimates for the dilation operators hold
simultaneously for all $j$ on $P\ge P_j$, uniformly in the
choices of $b_j(p)$ at $p\le N_j$. For each fixed $j$ the
raw coefficients above $N_j$ are independent across primes
and centered. By the uniformity for completely multiplicative
functions in Section~\ref{sec:signs}, the operator event depends
only on these primes. The constants depending on $N_j$ can be
absorbed by starting with a smaller power loss and increasing
the lower bound on $P_j$. Make the probability of failure on
all scales for this $j$ at most $2^{-j-4}$. A union bound,
together with \eqref{eq:helinverse} and Lemma~\ref{lem:densemask}
with $\xi=1/8$, gives a common event of positive probability.

Define the multiplicative correction $c_j$ by $c_j(1)=1$,
$c_j(p^\ell)=0$ for $p\le N_j$, and
\[
 c_j(p^\ell)=u_{jp}^{\ell}
    e^{\iu(\ell-1)t_j\delta(p)}
          (e^{\iu t_j\delta(p)}-1)
 \quad(p>N_j,\ \ell\ge1).
\]
This is the expansion of the quotient of the corrected local
Euler factor by the raw one. Consequently, with
$\mathcal C_j=\sum_n c_j(n)\delta_n$,
\[
 \mathcal B_j\mathcal C_j
  =\sum_n \exp(\iu t_j f(n))\,\delta_n .
\]
Here $f$ denotes the completely additive extension for the input.
At $p>N_j$ we have
\begin{equation}\label{eq:helquotient}
 |c_j(p^\ell)|\le t_j|\delta(p)|,\qquad
 |c_j(p)-t_j z_{jp}\delta(p)|\le t_j^2|\delta(p)|^2/2 .
\end{equation}
Notice the two different cutoffs. The quotient need only be
estimated for $p>N_j$, whereas linearization in $D_j\delta$
begins at $p>P_j$.

\subsection{A summable bound for the composite terms}

Fix numbers $\epsilon_j>0$ with sufficiently small sum. The
smaller cutoffs $N_j$ can be chosen so that, for both pairs in
\eqref{eq:qs} and every dyadic $P\ge1$,
\begin{equation}\label{eq:helcomposite}
 \sum_{\substack{P<n\le2P\\ n\ \mathrm{composite}}}
 |c_j(n)|^q n^{qs_q}w_n^{1-q}
 \le(\epsilon_jt_j)^q P(\log(2P))^{-16}.
\end{equation}
The weights are from Lemma~\ref{lem:densemask}.
We include the dependence on $j$ because a fixed small constant
for every coordinate would not suffice.

Write $E(n)=|c_j(n)|^q n^{qs_q}$ and let $\Omega(n)$ count
prime factors with multiplicity. For fixed $j$, define
\begin{align*}
 B_1&=\sum_{n>1}\frac{2^{\Omega(n)} E(n) W(n)^{1-q}}{n},\\
 B_2&=\sum_p\sum_{\ell\ge2}\frac{2^\ell E(p^\ell)
            W(p^\ell)^{1-q}(\log(2p))^{16}}{p^\ell}.
\end{align*}
Both sums tend to zero as $N_j\to\infty$, uniformly in the inputs.
Indeed for $R\ge N_j$ dyadic and $\ell\ge1$, \eqref{eq:helquotient}
and the input bounds give
\[
 \sum_{R<p\le 2R}\frac{E(p^\ell)}{p^\ell}
 \le t_j^q(\log(2R))^{-16}R^{-(\ell-1)(1-qs_q)} .
\]
Here $1-qs_q\ge .4$. For $\ell\ge2$ this absorbs
$2^\ell(\log(4R))^{2\ell(q-1)+16}$ with a summable remainder.
For $\ell=1$ the first sum only costs an additional
$2(\log(4R))^{2(q-1)}$. The Euler product for $1+B_1$ proves
both assertions.

Write $n=m p^\ell$ with $p=P^+(n)$ and $p\nmid m$.
If $\ell=1$, then $m>1$, $w_n=W(m)$ and
$p>P^{1/(1+\Omega(m))}$. For fixed $m$, summing $E(p)$ costs
\[
 \ll t_j^q (P/m)(1+\Omega(m))^{16}(\log(2P))^{-16}
\]
by dyadic covering. Since $(1+a)^{16}\ll2^a$, the total is at
most a constant times $t_j^q B_1 P(\log(2P))^{-16}$.
If $\ell\ge2$, use $w_n^{1-q}\le W(n)^{1-q}$ and
$(\log(2P))^{16}\ll 2^{\Omega(n)}(\log(2p))^{16}$.
The contribution is $\ll(1+B_1) B_2 P(\log(2P))^{-16}$.
This proves \eqref{eq:helcomposite} by increasing $N_j$.
In particular $\|c_j\|_{q,L}\ll (1+t_j)L^{-s_q}$
on every source scale $L$.

For a level $u$ at $P\ge P_j$ put
$\mathcal C_j^\circ=\sum_{n\ \mathrm{composite}}c_j(n)\delta_n$.
Then \eqref{eq:helcomposite}, H\"older's inequality and
\eqref{eq:densemask} give
\begin{equation}\label{eq:helcompcell}
 d_I(\mathcal C_j^\circ)^q
 \ll \left(\frac{Y P^{-b_*}}{\log P}\right)^{q-1}
       \sum_{\substack{n\in I\\n\ \mathrm{composite}}}
         |c_j(n)|^q w_n^{1-q} .
\end{equation}
Indeed $X(n)=1$ whenever the summand is nonzero.
The $q$-norm of the output \eqref{eq:heloutput} coming from
these terms, normalized by $P^{-1/q}$ and weighted at the primes
by $p^{s_q}$, is therefore
\begin{equation}\label{eq:helcompsum}
 \ll (\log(2P))^{-16/q}\sum_{j\in\mathcal I(P)}\epsilon_j .
\end{equation}
To see the cancellation of all mask factors, use
$\sum_{p\in J(I)}X_p\ll YP^{-b_*}/\log P$ for the output,
\eqref{eq:helproject} and \eqref{eq:helcompcell} for each input
coordinate, then the triangle inequality. The same proof before
projection bounds the normalized cell norm of
$d_I(\mathcal C_j^\circ)/Y$ by
\[
 \ll \epsilon_j t_j P^{-s_q}
        (\log(2P))^{-16/q}
        (P^{-b_*}/\log P)^{1-1/q}.
\]

\subsection{Uniform stability and reflection}

Let $h=(h_j)$ range over the unit ball of the Banach space with
norm $\sup_j\|h_j\|_{\mathcal V}$, using the scalar density norm
in \eqref{osc:hbudget} in each coordinate. Put
\[
 K_j=\mathcal D_j\mathcal C_j-D_j\delta-\mathcal U_j(h_j\,dx),
 \qquad \nu_j=K_j+D_j\delta'(K)
\]
as in \eqref{eq:heloutput}. On an active scale $P\ge P_j$,
the term $\mathcal C_j-D_j\delta$ consists of the composites
in \eqref{eq:helcomposite} and the quadratic prime remainder
in \eqref{eq:helquotient}. The normalized $q$-norm of the latter
is $\ll t_j^2 P^{-s_q-\kappa_0}$. Each mass of $\mathcal C_j$ is
bounded by $2^{\omega(n)}$ since the change at a prime power is
at most two. Hence the individual masses and densities of $K_j$
on $(0,2P]$ are $\ll_*1$, uniformly in the active indices.

We detail why the other estimates of Section~\ref{sec:prefix}
remain uniform. In the normalized prefix norm on the cells $I$
of a fixed level $u$, we have
\begin{equation}\label{eq:helmix}
 \left(\frac YP\sum_I
    \left(\frac{d_I(K_j-\mathcal C_j^\circ)}Y\right)^q\right)^{1/q}
        \ll_* P^{-s_q-10^{-9}} .
\end{equation}
Indeed, besides the quadratic prime error, we have
$(\mathcal D_j-1)\mathcal C_j-\mathcal U_j(h_j\,dx)$ there.
The source bounds on $L\asymp P/M$ for a multiplier block
$m\asymp M$ are $\ll(1+t_j)L^{-s_q}$ for atoms and
$\ll L^{-s_q-\eta}$ for the density. The factor $1+t_j$ costs
at most a logarithm by \eqref{eq:helactive}. For subcells of
size $Z\asymp P^{1-v}$, $u\le v\le1$, the following bounds use
the normalization in \eqref{eq:helmix} with $Z$ in place of $Y$.
The small density multipliers $m\le P^\tau$ cost
$\ll_*P^{-(1-\tau)(s_q+\eta)}$ from the Jacobian. Otherwise
$M\ge P^{\tau/3}$ by the triangular cancellation. For $M\le Z$
the normalized matrix bound gives
$\ll_* M^{-1/q}L^{-s_q}$. This saves at least
$(1/5-.120)\tau/3>10^{-9}$ in the exponent over $P^{-s_q}$.
For $M\ge Z$ the second moment bound is
$\ll_*Z^{-1/2}L^{-s_2}$. The two cases $L\ge Z$ and $L\le Z$
in Section~\ref{sec:prefix} give fifth moment savings at least
$.5-.637v$ and $.363-.40375v$, respectively. Here any factors
$1+t_j$ again cost at most logarithms. These estimates hold
for arbitrary prefixes since the disjoint residual intervals
after bisection contribute operator norm $\ll_*M^{1/2}$ by
the same row Cauchy--Schwarz argument. At $v=u$ the second
and fifth moment savings for $M\ge Z$ are thus at least $.205$
and $.12417$. This proves \eqref{eq:helmix}.

For the contribution of \eqref{eq:helmix} to \eqref{eq:helproject}
all factors $t_j^{\pm1}$ and the number of indices cost at most
powers of $\log P$. Even allowing the whole projection loss
$P^{b_*}$ leaves a fixed power saving. Together with
\eqref{eq:helcompsum}, this proves the two prime moment bounds
on $\delta'$ by taking $\sum_j\epsilon_j$ sufficiently small,
then the lower bounds on $P_j$ large. For the pointwise estimate,
the normalized fifth moment over cells for the right side of
\eqref{eq:helproject}, even without $X_p$, is
$\ll_* P^{-.120+b_*}$. This follows from \eqref{eq:helmix} and
the bound just after \eqref{eq:helcompsum}. Passing to one cell
costs $(P/Y)^{1/5}\ll P^{.59/5}$, which leaves an exponent
$-.002+b_*<-\kappa_0$. Thus \eqref{eq:heloutput} is admissible.

On any subcells $J$ as above, the pure terms and the new
$D_j\delta'$ have normalized prefix norm $\ll_*P^{-s_q}$
by H\"older and the two prime moment bounds, since $Z\gg1$.
For the other terms use the estimates in the proof of
\eqref{eq:helmix} at $v$ instead of $u$. In particular
\begin{align}
 \left(\sum_J d_J(\nu_j)^2\right)^{1/2}
 &\ll_* Z^{1/2}P^{H(u,v)/2},\label{eq:helenergy}\\
 H(u,v)&=\min\{\rho-2w+1.274(v-u),\ \max(.674,v)\},\notag\\
 w&=\begin{cases}
 .120-(1-\rho)/5,&u<.59,\\
 .163,&u=.59 .
 \end{cases}\notag
\end{align}
Indeed the fifth moment loses at most $.637(v-u)$ in the exponent
and the second at most $(v-u)/2$. Use the fifth moment with
H\"older over the $O(P^\rho/Z)$ subcells when $u<.59$ and
the second at $u=.59$. This gives the first entry of the minimum.
The direct second moment bound with exponent
$\min(.163,(1-v)/2)$ gives the second entry at all levels.

For the initial interval $(0,P_j]$ we use no prefix saving.
Its individual masses and density are $\ll_*1$ as above,
and $\nu_j=K_j$ there. The absolute kernel bound in
\eqref{eq:frJ} gives, after the dilations and normalization,
\[
 \ll_* Q_{t_j}^{-1}P_j^{1+\tau}
                   (1+P_j x/Q_{t_j}^2)^{-3/8} .
\]
Indeed one sums or integrates the decreasing kernel envelope,
using $3/8<1$ at the lower endpoint. Its $\mathcal V$ norm is
$\ll_* Q_{t_j}^{-.2+.8\tau+1.2(s_2+\eta)}$, a power saving.

Write $r_j(x)=(x/Q_{t_j})^{1/4}$, and use $\mathcal J_j$ to
denote the reflected radial transform with that parameter.
With $g$ the same symmetric Gaussian mixture as in the finite
construction and $c_d=\pi^2/\Gamma(3)$, solve the equations
\begin{equation}\label{eq:helbanach}
 h_j(x)=\frac{c_d}{Q_{t_j}}\left(g(r_j(x))+
     \sum_I\mathcal J_j\!\left(\mathcal A_j(\nu_j|_I)\right)
                                     (r_j(x))\right).
\end{equation}
The sum is grouped by scale and level and contains the unprojected
initial interval. The proof in Section~\ref{sec:radial} uses the vanishing
moments only above $P_j$. It applies to \eqref{eq:helenergy}
with exactly the same powers. In particular at
$\Lambda=P^u$ the margins for the two weighted norms are
\[
 \tfrac32u-\rho+w+\frac{\rho+u-1}{q}
                  -(4u-1)(s_q+\eta)>.002
\]
for sufficiently small partition parameter. For $u<.59$ this
follows by substitution at $.475$ and $.59$ in the limiting
affine inequalities, and for $u=.59$ by taking $\rho=1$.
Above this point and up to $\Lambda=P$ the loss $.637(v-u)$
is absorbed since $3/2+1/q-4(s_q+\eta)>.637$.
The sup norm uses $3u/2-\rho+w>(4u-1)\gamma$ and
$3/2-4\gamma>.637$. The absolute estimate for $\Lambda>P$
uses $-1/2+3(s_2+\eta)<0$. Consequently the right sides have
norms $\ll Q_{t_j}^{-\beta}$ for a common $\beta>0$, with
uniformly summable tails in the grouped series. The linear parts
in $h$ have these same bounds times $\sup_i\|h_i\|_{\mathcal V}$,
as we now spell out. Apply \eqref{eq:helmix} to the density input
alone. Its contribution to each normalized prime norm in
\eqref{osc:cbudget}, including the weight $p^{s_q}$, is
$\ll_* P^{-10^{-9}+b_*}\sup_i\|h_i\|_{\mathcal V}$ by
\eqref{eq:helproject}. The energy estimate and the radial bounds
therefore apply with this same dependence on the input norm. Thus \eqref{eq:helbanach} is a contraction on
the closed unit ball for fixed $\delta$.

Its solution depends continuously in the supremum norm on
coordinatewise convergent $\delta$. For fixed $h$ this continuity
of the right side follows by discarding $j$ large using
$Q_{t_j}\to\infty$, then discarding large scales for the remaining
indices. Each remaining group uses only finitely many inputs
$\delta(p)$ and finitely many active coordinates. All its
dilation coefficients depend continuously on these inputs and
the kernels and integration domains are fixed. The contraction
constant is uniform, so the same continuity holds at the solution.
Each output prime in \eqref{eq:heloutput} is now continuous.
The admissible set of real $\delta$ is compact in the product
topology, convex and preserved by setting any tail equal to zero.
Brouwer's theorem on the finite truncations followed by diagonal
extraction gives $\delta'=\delta$.

At this fixed point,
\[
 \mathcal B_j\mathcal C_j=\mathcal A_j\nu_j+h_j\,dx .
\]
This follows by multiplying the definition of $K_j+D_j\delta$
by $\mathcal A_j$. In particular the omitted moment equations on
$(0,P_j]$ cause no discrepancy. Equation \eqref{eq:helbanach}
and \eqref{eq:frJ} give the reflected Gaussian identity
coordinate by coordinate, hence the desired continuation and
functional equations by the same Mellin integral as before.

We also impose the probability-one conditions
\[
 \sum_{p\le X}\exp(\iu t x_p)\ll_{t,\epsilon} X^{1/2+\epsilon}
       \qquad(0\ne t\in G,\ \epsilon>0).
\]
For fixed $t$ the phases beyond a finite set are independent
and centered. The expected square of the absolute maximum of their
prefix sums on a dyadic scale $P$ is $O(P(\log(2P))^2)$ by
decomposing prefixes into dyadic intervals, applying
Cauchy--Schwarz and summing the variances at each level.
Markov's inequality, Borel--Cantelli and countability suffice.
Partial summation gives an analytic Euler logarithm on
$\Re s>1-s_2$ after adding the higher prime powers and the
absolutely convergent correction series, since
$\sum_{P<p\le2P}|\delta(p)|\ll P^{1-s_2}$.
In particular all the nontrivial members are nonvanishing on
$\Re s\ge1$.

For clarity, the two bounds on the exponent in
\eqref{eq:helenergy} used in the Mellin estimates are
\[
 H(u,v)\le 1.274 v,\qquad H(u,v)\le v+.125 .
\]
At $v=u$ one has $\rho-2w\le1.22u$ for the chosen levels.
This proves the first inequality. For the second, at $v\ge.55$
use $\max(.674,v)\le v+.124$. At $v\le.55$ use
$\rho-2w-u\le .101$ and $.274(v-u)<.022$.
In particular the argument of Section~\ref{sec:err}, with
$H(u,v)$ as the energy exponent in \eqref{eq:densehigh}, gives
the same critical-line error bound and approximation near the
right line coordinate by coordinate. The initial measure
has bounded support, finite variation, and bounded density near
zero. It contributes a bounded Mellin term on closed substrips,
whose continuous part tends to zero by the Riemann--Lebesgue lemma.
The primitivity proof and the proof of concentration and simplicity
carry over without any uniformity requirement in $j$. For negative
$t$ we use $L_{-t}(s)=\overline{L_t(\bar s)}$. Equivalently the
conjugated measures satisfy the very same estimates with the same
real symmetric density. Thus the positive-height zero assertions
also hold for these functions.

Finally the same prime estimates give convergence of
$\sum_p\exp(\iu t f(p))/p$ for every nonzero $t\in G$.
This proves \eqref{eq:helorth} by Mertens'
theorem and proves distinctness. The product identity follows from
\eqref{eq:helinf}. This completes the proof of
Theorem~\ref{thm:helinf}.

\subsection{How much freedom in the phases is necessary?}

The interval assertion has a converse for bounded intervals. Let
$G\ne\{0\}$ be a subgroup of $\R$ and suppose \eqref{eq:helinf}
defines functions holomorphic near $s=1$ for every nonzero
$t\in G$. If $f(p)$ lies in one fixed bounded interval $J$ for
all sufficiently large primes, then $G=h\Z$ for some $h>0$ and
$|J|\ge2\pi/h$. Conversely for this group every closed interval
of that length is possible, with all the stronger conclusions of
Theorem~\ref{thm:helinf}.

Indeed for $1<\sigma\in\R$ the inequality
$3+4\cos v+\cos(2v)\ge0$ gives
$\zeta(\sigma)^3 |L_t(\sigma)|^4 |L_{2t}(\sigma)|\ge1$
by applying it to each prime power in the logarithm.
Consequently $L_t(1)\ne0$. The Euler logarithm stays bounded on
approach from the right, since it differs by a constant multiple
of $2\pi\iu$ from a local logarithm. Hence
\[
 \sum_p e^{\iu t f(p)}p^{-\sigma}=O_t(1)
 \qquad(\sigma\downarrow1).
\]
All nonconstant Fourier coefficients of the probability measures
putting mass $p^{-\sigma}/\sum_q q^{-\sigma}$ at $e^{\iu t f(p)}$
therefore tend to zero, since all nonzero multiples of $t$ belong
to $G$. The measures converge weakly to uniform measure by
trigonometric approximation. A proper closed arc cannot contain
all but finitely many of these phases, so $|t|\,|J|\ge2\pi$ for
every nonzero $t\in G$. This forces $G=h\Z$ since a nonzero
subgroup bounded away from zero off the identity has a least
positive element. For the converse reduce $f(p)$ modulo $2\pi/h$
into the interval, preserving every coefficient in the family.
\section{Prescribing exactly the frequencies of continuation}\label{sec:helboundary}

The set of frequencies giving continuation need not form a group.
Centering the raw traces at a finite list of frequencies leaves us
free to produce an obstruction at every other nonzero frequency,
including the higher multiples of the listed ones.

\begin{theorem}\label{thm:helarbitrary}
Let $S\subset\R$ be countable with $0\in S=-S$, and let $B(p)\ge0$
tend to infinity arbitrarily slowly. There exists a completely
additive real $f$ with $|f(p)|\le\min(B(p),\log(2p))$ such that
the following statements hold simultaneously.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For each $0\ne t\in S$, $L_t$ of \eqref{eq:helinf} is a
primitive entire member of $\mathcal S$ of degree four with
\eqref{eq:frcomp} and the zero conclusions of
Theorem~\ref{thm:helinf}. The scales $Q_{|t|}$ can be independently
prescribed above suitable lower bounds.
\item For every real $t\notin S$ the line $\Re s=1$ is a natural
boundary for meromorphic continuation of $L_t$.
\item For $t\ne0$ put $D_t(x)=\sum_{p\le x}e^{\iu t f(p)}/p$.
These sums are $o(\log\log x)$ and their imaginary parts converge.
For $t\in S\setminus\{0\}$ the sums converge, whereas for $t\notin S$
their real parts tend to $+\infty$.
\end{enumerate}
\noindent
The functions for all real $t$ are pairwise distinct.
The phases $tf(p)$ modulo $2\pi$ are equidistributed over the
primes for every $t\ne0$.
\end{theorem}

\begin{proof}
List the positive members of $S$ without repetition as $t_i$.
Write $S_j$ for the first $j$ such numbers, using all of them
if there are fewer. Choose the cutoffs $N_j$ for every $j\ge1$,
even when $S$ is finite. In the proof of
Theorem~\ref{thm:helinf}, we use the projection and the analytic
argument only for the listed indices. There are no corrections
to make when $S=\{0\}$.

\paragraph{A characteristic function with just two zeros.}
Write $\operatorname{sinc} v=\sin(v)/v$ with value one at zero.
Its global minimum is $-a<0$, attained only at $\pm z_0$ with
$z_0\in(\pi,2\pi)$. Indeed the derivative numerator
$v\cos v-\sin v$ is strictly increasing from $-\pi$ to $2\pi$
on that interval. Beyond $2\pi$ the absolute value of the
function is at most $1/(2\pi)$, smaller than its absolute value
at $3\pi/2$. Thus for every $\omega>0$ the characteristic function
\[
 \psi_\omega(t)=\frac{a+\operatorname{sinc}(z_0t/\omega)}{1+a}
\]
is nonnegative and vanishes precisely at $\pm\omega$.
The underlying law mixes an atom at zero with the uniform law on
$[-z_0/\omega,z_0/\omega]$. Set
\[
 c(t)=\operatorname{sinc}^2(t),\qquad
 A_j(t)=\left(\frac{1+c(t)}2\right)^j
                \prod_{\omega\in S_j}\psi_\omega(t).
\]
These are characteristic functions of compactly supported
probabilities, since $c$ corresponds to a difference of two
independent uniforms on $[0,2]$. For any fixed $t\ne0$,
$A_j(t)$ is nonincreasing and tends to zero. Its zero set is $Z_j=S_j\cup(-S_j)$.

\paragraph{The raw laws.}
Choose distinct $\tau_n>0$ dense in $(0,\infty)$, and put
\[
 w(v)=\tfrac12+\sum_{n\ge1}2^{-n-2}\cos(\tau_n v).
\]
Then $1/4\le w\le3/4$. Put $x_p=0$ up to $N_1$.
For $N_j<p\le N_{j+1}$ and $X_p=0$, sample $x_p$ with
characteristic function
\begin{equation}\label{eq:helbias}
     A_j(t)\big(c(t)+(1-c(t))w(\log p)\big).
\end{equation}
This adds to a variable of law corresponding to $A_j$ either
zero, with probability $w(\log p)$, or an independent variable
with characteristic function $c$. For $X_p=1$ use the original
uniform construction over $\mathcal H_j$ for the list $S_j$,
centering each interval at zero. All samples are independent
from prime to prime. The supports at each stage have a bound
depending only on $j$ and the listed frequencies. Thus we may
increase $N_j$ so that $|x_p|+1\le\min(B(p),\log(2p))$ there.

At $t_i$ and $p>N_i$ each of the two laws gives mean zero for
$e^{\iu t_i x_p}$. The conditional covariance for the directions
given $X_p=1$ is still $\Id/2$, so \eqref{eq:helinverse} holds
with the same proof. The operator estimates and the dyadic
bound on the raw prime sums at the listed frequencies use
only unconditional centering and independence across primes.
Their events and the mask and projection events hold jointly
with positive probability by the same union bound. Thus the
proof of Theorem~\ref{thm:helinf} through the zero estimates
applies, including the arbitrary choice of sufficiently large
scales. In particular the mixed prime sums of distinct listed
members need no prescribed convergence in this step. The prime series at $1$ converges for each listed
frequency and its negative by the dyadic bound and the absolute
convergence of the correction series. No closure under differences
is required for any of these steps.

\paragraph{Divergence off the list.}
At all frequencies the unconditional mean differs from
\eqref{eq:helbias} by at most $2p^{-b_*}$, giving an absolutely
summable error against $1/p$. Write $A_p(t)=A_j(t)$ on the
$j$th block. Choose $1>r_j\downarrow0$ so that distinct points
of $Z_{j+1}$ are separated by more than $3r_j$.
For some $a_j>0$ we have
\[
 A_j(t)\ge a_j \qquad
    (|t|\le j,\quad \operatorname{dist}(t,Z_j)\ge r_j)
\]
by compactness, with distance to the empty set taken as infinity.
Require $\sum_{N_j<p\le N_{j+1}}1/p\ge j/a_j$, which is possible
before choosing any of the larger cutoffs $P_i$.
Every $t\notin S$ satisfies the distance condition for infinitely
many $j$. Otherwise take $z_j\in Z_j$ with $|z_j-t|<r_j$ for
all large $j$. Successive points must coincide by the separation
condition, which forces $t$ to be their common value.
It follows for every $t\notin S$ that
\begin{equation}\label{eq:helslow}
 R_t(\sigma)=\sum_{p>N_1}A_p(t)p^{-\sigma}\longrightarrow\infty,
 \qquad R_t(\sigma)=o\!\left(\log\frac1{\sigma-1}\right)
      \quad(\sigma\downarrow1).
\end{equation}
Here we use nonnegativity for the divergence, and $A_p(t)\to0$
and $\sum_p p^{-\sigma}=\log(1/(\sigma-1))+O(1)$ for the upper
bound. Similarly $\sum_{N_1<p\le x} A_p(t)/p$ tends to infinity
and is $o(\log\log x)$.

For every fixed $v\ne0$ one has
\begin{equation}\label{eq:helres}
 \sum_{p>N_1} A_p(t)p^{-\sigma+\iu v}=o(R_t(\sigma))
 \quad(t\notin S,\ \sigma\downarrow1).
\end{equation}
Indeed $\sum_{p\le x}p^{-1+\iu v}=o(\log\log x)$ by partial
summation from the prime number theorem. The main integral is
bounded by integration by parts in $\log x$, and the prime
number theorem error contributes $o(\log\log x)$.
Thus the absolute value of every prefix is bounded by
$\epsilon\sum_{p\le x}1/p+O_{\epsilon,v}(1)$.
Partial summation with the nonincreasing weights
$A_p(t)p^{1-\sigma}$ and then \eqref{eq:helslow} prove
\eqref{eq:helres}.

It remains to check that the probabilistic error is controlled
on one event for the uncountable set of $t$. For each
$v\in\{0\}\cup\{\pm\tau_n:n\ge1\}$, almost surely
\begin{equation}\label{eq:helunif}
 \sum_{p>N_1} p^{-1-\iu v}
   \big(e^{\iu t x_p}-\E e^{\iu t x_p}\big)
\end{equation}
converges locally uniformly in $t\in\R$. To prove this, fix an
integer $A\ge1$ and use the norm
$\|g\|_{H^1}^2=\int_{-A}^A (|g|^2+|g'|^2)\,dt$, which bounds the
squared supremum up to a constant by the fundamental theorem of
calculus and Cauchy--Schwarz. On $P<p\le2P$ the expected squared
norms of the centered summands sum to $O_A((\log(2P))^2/P)$
since $|x_p|\le\log(2p)$. Independence and centering make the
same estimate valid for the sum of the expected squared norms
of block sums in any disjoint subdivision. Decomposing a prefix
by dyadic intervals and applying Cauchy--Schwarz shows that the
expected squared maximum of the prefix norms is
$O_A((\log(2P))^4/P)$. Its square root is summable over dyadic
$P$. This proves \eqref{eq:helunif} simultaneously for all
the indicated $A,v$ by countable intersection.

Impose this probability-one event. At $v=0$ the real raw means
on the unselected primes in \eqref{eq:helbias} lie between
$A_p(t)/4$ and $A_p(t)$. The contribution of the mask to the
means is absolutely summable against $1/p$, as is the change
from each $e^{\iu t\delta(p)}$ for fixed $t$. This proves (iii)
and distinctness by considering differences of frequencies.

In fact, for every compact $K\subset\R\setminus\{0\}$,
\[
 \sup_{t\in K}\left|\frac1{\pi(x)}
       \sum_{p\le x}e^{\iu t f(p)}\right|\ \longrightarrow 0.
\]
The factors $((1+c(t))/2)^j$ imply uniform convergence to zero
of the raw means on $K$, including the $O(p^{-b_*})$ change.
For $v=0$ the squared maximal estimate above, Markov's inequality
and Borel--Cantelli bound all centered weighted prefixes of a
dyadic block by $O_{K,\epsilon}(P^{-1/2+\epsilon})$ almost surely.
Use integer compact intervals in the maximal estimate to make
this simultaneous. Removing $1/p$ by partial summation costs
$O(P)$, and the corrections cost $O_K(P^{1-s_2})$ on the block.
The prime number theorem proves the limit. The character
criterion for equidistribution applies to all integral multiples
of each nonzero $t$.

For $v=\pm\tau_n$ the centered prime terms remain bounded as
$\sigma\downarrow1$ by partial summation of \eqref{eq:helunif}.
The higher prime powers converge absolutely up to this line.
In the Fourier expansion of \eqref{eq:helbias} the term of
frequency $v$ therefore gives
\[
 \log|L_t(\sigma+\iu v)|
   =\big((1-c(t))2^{-n-3}+o(1)\big)R_t(\sigma)\qquad(t\notin S).
\]
All other terms have zero relative contribution by
\eqref{eq:helres} and dominated convergence, using the absolute
summability of the Fourier coefficients of $w$. The leading
coefficient is positive since $t\ne0$. The modulus tends to
infinity while its logarithm is $o(\log(1/(\sigma-1)))$.
A meromorphic continuation at this point would have a pole
of positive integer order, a contradiction. Density proves (ii).
\end{proof}

\begin{corollary}\label{cor:helgraph}
Every countable simple graph occurs as the convergence pattern of
mixed prime sums of pairwise distinct primitive entire Helson
zeta functions of degree four. On edges the series converges,
and on nonedges its real part tends to $+\infty$ while its
imaginary part converges. Every off-diagonal sum is
$o(\log\log x)$. Moreover the coefficientwise quotient on each
edge gives another primitive entire member of degree four, while
on each nonedge it has natural boundary $\Re s=1$.
\end{corollary}

\begin{proof}
Choose positive reals $r_i$ indexed by the vertices, linearly
independent over $\Q$. Take $S$ to consist of $0$, all $\pm r_i$
and the numbers $\pm(r_i-r_j)$ for the edges. By independence
the difference at a nonedge does not belong to $S$. Apply
Theorem~\ref{thm:helarbitrary} and use
$[L_{r_i},L_{r_j}]_x=D_{r_i-r_j}(x)$ for $i\ne j$.
\end{proof}
\subsection{Residue classes of powers}\label{sec:helodd}

The preceding theorem keeps the normalized off-diagonal prime
sums zero. We next obtain maximal correlation simultaneously
within each nonzero residue class of exponents.

\begin{theorem}\label{thm:helodd}
Fix an integer $q\ge2$. There is a completely multiplicative
$\chi$ of modulus one and a set $\mathcal E$ of primes with
$\#\{p\le x:p\in\mathcal E\}\ll x^{1-b_*}/\log x$
such that $\chi(p)^q=1$ outside $\mathcal E$.
For all integers $r$ with $q\nmid r$ the functions
\[
 F_r(s)=\sum_{n\ge1}\chi(n)^r n^{-s}
\]
are pairwise distinct primitive entire members of $\mathcal S$
of degree four satisfying \eqref{eq:frcomp}, with parameters
$Q_{|r|}$ as in Theorem~\ref{thm:helinf}. For any two such $r,l$,
\begin{equation}\label{eq:helodd}
 [F_r,F_l]_x=\one_{r\equiv l\bmod q}\log\log x+C_{r,l}+o(1).
\end{equation}
For every nonzero multiple $r$ of $q$, the same series is meromorphic
on $\Re s>1-b_*$, with a simple pole at $1$ and a natural boundary
for meromorphic continuation on $\Re s=1-b_*$.
\end{theorem}

\begin{proof}
Use the construction of Theorem~\ref{thm:helinf}, listing the
positive integers $r$ with $q\nmid r$. In addition to $X_p$ take independent
indicators $X'_p$ of means $p^{-b_*}w(\log p)$ with the function
$w$ in the proof of Theorem~\ref{thm:helarbitrary}. Put
$\mathcal E=\{2\}\cup\{p:X_p=1\}\cup\{p:X'_p=1\}$. The $X_p$ set has the requisite
count by \eqref{eq:densemask}. The $X'_p$ set does also, almost
surely, by the dyadic second moment estimate for the count since
its mean and variance on $(P,2P]$ are $O(P^{1-b_*}/\log P)$.
For $p\in\mathcal E$ take $x_p$ independently uniform on $[0,2\pi]$,
and otherwise take $x_p$ uniformly in
$\{2\pi j/q:0\le j<q\}$.
Conditionally on $X_p=1$ the second moment calculation for
\eqref{eq:helinverse} is unchanged. In every listed coordinate the
raw phases at the large primes are unconditionally centered.
Together with independence across primes this suffices for the
simultaneous matrix and scalar bounds. 
Thus the proof up to and including primitivity applies, with
$\chi(p)=e^{\iu(x_p+\delta(p))}$. Since $2\in\mathcal E$ and $\delta(2)=0$, impose the probability-one
condition $x_2/(2\pi)\notin\Q$. This ensures distinctness. For congruent exponents the
prime coefficients agree outside $\mathcal E$, and
$\sum_{p\in\mathcal E}1/p<\infty$. For incongruent exponents
the mixed series is the prime series of $F_{r-l}$, convergent
at one by the proof of Theorem~\ref{thm:helinf}. This proves
\eqref{eq:helodd}.

For a nonzero multiple $r$ of $q$, the uncorrected mean at $p$ is, apart from
finitely many primes,
\[
 \E e^{\iu r x_p}
 =1-p^{-b_*}\big(1+w(\log p)\big)+p^{-2b_*}w(\log p).
\]
The centered prime series is holomorphic on $\Re s>1/2$ almost
surely, by the same dyadic second moment argument, simultaneously
for all such $r$. Since $2b_*<\kappa_0$, the corrections and higher prime powers give
absolutely convergent series for $\Re s>\max(1-\kappa_0,1/2)$.
Consequently
\[
 F_r(s)=\zeta(s)\exp\left(
     H_r(s)-\sum_p(1+w(\log p))p^{-s-b_*}\right)
\]
for some $H_r$ holomorphic on $\Re s>1-2b_*$. This gives the
continuation and the pole. At $v=\pm\tau_n$, set
$s=1-b_*+h+\iu v$. The exponent after subtraction of $H_r$
has real part asymptotic to $-2^{-n-3}\log(1/h)$ as $h\downarrow0$.
This follows by the same Fourier calculation as in
\eqref{eq:helres}, now with constant prime weights.
Hence the logarithm of $|F_r(s)/\zeta(s)|$ divided by
$\log(1/h)$ tends to a noninteger at a dense set of points.
Since a quotient of meromorphic functions is meromorphic, this
proves the assertion.
\end{proof}
\section{Conductor bounds for Helson zeta functions}\label{sec:helbound}

We give two restrictions on simultaneous functional equations.
The first applies to quotients of characters, where the quotient
is taken on the coefficients. The second applies even when no
quotient is known to have a functional equation.

For a completely multiplicative function $\chi$ of modulus one
write $\zeta_\chi(s)=\sum_{n\ge1}\chi(n)n^{-s}$ in $\Re s>1$.
Say that $\chi$ satisfies the hypotheses at $q>0$ if $\zeta_\chi$
and its completion
\[
 \Lambda_\chi(s)=(q\pi^{-2})^s\Gamma(2s)\zeta_\chi(s)
\]
are entire of finite order, with
$\Lambda_\chi(s)=\omega\overline{\Lambda_\chi(1-\bar s)}$,
$|\omega|=1$. If $\zeta_\chi$ is entire of finite order and satisfies
this equation, the same follows for its completion. Its possible
poles on $\Re s\le0$ are excluded by reflection to $\Re s\ge1$.
The gamma function has finite meromorphic order and the product
is entire, or one may bound it directly by Stirling and reflection.
The two parameters for a fixed $\chi$ are unique, since division
of two equations would give $(q/q')^{2s-1}=\omega/\omega'$
identically. Here $q$ denotes the parameter $Q$ of
\eqref{eq:frcomp}, so the usual conductor is $256q^2$.

\begin{theorem}\label{thm:helbound}
Let $\chi_1,\ldots,\chi_m$ be completely multiplicative of modulus
one. Suppose that for $j\ne k$ the character $\chi_j\overline{\chi_k}$
satisfies the hypotheses at some $q_{jk}\le R$, where $R\ge1$.
Then
\begin{equation}\label{eq:helbound}
 m\le(64/\pi^4+o(1))R^2\qquad(R\longrightarrow\infty).
\end{equation}
For a common parameter $R$ and all root numbers $+1$ this improves
to $m\le (54/\pi^4)R^2+O(R)$.
For the general family, every $X\ge1$ and all $v_j\in\C$,
\begin{equation}\label{eq:helsieve}
 \sum_{n\le X}\left|\sum_{j=1}^m v_j\chi_j(n)\right|^2
 =\big(X+O(R^2+R^{1/2}X^{3/4})\big)\sum_{j=1}^m|v_j|^2 .
\end{equation}
The implied constant is absolute.
\end{theorem}

In particular if $\chi,\chi^2,\ldots,\chi^K$ satisfy the hypotheses
with parameters at most $R$, the result applies to
$1,\chi,\ldots,\chi^K$. Indeed conjugating the coefficients preserves
the hypotheses. Thus $K+1\ll R^2$, and one cannot use bounded
conductors for all the positive powers.

\subsection{A radial identity}

We use the Fourier transform with kernel $e^{-2\pi\iu x\cdot y}$
on $\R^4$ and write radial functions as functions of the radius.
If $\chi$ satisfies the hypotheses at $q$, then
\begin{equation}\label{eq:helradial}
 \sum_{n\ge1}\chi(n)g((n/q)^{1/4})
 =\omega\sum_{n\ge1}\overline{\chi(n)}
                    \widehat g((n/q)^{1/4})
\end{equation}
for smooth compactly supported radial $g$, and for a Gaussian
times a polynomial in the squared radius.

For $g(r)=e^{-\pi y r^2}$, $y>0$, the left side is the inverse
Mellin integral of $\Lambda_\chi(s)y^{-2s}$ on $\Re s=2$ with
measure $2\,ds/(2\pi\iu)$. Shift to $\Re s=-1$ and reflect.
There are no residues. As in Section~\ref{sec:denseprimitive},
$\zeta_\chi$ has polynomial growth on this strip, so Stirling's
formula justifies the shift. The result is the right side since
$\widehat g(r)=y^{-2}e^{-\pi r^2/y}$. Differentiation in $y$ gives
the polynomial variants. The Gaussian identity extends
holomorphically to $\Re y>0$ by locally uniform convergence.

To see that this suffices, extend $e^{\pi u}g(\sqrt u)$ for $u\ge0$
to a compactly supported $C^6$ function $B$ on $\R$. Smoothness
from the right follows by even Taylor expansion at the origin,
also for the derivatives. On the left one may use the degree-six
Taylor polynomial times a cutoff. Fourier inversion expresses $g$
as the integral of the Gaussians with $y=1-2\iu t$ against
$\widehat B(t)\,dt$. We have $\widehat B(t)\ll_g(1+|t|)^{-6}$.
On the transformed side the sum of absolute Gaussian values
is
\[
 |y|^{-2}\sum_{n\ge1}\exp(-\pi\sqrt{n/q}/|y|^2)
 \ll q |y|^2
\]
by the integral bound for a decreasing function. This proves all
the required interchanges.

\subsection{Orthogonality and the size of a family}

Let $W$ be the Fourier transform of any smooth radial function $g$
supported inside the open unit ball, and put $r_n=(n/R^2)^{1/4}$.
In \eqref{eq:helradial} replace $g(x)$ by $g(\lambda x)$ with
$\lambda=R^{1/2}q^{-1/4}$. Since
$\lambda(n/q)^{1/4}=\sqrt{R/q}\,n^{1/4}\ge1$ when $q\le R$,
the left side vanishes. On the right the transformed argument is
$r_n$, independent of $q$. We have proved
\begin{equation}\label{eq:helweights}
 \sum_{n\ge1}\overline{\chi(n)}W(r_n)=0
             \quad\text{whenever the hypotheses hold at $q\le R$.}
\end{equation}
Consequently, with $S_n=|\sum_jv_j\chi_j(n)|^2$,
\begin{equation}\label{eq:helorthweights}
 \sum_{n\ge1}W(r_n)S_n=\sum_j|v_j|^2\sum_{n\ge1}W(r_n).
\end{equation}

Take $W=|\widehat\phi|^2$ for a smooth radial $\phi$ supported
in the open ball of radius $1/2$ with nonzero integral. Its inverse
transform is the autocorrelation of $\phi$ and has the required
support. Taking $v_j=1$ and keeping the term $n=1$ gives Bessel's
bound $mW(r_1)\le\sum_n W(r_n)$. By Riemann sums and Plancherel,
\[
 \lim_{R\to\infty}R^{-2}\sum_{n\ge1}W(r_n)
 =\int_0^\infty W(u^{1/4})\,du
 =\frac2{\pi^2}\int_{\R^4}|\phi|^2 .
\]
Here $W(r_1)\to|\int\phi|^2$. Approximate the indicator of the
ball of volume $\pi^2/32$ in $L^2$, taking the limit in $R$ first.
This proves \eqref{eq:helbound}. A single nonnegative $\phi$
supported in the ball of radius $1/16$ gives $m\ll R^2$ for all
$R\ge1$, since $W$ is bounded below on the unit ball.

When $q_{jk}=R$ and $\omega_{jk}=1$ for all pairs, a signed test
gives a better constant. We use the sign conditions of the
sphere packing bound of Cohn and Elkies \cite[Theorem~3.1]{helCE}.
Take
\[
 g(r)=(1-r^2)e^{-3r^2},\qquad
 \widehat g(r)=\frac{\pi^2}{27}
          (1+\pi^2r^2/3)e^{-\pi^2r^2/3}.
\]
The transform follows by Gaussian differentiation. In
\eqref{eq:helradial} use $g(R^{1/4}x)$ and sum over ordered
off-diagonal pairs. With $v_j=1$ the conjugate sum has the same
value $S_n-m$ as the original sum at each $n$. Thus
\[
 \sum_{n\ge1}w_n S_n=m\sum_{n\ge1}w_n,\qquad
 w_n=\widehat g(r_n)-R g(n^{1/4})\ge0.
\]
Now $w_1=\pi^2/27+O(R^{-2})$. Since $\widehat g$ is decreasing
and $\int_{\R^4}\widehat g=g(0)=1$, we have
$\sum_n w_n\le2R^2/\pi^2+O(R)$. Keeping $n=1$ proves the
improvement.

\subsection{A large sieve estimate}

Normalize $\sum_j|v_j|^2=1$ and take $K=|\widehat\phi|^2$ as
above with $\int_{\R^4} K=1$. For any bounded radial measurable
set $B$, \eqref{eq:helorthweights} applies to $W=\one_B*K$.
Indeed the inverse transform is the product of a smooth function
with the compactly supported autocorrelation. We first show that
for $a\ge0$
\[
 \sum_{a\le r_n<a+1}S_n\ll R^2(1+a)^3.
\]
Use $B=\{x:a-1\le|x|\le a+2\}$. Then $W$ is bounded below
by $\int_{|x|\le1}K(x)\,dx>0$ on the indicated shell and
$W(r)\ll(1+|r-a|)^{-8}$ by rapid decay. Each unit shell
$h\le r_n<h+1$ has $O(R^2(1+h)^3)$ indices. These facts and
\eqref{eq:helorthweights} give the claim.

Next take $B$ to be the closed ball of radius $L=(X/R^2)^{1/4}$.
The error $|W(r)-\one_B(r)|$ is $O((1+|r-L|)^{-8})$ by the
same decay bound applied to the tail of $K$. Replacing the two
weights in \eqref{eq:helorthweights} by $\one_B$ therefore costs
$O(R^2(1+L)^3)$ by the shell estimate and its unweighted version.
This is \eqref{eq:helsieve}, completing the proof of
Theorem~\ref{thm:helbound}.

\subsection{A countability restriction}

\begin{proposition}\label{prop:helcount}
Let $f$ be real and completely additive with $|f(p)|\le C\log p$.
For $R,T\ge1$, the number of $t\in[-T,T]$ for which
$\chi_t(n)=e^{\iu t f(n)}$ satisfies the hypotheses at some $q\le R$
is $O_C(T\log(2RT))$. In particular the set of all such frequencies,
with arbitrary positive parameters, is countable.
\end{proposition}

\begin{proof}
Choose a fixed smooth radial $\phi\ge0$ of integral one supported
inside the ball of radius $1/16$. Put
$k=\lceil 8(1+C)T\rceil$ and
\[
 W(r)=|\widehat\phi(r/k)|^{2k},\qquad
 A(z)=\sum_{n\ge1}W(r_n)e^{-\iu z f(n)}.
\]
The inverse transform of $W$ is an autocorrelation of a $k$-fold
convolution, supported inside the ball of radius $1/8$. Hence
$A(t)=0$ at every frequency under consideration by
\eqref{eq:helweights}. Since $|f(n)|\le C\log n$,
on $|z|\le2T$ the series is bounded absolutely by
\[
 (C_0 k\sqrt R)^{2k}
       \sum_{n\ge1} n^{-k/2+2TC}
\]
for a fixed $C_0$, by the decay of $\widehat\phi$. It converges
locally uniformly even on a slightly larger disc. Since
$\widehat\phi$ is bounded away from zero on the unit ball, the
term $n=1$ gives $A(0)\ge e^{-O(k)}$. Jensen's formula gives the
asserted bound on the number of zeros. Taking a countable union
over integers $R,T$ finishes the proof.
\end{proof}

The growth forced near zero can be much faster than this count
alone suggests.

\begin{proposition}\label{prop:helsmall}
Suppose $f$ is real and completely additive. Write
$D_\alpha(x)=\max_{p\le x}|f(p)-\alpha\log p|$
for $\alpha\in\R$. If $\chi_t(n)=e^{\iu t f(n)}$ satisfies the
hypotheses at $q\le R$, $R\ge1$, then for an absolute $A>10$
\begin{equation}\label{eq:helsmall}
 1\ll |t|\left(|\alpha|+
 D_\alpha(AR^2)\sqrt{\log\log(AR^2)}\right).
\end{equation}
In particular, for $f(p)=\log p+O(\log\log(3p))$ we must have
$q\ge\exp\exp(c|t|^{-2/3})$ for all sufficiently small $|t|$,
with $c>0$ depending only on the implied constant.
\end{proposition}

\begin{proof}
Use a fixed $W=|\widehat\phi|^2$ as in the proof of
Proposition~\ref{prop:helcount} with exponent $2$ and argument
$r$, so $0\le W\le1$ and $\sum_n W(r_n)\gg R^2$. By rapid decay,
a fixed large $A$ makes the sum above $N=AR^2$ less than a
quarter of the total. Subtracting a constant phase in
\eqref{eq:helweights} now gives, for every real $b$,
\[
 N\ll |t|\sum_{n\le N}|f(n)-b|.
\]
Indeed the distance between two unit complex numbers is at most
two on the tail, and on the initial segment use
$|e^{-\iu t f(n)}-e^{-\iu tb}|\le |t||f(n)-b|$.

Put $g(n)=f(n)-\alpha\log n$, $D'=D_\alpha(N)$ and
$b=\alpha\log N+\sum_{p\le N^{1/3}}g(p)/p$.
The logarithmic part contributes $O(|\alpha|N)$.
For the remaining part, expanding the square gives
\[
 \sum_{n\le N}\left|\sum_{p\le N^{1/3}}
          g(p)\big(\one_{p\mid n}-1/p\big)\right|^2
 \ll (D')^2\left(N\sum_{p\le N^{1/3}}1/p+N^{2/3}\right)
\]
by counting multiples, with $O(1)$ error for each pair.
There are at most two larger distinct prime divisors per $n$,
and repeated prime factors cost in total at most
$ND'\sum_p\sum_{a\ge2}p^{-a}\ll ND'$. Cauchy--Schwarz and
Mertens' theorem prove \eqref{eq:helsmall}. The last assertion
follows with $\alpha=1$ and $R=\max(q,1)$.
\end{proof}
\section*{AI USE DECLARATION}
OpenAI's ChatGPT and Codex generated the proposed results,
proofs and exposition throughout. They developed the prime
partition and simultaneous interpolation argument
(Sections~\ref{sec:gi-partition}--\ref{sec:gi-gaussian}),
the zero estimates, sampling and inversion
(Sections~\ref{sec:err}--\ref{sec:denseaffine}),
the examples and local laws (Sections~\ref{sec:helson}--\ref{sec:quartics}),
the countable construction and prescription of natural boundaries
(Sections~\ref{sec:helsoninfty}--\ref{sec:helboundary}) and the
conductor bounds (Section~\ref{sec:helbound}). They also assisted
with literature searches and internal mathematical and computational
checks. The proofs and references have not undergone independent
human verification.

\end{document}